\documentclass[12pt,a4paper]{article}
\usepackage[margin=30mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,mathrsfs,enumitem,booktabs,array,tabularx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{22,53,88}
\definecolor{sea}{RGB}{0,96,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\setlist{leftmargin=*,itemsep=2pt}

\title{\bfseries\color{ink}Rank-Two Matrix Completion\\[4pt]
\Large Field Arithmetic from Six-Cycles and\\ NP-Completeness over the Integers}
\author{David Ganz}
\date{December 2026}
\hypersetup{pdfauthor={David Ganz},pdftitle={Rank-Two Matrix Completion: Field Arithmetic from Six-Cycles and NP-Completeness over the Integers},pdfsubject={Sparse binary observations, realization of schemes and integer certificates}}
\begin{document}
\maketitle
\begin{abstract}
Over every fixed field, completing a partial matrix to rank at most two is polynomial-time equivalent to deciding the existential theory of the field. This holds with only zeros and ones prescribed, at most four observations per row and column, and an independent unknown in each blank. In particular the real problem is $\exists\mathbb R$-complete. The zeros form disjoint paths. The ones form disjoint edges and six-cycles. Replacing six-cycles by squares gives an NP-complete problem over every field. With a forest of ones the criterion is graph coloring by the projective line.

The six-cycle construction realizes every affine scheme of finite type over the integers up to a smooth surjective projection. With five observations per row and column we realize every finite scheme over the rationals exactly. We also preserve rational solutions bijectively while requiring a smooth geometrically integral completion scheme with points over every completion of the rationals. Using the Diophantine definition of the integers in the rationals by Bhargava and Burungale, rational feasibility remains undecidable even under these geometric promises and a constant bandwidth bound on the observation graph.

Integer completion, with rank measured over the rationals, is NP-complete for arbitrary binary-encoded integer observations. Hardness holds for binary observations on a planar graph. We prove a polynomial bit bound by controlling powers of unipotent matrices in the modular group.
\end{abstract}


\clearpage
\tableofcontents
\clearpage

\section{Introduction}

How much arithmetic can be imposed by fixing individual entries of
a matrix of rank two? Consider the following two arrays of prescribed
ones, with a star for a blank.
\[
             \begin{pmatrix}1&1\\1&1\end{pmatrix}
            \qquad\qquad
             \begin{pmatrix}1&*&1\\1&1&*\\ *&1&1\end{pmatrix}.
\]
Each array by itself has a rank-one completion. Their different behavior
appears when rows and columns are connected to other arrays by zeros.
A row or column incident to a one must have a nonzero factor. At rank
two we can regard that factor as a direction in a plane together with
a scale. A zero can require a row and a column to have the same direction
without imposing any relation between their scales.

In the first array either the two row directions agree or the two column
directions agree. Using a fresh array each time, this choice can express
a Boolean clause. In the second array the scales cancel around a cycle
of length six. If we use the three row directions as a projective frame
and write $x,y,z$ for the three column coordinates, the equation becomes
\[
                         z(x-1)=x(y-1).
\]
Two copies already suffice to detect a field distinction.
The eight-by-eight matrix in Proposition~\ref{fld:small} has a
rank-two completion exactly when $x^2-x+1=0$ has a solution. In
particular it distinguishes $\mathbb C$ from $\mathbb R$.
With additional labels the cycle equation can implement multiplication.
The difficulty is to make a single set of observations work when inputs
are zero, coincide with frame points or satisfy accidental equalities.
We give constructions that handle these cases without first knowing a
solution. They yield the following result.

\begin{mainthm}[Fields]\label{main:A}
Fix a field $F$. Deciding rank-at-most-two completion over $F$ of a
partial matrix with observations in $\{0,1\}$ is polynomial-time
many-one equivalent to the existential theory of $F$ in the language
of rings with $0,1$. Hardness holds with at most four observations per
row and column, zeros forming disjoint paths and ones forming disjoint
edges and six-cycles. A fully observed identity block of order two may
be required.
\end{mainthm}

Here the graph of a set of positions has one vertex per row and per
column and one edge for each position. The two graphs in the statement
are on the same vertex set. The rank bound applies to the entire
completed rectangular array, with independent unknowns and no side
conditions on their values. In particular the theorem applies to
ordinary real matrix completion. The fixed threshold two already gives
$\exists\mathbb R$-completeness. For rational completion the translation
works in both directions without any number-theoretic hypothesis.
Using the recent Diophantine definitions of Bhargava and Burungale
\cite{BB,FLBB}, it gives undecidability over $\mathbb Q$ and over
each fixed totally real number field. The number-theoretic input is
explicitly isolated in Theorems~\ref{fld:arithhard} and
\ref{main:smoothwidth}.

Two comparisons put this assertion in perspective. The first changes
the admissible positions of the ones while keeping the rank and scalar
domain fixed. The second changes only the domain of the unknowns.

\begin{mainthm}[Short cycles]\label{main:B}
With a forest of ones the binary problem over a field is equivalent,
instance by instance, to coloring a quotient graph by the projective
line. For every fixed finite field it is $\mathrm{NP}$-complete already
with a matching of ones and three observations per row and column.
With only two observations per row and column every instance is feasible.
With components of ones restricted to edges and four-cycles the problem
is $\mathrm{NP}$-complete over \emph{every} fixed field, with four
observations per row and column.
\end{mainthm}

\begin{mainthm}[Integers]\label{main:C}
Given a partial matrix of binary-encoded integers, deciding whether it
has an integer completion of rational rank at most two is
$\mathrm{NP}$-complete. The same is true for exact rank two. Every
feasible instance has a witness with polynomial bit length, including
a pair of integral factors of inner dimension two. Hardness persists
for binary observations on a planar observation graph with at most
four entries prescribed per row and two per column.
\end{mainthm}

Theorem~\ref{main:C} answers the inner-dimension-two question in
\cite[open question 9]{GanzFront}. In that question the unknowns
are integral factors. For integer matrices this is equivalent to
requiring integral entries and measuring rank over the rationals,
as we recall in Lemma~\ref{int:factor}. For the at-most version,
the fixed inner dimensions over the integers now have a simple
classification. Dimension one is decidable in polynomial time by
divisibility and propagation. Dimension two is $\mathrm{NP}$-complete.
Each fixed dimension at least three gives a recursively enumerable
complete problem by \cite[Theorem~7]{Shitov} and the Diophantine
representation theorem \cite{FLDPR,FLMat}. For the passage from three
to larger dimensions use a fully specified identity direct summand
and observed zero cross blocks. Rank over $\mathbb Q$ adds across that
direct sum. A similar padding works over fields.

\subsection{A guide to the different reductions}

The four rows in Table~\ref{main:table} describe families of inputs.
The two finite-field hardness statements can have the same complexity
even though the constructions use different relations. In particular
no strict inclusion between $\mathrm{NP}$ and $\exists\mathbb R$
is presumed. The square family is independent of the choice of infinite
field as a set of yes instances. The six-cycle family can distinguish
infinite fields on the very same array.

\begin{table}[ht]
\centering\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}p{.27\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Ones & Remaining conditions & Consequence over fields\\
\midrule
Forest & Different colors across an edge & Loop test over infinite fields,
coloring over finite fields\\[4pt]
Squares and edges & An equality on at least one side of each square &
$\mathrm{NP}$-complete, partition certificate\\[4pt]
Six-cycles and edges & Products of three bracket ratios &
Equivalent to existential field arithmetic\\[4pt]
Cycles of a fixed even length $\ell\ge6$ and edges & The same products,
with common factors & Same equivalence, even at girth at least $\ell$\\
\bottomrule
\end{tabularx}
\caption{Rank at most two with binary observations. The hard families
use disjoint paths of zeros and degree at most four. A cycle in this
table is a whole component of the graph of ones.}
\label{main:table}
\end{table}

The arguments have three stages. First solve for scales with directions
held fixed. Propagation along a spanning forest leaves one multiplicative
equation per remaining edge. This removes the factor magnitudes without
a genericity assumption. Next choose a representation of field elements
by lines. Registers storing differences of two nonzero quantities make
all the sums meaningful, and a product through an additional free input
keeps the poles of the six-cycle formula out of the calculation.
Finally replace each repeated name by distinct occurrences joined by
zeros. Every terminal spends at most two observations on its own
cycle and at most two on copying. This proves the uniform part of
Theorem~\ref{main:A}. It works for all fields of size at least five
simultaneously. For the remaining finite fields the coloring reduction
suffices.

For integers a nonzero vector is a positive content times a primitive
vector. A nonzero determinant constrains the two contents to divide
an observed integer. Even after the contents are fixed, the primitive
vectors range over an infinite set. Complete each primitive vector to
a unimodular basis. Two choices of the second basis vector differ by
adding an arbitrary integral multiple of the first. This is why powers
of the single shear
\[
                         T=\begin{pmatrix}1&1\\0&1\end{pmatrix}
\]
enter the proof. A cycle now imposes an equation in matrices instead
of a scalar equation. We prove a bound on simultaneous solutions using
the order of cancellation in words in a free group. The argument
counts bits of an exponent rather than letters in its expansion. This
distinction is essential for observations written in binary.

\subsection{Which solutions does the matrix remember?}

There are at least three different possible outputs of a reduction.
It may preserve the existence of solutions over one field. It may
also give an explicit description of the set of completions over a
given solution. In favorable circumstances it can even preserve all
equations among the coordinates, including equations invisible on
field-valued points. We use the scheme of completions cut out by the
minors of order three to distinguish these assertions.

\begin{mainthm}[Realization]\label{main:D}
The following statements use binary observations with an identity
anchor.
\begin{enumerate}
\item Every affine scheme $S$ of finite type over $\mathbb Z$ has a
smooth surjective map onto it from a completion scheme of the form
in Theorem~\ref{main:A}. The source is a principal open in
$S\times\mathbb A^N$. Near each point of $S$ whose residue field has
at least five elements the map has a section.
\item Given an affine scheme $X$ of finite type over $\mathbb Q$ and
a finite set of its points, one can realize a schematically dense
principal open of $X$ as the entire rational completion scheme with
at most five observations per row and column. This open contains the
given points, all associated points and the images of all points over
formally real fields. In particular every finite $\mathbb Q$-scheme
occurs exactly.
\item Given rational polynomial equations in $m$ variables, one can
in polynomial time preserve the set of rational solutions bijectively
by a completion scheme smooth and geometrically integral of dimension
$m+1$ over $\mathbb Q$, with a point over every completion of $\mathbb Q$.
Five observations per row and column suffice.
\end{enumerate}
\end{mainthm}

The three assertions have different quantifiers. In the first, a
point of the original scheme can have many completions over it. In
the second, every point of the chosen open determines a unique
completion functorially. In the third, the bijection concerns rational
points, and a singular input may give a smooth output of larger
dimension. One cannot infer an isomorphism from that bijection.
Theorem~\ref{main:smoothwidth} combines local solubility and smoothness
with four observations, disjoint six-cycles and bounded bandwidth for
a recursively enumerable complete family. There the rational fibers
can again have free parameters.

A useful example of the geometric distinction arises much earlier,
before any arithmetic gates. A square contributes an equation which
is the product of two differences of directions. The irreducible
components of the reduced space are described by equality partitions.
Nevertheless a family of such arrangements has just two smooth
components and unbounded nilpotency index in characteristic two.
For these examples even lifting the intersection point through all
truncated discrete valuation rings fails to detect the mixed nilpotent
classes. The calculation in Section~\ref{main:nil} shows why an
analysis of field points alone would miss part of the completion
problem.

\subsection{Proof locations and assumptions}

Theorem~\ref{main:A} is Theorem~\ref{fld:main}, proved at the end of
Section~\ref{fld:projective}. Theorem~\ref{main:B} combines
Proposition~\ref{main:two} and Theorems~\ref{main:cycle},
\ref{main:subcubic} and \ref{main:bool}. Theorem~\ref{main:C} is
proved in Sections~\ref{int:section}--\ref{int:exact}. These sections
can be read after the coordinate conventions of
Section~\ref{main:coordinates}. Theorem~\ref{main:D} follows from
Corollary~\ref{fld:open}, Theorem~\ref{geo:open},
Corollary~\ref{geo:finite} and Theorem~\ref{geo:smooth}.

The proofs of these four statements do not require a solution to
Hilbert's tenth problem over $\mathbb Q$. That external input enters
when turning a reduction from rational polynomial equations into an
undecidability assertion. No assertion about decidability is deduced
merely from largeness of a scheme or the existence of many real
solutions. Computational bounds for transformations concern explicit
finite presentations. A method that writes a matrix in polynomial
time need not find any point of its completion scheme.

\section{Previous work and the model of observation}\label{main:lit}

\subsection{Independent blanks and affine constraints}

Buss, Frandsen and Shallit \cite{BFS} study the complexity of rank
problems for matrices with variables. If a variable can occur twice,
two entries can be required to agree without using an equation from
the rank bound. In generalized completion one can prescribe affine
linear forms as entries. Bl\"aser, Jindal, Ikenmeyer and Lysikov
\cite{Blaser} also study a border version of that problem, where
approximation by instances of bounded completion rank matters.
For the present problem, in contrast, projecting out the blank entries
must give an actual solution over the specified field. Even a rank-one
projection can have nonclosed image. For example
\[
                       \begin{pmatrix}t&1\\1&*\end{pmatrix}
\]
allows rank one over a field precisely when $t\ne0$. The existence
of solutions for all nonzero real $t$ says nothing about existence
at zero.

The distinction between repeated variables and single occurrences is
raised in entry A16 of the compendium of Schaefer, Cardinal and
Miltzow \cite{Compendium}, together with the question of fixed rank.
The relevant earlier independent-entry reduction is Shitov's
Theorem~7 \cite{Shitov}. It treats inner dimension three over
commutative rings. In particular fixed-rank real hardness above two
already follows from that result. It would be misleading to infer from
the formulation in a list of questions that every constant threshold
remained unresolved. Shitov also uses completion in the study of tensor
rank, a connection developed in a different direction by Derksen
\cite{Derksen}. A reduction making a tensor from a partial matrix need
not preserve a fixed rank threshold. We use no such preservation.

At the level of affine rank minimization, Majumdar \cite{FLmaj}
studies real existential completeness with a rank-three construction.
Theorem~\ref{main:A} also gives completeness for affine constraints at
threshold two. For hardness take the special affine equations fixing
observed entries. For membership substitute a two-coordinate product
for the unknown matrix in every affine constraint. This consequence
does not require simulating arbitrary affine constraints by the same
array dimensions.

\subsection{Graph representations and approximation}

Peeters \cite{Peeters} relates orthogonal representations over finite
fields to coloring. For the resulting hardness at thresholds at least
three in ordinary completion see also the discussion of Chawin and
Haviv \cite[Section~1]{Chawin}. The change to rank two has a particular
effect. After rotating the column coordinates, orthogonality of active
vectors becomes equality of directions. Were that the only constraint,
there would be no cross ratio. Exact prescribed nonzero values supply
the missing scale equations.

Positive semidefinite completion at threshold two already has an
NP-hardness theorem of Eisenberg-Nagy, Laurent and Varvitsiotis
\cite{FLpsd}. A positive semidefinite completion has one vector per
index, and its diagonal records squared norms. A general rectangular
completion has independent row and column vectors. Even putting an
identity on selected entries of an array does not impose a common
Gram representation on the remaining indices. Similarly, nonnegative
rank requires a different factor space. Kubjas and Mets\"alampi
\cite{Kubjas} discuss the differences between low ordinary and
nonnegative rank completions even for small patterns.

The approximation problems in \cite{Chawin} include bounded entry
error and additional conditions such as positive semidefiniteness or a
norm bound. Our ratio consequence in Section~\ref{fld:consequences}
concerns the minimum rank with \emph{exact} agreement at all observed
positions. It compares a feasible upper estimate to the integers two
and three. It does not supply a noise tolerance for arithmetic on
directions. A determinant can approach zero as two lines approach one
another, making the scales required for a unit observation arbitrarily
large.

\subsection{Generic completion and coordinate sections}

The algebraic matroid approach of Kir\'aly, Theran and Tomioka
\cite{KTT} organizes dependencies among observed coordinates.
Bernstein \cite{Bernstein} gives a combinatorial characterization of
independence for the rank-two matrix matroid. Typical and generic
completion ranks are studied by Bernstein, Blekherman and Sinn
\cite{Typical}. These questions concern the variation of observations
on a fixed support. In the present setting the prescribed tuple itself
is part of the problem. Repeated ones, and zeros on chains between
them, can put this tuple on a special locus. Dominance of the
projection to the observed coordinates would not guarantee that
a specified point belongs to its image. The recovery setting of
Bhojanapalli and Jain \cite{Universal} asks when observations suffice
uniformly under hypotheses on the original matrix. Here the input
comes with no original low-rank matrix.

On the zero edges the bracket equations are the familiar generators
of binomial edge ideals \cite{Binomial}. Compare the two-dimensional
orthogonal representation ideals of Herzog, Macchia, Saeedi Madani
and Welker \cite{Orthog} and the coordinate sections considered by
Conca and Welker \cite{CW}. In the active locus the zero equations
alone are especially simple, because none of the vectors can vanish.
The nonreduced examples below depend on imposing the ones as well.
They do not assert nonradicality of the ordinary binomial edge ideal.

The use of incidence to encode arithmetic has a long history.
For versions of von Staudt arithmetic in matroid representation see
K\"uhne, Pendavingh and Yashfe \cite{Staudt}. For schemes, Lee and
Vakil \cite{GEOLee} realize singularity types by incidence, in the
framework of Vakil \cite{GEOVakil}. Our projective line alone has
no point-line incidence calculus of the projective plane. The extra
relation comes from normalizing all the brackets on a bipartite cycle
to one. The separate construction with five observations uses actual
vectors and their inverse frames in order to avoid taking a quotient
by a change of coordinates.

\subsection{Arithmetic input and attribution}

The distinction between integral and rational solutions is central
to the earlier questions in \cite{GanzFront}. In particular that work
treats inner dimension three and explicitly asks about dimension two.
The present integer upper bound includes a direct proof using a
special case of simultaneous exponent equations. The group theory
behind this part has substantial prior literature. We explain the
alternative use of Lohrey and Zetzsche \cite{INTLZ} and the relation
to Diekert and Elder \cite{INTDE} in Section~\ref{int:cert}. The
Fibonacci bound for the related polygon problem also has a predecessor
in the frieze literature \cite{Cheah}. We distinguish it from the
claim that a prescribed sparse partial matrix forces an extremal
entry in every integral solution.

For rational points we use the results stated in the preprints
\cite{BB,FLBB} where indicated, with the totally real statement
referring specifically to Corollary~1.1(1) of the cited version.
The geometric reduction giving smooth locally soluble instances
has a different purpose from Poonen's reduction to smooth projective
varieties \cite{GEOPoonen}. Our target is an affine matrix completion
scheme with fixed rank bound and a controlled number of observations.
The local points are built into the construction. The rational-point
bijection before reducing the degree from five to four is proved
directly.

\section{Coordinates for completion}\label{main:coordinates}

\subsection{Three versions of the same problem}

Let $I$ and $J$ be disjoint finite sets. The instance $M$ consists of
$E\subset I\times J$ and a list $(b_{ij})_{ij\in E}$.
We call $I\sqcup J$ with edge set $E$ the observation graph. Its maximum
degree is the larger of the maximum number of observations in a row and
in a column. All prescribed entries count, including prescribed zeros.
A binary instance restricts the observations to $0,1$. The unknowns still
range over the full domain. Binary does not mean completion by a binary matrix.

We use explicit row and column sets and either a rectangular array or
a list of observations. These encodings have polynomially related sizes.
An output with a linear number of rows, columns and observations may
have quadratically many blanks. When a field is fixed and arbitrary
field elements have no agreed finite encoding, the decision problems
use only prime-ring observations specified by integers. The algebraic
assertions about individual matrices allow arbitrary coefficients.

Over a commutative base ring $R$ with identity containing the observations,
write $\mathcal X_M$ for the closed subscheme of affine space with one
coordinate for each blank, cut out by all three-row, three-column minors
of the filled array. All rings in geometric assertions are commutative
with identity. We will often use $\mathbb Z$ as base. The functor
$\mathcal X_M(S)$ of points in an $R$-algebra $S$ remembers the actual
entries, including possible nilpotents. Three separate questions arise.
\begin{enumerate}
\item Is there a point over a given field? This is the rank-at-most-two
decision problem.
\item Which scheme represents the points as the algebra varies? Here
eliminating an auxiliary variable requires a regular inverse.
\item Does an instance over $\mathbb Z$ have a point over $\mathbb Z$?
Equivalently, can it be completed in integers with rational rank at
most two? Passing from integral to rational points changes the problem.
\end{enumerate}

A factorization through two coordinates specifies row vectors $r_i$
and column vectors $c_j$ of length two with $r_i c_j=b_{ij}$ on $E$.
Such factors give a point by filling every entry with $r_i c_j$.
Over a field the converse follows by taking a basis of the column space
and padding a shorter factorization with zeros. Over general rings we
will use the converse in the following chart.

\begin{lemma}[Anchor]\label{main:anchor}
Suppose a completely observed two-by-two identity occurs in $M$.
Then for every algebra $S$, completions in $\mathcal X_M(S)$ are
naturally in bijection with factorizations satisfying the observations
and having the two anchor rows and two anchor columns equal to the
respective standard bases. The two maps are polynomial. Every field
completion in this chart has rank exactly two.
\end{lemma}
\begin{proof}
Permute the rows and columns so the completed matrix reads
\[
              \begin{pmatrix} I_2&B\\ A&D \end{pmatrix}.
\]
Each entry of $D-AB$ is a minor using both anchor rows and both anchor
columns. Modulo these entries the whole matrix is
$\binom{I_2}{A}(\begin{smallmatrix}I_2&B\end{smallmatrix})$,
so every three-by-three minor vanishes by Cauchy--Binet.
This is equality of ideals even after any observed coordinates have
been specialized. Reading off $A,B$ and multiplying back gives the
claimed inverses. The anchor minor is one.
\end{proof}

An \emph{independent anchor} is a new identity block with all entries
between the block and the old array left blank. Over a field adding
this block preserves the answer for rank at most two. Indeed, extend
any factors by the standard bases. Conversely restrict a completion to
the old rows and columns. It generally changes the number of completions.
With the independent anchor, distinct factors on the old vertices
are distinguishable from the entries in the new rows and columns.
Without it, a change of basis may preserve every entry.
The graph of the added observations is planar, has maximum degree two,
and consists of two disjoint edges of each of the two values. We omit
this block from graph parameters whenever we count the remaining factors.

We switch between dot products and determinants by writing
\[
 [u,v]=u_1v_2-u_2v_1,\qquad
 v=(-c_2,c_1),\qquad c=(v_2,-v_1)^{\mathsf T}.
\]
Thus $r c=[r,v]$. Both sides of the graph now carry vectors in one
plane. Brackets on edges are always evaluated with the row first,
even when traversing an edge from a column. Vanishing is symmetric.
The sign convention will matter for nonzero observations.

\subsection{Two easy bounds, on rank and on incidence}

The following comparison fixes the role played by the number two.
The rank-one test is classical \cite{HHW}. We include the argument
because its only additional ingredient at rank two will be the choice
of projective directions.

\begin{proposition}[Rank one]\label{main:rankone}
Over a field, let $H$ consist of the nonzero observations and their
endpoints. Call its vertices active. Rank at most one is feasible
exactly when no prescribed zero has two active endpoints and the
products of the observations on alternate edges agree around every
cycle of $H$. It suffices to test the fundamental cycles of one
spanning forest.
\end{proposition}
\begin{proof}
Write the entries as $s_i t_j$. All active scalars are nonzero. In
either alternating product each vertex contributes its scalar once.
Conversely choose the scalar one at the root of each tree. Traverse
the tree assigning the new scalar by dividing the observed entry by the
old scalar. For an edge outside the tree the alternating product test
on the resulting cycle forces exactly the missing equation. Scalars
zero outside $H$ take care of all remaining observations.
\end{proof}

For rational observations this gives a polynomial bit algorithm. Each
scalar before cancellation is a product and quotient of observations
from a simple path. Its numerator and denominator lengths are bounded
by the sum of the input lengths on the path, up to linear overhead.
There are polynomially many further multiplications and comparisons
of such expressions. With binary observations only the active-zero
test remains.

\begin{proposition}[Two observations]\label{main:two}
If the observation graph has maximum degree two, arbitrary observations
over any commutative ring admit a factorization through two coordinates.
In particular an integer input has an integer completion of rational
rank at most two.
\end{proposition}
\begin{proof}
On the rows put an edge between the two neighbors of each column of
degree two. After suppressing parallel edges this graph has maximum
degree two. A greedy coloring with three colors suffices. Use
$(1,0),(0,1),(1,1)$ for the three row vectors. Any two different choices
give an invertible two-row matrix since the determinant is $1$ or $-1$.
Solve the two equations at each degree-two column. For a column of
degree one use a coordinate in which the row has a one, and set the
other coordinate to zero. Set isolated columns to zero. All these
choices are independent.
\end{proof}

This proof also works whenever the columns have degree at most two
and the associated graph of row pairs has a supplied three-coloring.
With a larger palette over a field it suffices to supply a coloring
by distinct lines. A row may then occur in arbitrarily many columns.
Thus a separate bound on each side has content.

\subsection{The cycle test with moving directions}

Discard inactive vertices temporarily, retaining only the active vertices
and all observations between them. On this set let $Z$ be the graph of
observed zeros, including its isolated vertices. Contract every component
of $Z$ to obtain the multigraph $Q$ whose edges are the edges of $H$
after contraction. This retains loops. We write $\bar i$ for the class
of $i$. The graphs $H$ and $Q$ play different roles. In $Q$ we test
whether two directions can be equal. In $H$ we must match the numerical
scales at the original vertices. A cycle created only by contracting
zero edges has no scale equation of its own.

\begin{theorem}[Directions and scales]\label{main:cycle}
Over a field $F$, an instance has a completion of rank at most two if
and only if the following choices are possible.
\begin{enumerate}
\item Give $Q$ a proper coloring by points in $\mathbf P^1(F)$.
\item For each color choose a nonzero representative $u$. Write
$d_{ij}=[u_{\bar i},u_{\bar j}]$ for the determinant of the
representatives of the endpoint colors. For every simple cycle of $H$,
with alternate edge sets $C_+$ and $C_-$, require
\begin{equation}\label{main:balance}
       \prod_{e\in C_+}\frac{b_e}{d_e}
       =\prod_{e\in C_-}\frac{b_e}{d_e}.
\end{equation}
\end{enumerate}
The equations are independent of the representatives. A fundamental
cycle basis suffices. For fixed admissible directions, factors on the
active vertices are parametrized by one nonzero scalar per component
of $H$.
\end{theorem}
\begin{proof}
Every active vector is nonzero. A zero bracket of two such vectors
means equality of lines. A nonzero bracket requires distinct lines,
so the coloring is forced by any solution. Write the actual vectors
as the chosen representatives times scalar factors $s_i,t_j$. The
remaining equations are $s_i t_j=b_{ij}/d_{ij}$. Apply the tree
construction of Proposition~\ref{main:rankone} to these edges alone.
Each root scalar is free and uniquely determines all other scalars
in the tree. Rescaling a representative multiplies both alternating
products by the same factor, counting occurrences with multiplicity.
Finally, inactive vectors may all be set to zero. This last choice
establishes existence and makes no assertion about the full set of
solutions at inactive vertices.
\end{proof}

For binary instances write $E_0,E_1$ for the two edge sets. We refer
to $H$ as the graph of ones. In this case \eqref{main:balance} says
that the alternating products of the determinants themselves agree.
The equation explains why a cycle of arbitrary nonzero entries cannot
in general be treated as a cycle of ones. With four edges one obtains
a prescribed ratio of products in place of equality.

\section{Forests, coloring and counting}\label{main:color}

\subsection{The exact incidence threshold over finite fields}

When $H$ is a forest the equations \eqref{main:balance} disappear. Over
a field with $q$ elements this leaves proper $(q+1)$-colorability of
$Q$, since the directions are $(1,t)$ and $(0,1)$ up to scale. Over
an infinite field it leaves only a loop test. Contraction in this
statement can create vertices of arbitrarily large degree. Here is a
converse that takes advantage of precisely this feature.

\begin{lemma}[A graph as a sparse pattern]\label{main:encode}
Given a finite simple graph $G$, one can construct a binary instance
of maximum observation degree three, in linear list size, with the
following properties.
\begin{enumerate}
\item Every vertex is active. The ones are a matching and the zeros
are disjoint paths.
\item Its quotient $Q$ is $G$ with some pendant vertices attached.
\item Given a plane drawing in combinatorial form, the construction
can preserve planarity of the observation graph.
\end{enumerate}
\end{lemma}
\begin{proof}
Orient each edge arbitrarily. For it make two new vertices, a row
belonging to the tail and a column belonging to the head, with a one
between them. Each vertex of $G$ now owns a list of distinct
occurrences, one for each incident edge. Give an isolated vertex a
single new row. For every list connect successive occurrences by
observed zeros. When both are rows, insert an intermediate column on
the connection. When both are columns, insert an intermediate row.
When they lie on opposite sides, connect them directly. No zero
collides with an existing one, since the endpoints of an original
one belong to different lists.

Each intermediate vertex and each isolated original row still needs a
nonzero vector. Attach a fresh opposite vertex by a one to each of
these vertices. Every vertex now has one incident one and at most two
incident zeros. Contracting the paths gives one vertex per list and
one per new leaf, with the indicated edges. The number of intermediate
vertices is at most the sum of the list lengths.

For planarity, first obtain a plane embedding if needed \cite{Planar}. Use disjoint disks about the vertices with the old edges
arriving at the boundary. Take the list in boundary order, breaking
the cyclic order at any gap. Draw the path just inside the boundary,
placing its additional leaves in the interior in disjoint small
neighborhoods. Each original edge follows its old arc outside the disks.
\end{proof}

\begin{theorem}[Degree three]\label{main:subcubic}
Over each fixed finite field, binary rank-at-most-two completion is
$\mathrm{NP}$-complete even with at most three observations per row
and column, disjoint zero paths and a matching of ones. An independent
anchor is allowed. Over the two-element field the result holds for
planar observation graphs. Over any field with at least three elements,
a planar observation graph with a forest of ones is feasible exactly
when $Q$ has no loop.
\end{theorem}
\begin{proof}
Use the lemma. Pendant colors can always be chosen after their
neighbors. Thus feasibility is exactly $(q+1)$-colorability of $G$.
For $q=2$ start with planar three-colorability \cite{GJS}. For larger
$q$ join the input graph of three-colorability to a clique on $q-2$
vertices, adjacent to every old vertex. This leaves exactly three
available colors on the old graph. The field is fixed, so listing the
factors certifies a yes instance in polynomial time. The anchor
assertion follows from Lemma~\ref{main:anchor} and its discussion.

In the planar case deleting inactive vertices and contracting zero
edges preserve planarity. In the absence of a loop the underlying
simple graph is four-colorable by the four-color theorem \cite{Four}.
There are at least four available directions. A loop precludes every
proper coloring.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.15cm,y=.87cm,
 r/.style={circle,draw=ink,fill=ink!9,minimum size=6mm,inner sep=1pt},
 c/.style={rectangle,draw=sea,fill=sea!10,minimum size=6mm,inner sep=1pt},
 zeroedge/.style={draw=black!70,dashed,thick},o/.style={draw=ink,very thick}]
\node[r] (a) at (0,0) {$r$};
\node[c] (t) at (1.4,0) {$t$};
\node[r] (b) at (2.8,0) {$s$};
\node[c] (d) at (4.2,0) {$d$};
\node[c] (j) at (0,1.45) {$j$};
\node[c] (k) at (2.8,1.45) {$k$};
\node[r] (l) at (4.2,1.45) {$l$};
\node[r] (p) at (1.4,-1.32) {$p$};
\draw[zeroedge] (a)--(t)--(b)--(d);
\draw[o] (a)--(j) (b)--(k) (d)--(l) (t)--(p);
\draw[->,thick] (4.95,0)--(6,0);
\node[r] (q) at (8,0) {$v$};
\foreach \i/\x in {j/6.6,k/8,l/9.4}
{\node at (\x,1.45) (\i2) {$\bar{\i}$};\draw[o](q)--(\i2);}
\node (p2) at (8,-1.32) {$\bar p$};\draw[o](q)--(p2);
\end{tikzpicture}
\caption{Replacing a vertex with two outgoing edges and one incoming
edge. Circles on the left denote rows, squares denote columns. The
dashed path of zeros equates directions. The solid one to $p$ prevents
$t$ from vanishing and contributes a pendant color after contraction.}
\label{main:star}
\end{figure}

Here planarity refers to the full bipartite graph. The matching of ones
alone is always planar. Similarly, acyclicity of the entire observation
graph would prevent the quotient from reproducing an arbitrary graph.

\begin{example}
Take the three-by-three pattern
\[
      \begin{pmatrix}1&0&*\\0&0&1\\ *&1&*\end{pmatrix}.
\]
All vertices are active and the ones are a matching. The first row
and first column are connected by three zeros through the second column
and second row. The first one becomes a loop. Thus even arbitrarily many
available directions need not suffice. Deleting the one in the last
row makes the second column inactive. Its two zero observations then
impose no relation on the first two rows for purposes of feasibility.
The obstruction disappears.
\end{example}

\subsection{Recovering the scheme}

We next keep an independent anchor and assume that all the other
vertices are active. Graphs and counts in this subsection concern the
vertices outside the anchor. This convention avoids a spurious change
of basis in every point count.

Write $U_Q$ for the open subscheme of
$(\mathbf P^1_{\mathbb Z})^{V(Q)}$ on which adjacent lines are
complementary. Lines are locally free rank-one direct summands in a
trivial plane, and complementarity says the sum map of the two
summands is invertible. A loop gives the empty scheme. In local
coordinates, the condition on an edge is that the bracket of two
local generators be a unit. In $U_Q$ impose the alternating equations
\eqref{main:balance} with $b_e=1$ to obtain $B_M$. Since the ratios
around cycles are unchanged by a change of generators, this is well
defined over $\mathbb Z$.

\begin{proposition}[The factors over a configuration]\label{main:torus}
Let $c$ be the number of connected components of $H$. With the above
conventions the completion scheme over $B_M$ is the fiber product of
$c$ bundles of generators of lines, one line for a chosen root vertex
in each component. In particular it is Zariski locally a product with
$\mathbb G_m^c$. This holds for arbitrary graphs of ones.
\end{proposition}
\begin{proof}
By Lemma~\ref{main:anchor}, the unknowns are vectors. A one pairs
two vectors into a basis. In particular each vector generates a line
summand. If the bracket of two such vectors vanishes, write the second
in a basis starting with the first. Its second coordinate is zero and
its first coordinate must be a unit, by unimodularity. Thus even over
rings the two lines are the same. The vectors give a point of $U_Q$,
and the cycle equations follow locally by multiplying the observed
brackets. We retain the actual generating vector at each root.

In the other direction, over a scheme mapping to $B_M$ take these
generating vectors. Given a generator at one end of a tree edge, its
bracket pairing with the opposite line in the prescribed order is an
isomorphism of that line onto the structure sheaf. Take the preimage
of one. This determines a generator there. It involves no choice of a
global trivialization of the opposite line. The resulting vectors on
the spanning forest satisfy every other one by the corresponding
fundamental cycle equation. Zeros hold by equality of lines. The
constructions commute with base change and are mutually inverse.
Trivialize the root lines locally for the last assertion.
\end{proof}

In particular, the cycles used in this definition may be restricted
to fundamental cycles scheme-theoretically. Another way to see this is
to perform the tree normalization on an open cover with chosen frames.
Each remaining edge contributes one residual unit that must equal one.
Every alternating cycle ratio is a Laurent monomial in these residual
units.

\begin{theorem}[Chromatic formula]\label{main:chromatic}
For a forest of ones $B_M=U_Q$. Unless there is a loop, the completion
scheme is smooth over $\mathbb Z$ of relative dimension $n+c$, where
$n=|V(Q)|$, and its geometric fibers are integral. Over a field $K$ its
class in the Grothendieck ring of varieties is
\begin{equation}\label{main:motif}
        [\mathcal X_{M,K}]=(\mathbb L-1)^c P_Q(\mathbb L+1),
\end{equation}
where $\mathbb L=[\mathbb A^1_K]$ and $P_Q$ is the chromatic polynomial.
For a finite local ring $S$ with maximal ideal $\mathfrak m$ and
residue field of order $q$,
\begin{equation}\label{main:localcount}
  |\mathcal X_M(S)|=|S^\times|^c\,|\mathfrak m|^n P_Q(q+1).
\end{equation}
Both formulas give zero in the loop case.
\end{theorem}
\begin{proof}
The configuration space is an open subscheme of a product of projective
lines. If there is no loop it contains the configuration of pairwise
distinct points over every algebraically closed field. Smoothness and
geometric integrality follow from this open description and the local
product of Proposition~\ref{main:torus}. In particular any two nonempty
trivializing opens in a geometric fiber meet in the base, and their
inverse images meet as well.

For the class calculation we use the relations
$[V]=[W]+[V\setminus W]$ for closed $W$ and $[V][W]=[V\times W]$.
The local product contributes $(\mathbb L-1)^c$ by a finite
stratification. In the configuration space for $Q$ with an edge
deleted, equality at its endpoints cuts out the configuration space
for the contracted graph. Removing it gives $U_Q$. This is precisely
deletion and contraction, with the edgeless initial value
$(\mathbb L+1)^n$ and the loop value zero. The calculation is the
scissor relation version of coloring by points of a space, as in
\cite{EulerColor} for Euler characteristics.

Over $S$ a residue direction has $|\mathfrak m|$ lifts, by using an
affine chart at that direction. Complementarity holds exactly for
distinct reductions. Each root line is free and admits $|S^\times|$
generators. Multiplication proves \eqref{main:localcount}.
\end{proof}

\begin{corollary}\label{main:sharpP}
For each fixed finite field, counting rank-two completions is
$\#\mathrm P$-complete under polynomial-time counting reductions even
in the anchored degree-three family of Theorem~\ref{main:subcubic}.
\end{corollary}
\begin{proof}
Guess the entries in a fixed injective binary encoding, reject invalid
codes and check rank by elimination. Every valid completed matrix has
one accepting computation. Apply Lemma~\ref{main:encode} to $G$ and
add an independent anchor. If $h$ new leaves were added and $G$ had
$m$ edges, the answer by Theorem~\ref{main:chromatic} is
\[
          (q-1)^{m+h}q^h P_G(q+1).
\]
Indeed, $c=m+h$ and each pendant color has $q$ choices. The displayed
multiplier has polynomial bit length, is nonzero and is known from
the construction. Exact division recovers the number of colorings.
Counting proper colorings with any fixed number at least three is
$\#\mathrm P$-complete \cite{CountColor}.
\end{proof}

\begin{proposition}\label{main:semilocal}
Let $S$ be a nonzero commutative semilocal ring. For a binary pattern
with a forest of ones, feasibility of the size-three minor equations
over $S$ is equivalent to factorization through two coordinates there.
Both hold exactly when $Q$ is colorable by the projective line of every
residue field at a maximal ideal. Inactive vertices are allowed.
\end{proposition}
\begin{proof}
Reduction gives the field condition and a factorization suffices for
the minors. Conversely choose representatives for the colors separately
over each residue field. Lift the two coordinates at each vertex of $Q$
simultaneously by the Chinese remainder theorem. Adjacent representatives
have determinant outside every maximal ideal, hence a unit. Use the same
lift throughout each zero component. Propagate scales on the forest
using unit division and put inactive vectors equal to zero.
\end{proof}

\subsection{A test using graph products}

Let $M(G)$ be the matrix of Lemma~\ref{main:encode} with an independent anchor. Form
the categorical graph product $G\times G'$ on pairs of vertices, with
an edge when both projections are edges. This operation is applied
before forming the partial matrix.

\begin{corollary}
Over $\mathbb F_2$, $M(G\times G')$ has a rank-two completion if and
only if $M(G)$ or $M(G')$ does. Over every finite field of order at
least four, there are graphs for which the product instance succeeds
but both separate instances fail.
\end{corollary}
\begin{proof}
The projections give one implication over all fields. For three colors
the other implication is the theorem of El-Zahar and Sauer \cite{EZS}.
For $q+1\ge5$ use Wrochna \cite[Corollary~4.2]{Wrochna} with color
count $q+1$ and parameters $k=2$, $n=q$. The hypotheses are
$q+1\ge n+1$, $q+1\ge 2k+1$, $q+1\ge5$ and $q+2\le nk$.
This gives graphs which individually require more than $q+1$ colors
but whose product has a $(q+1)$-coloring. Apply the equivalence for
the three matrices.
\end{proof}

This example concerns a product of the graphs before the addition of
any pendant vertices. No implication for Kronecker products of arrays
is used.

\section{Squares of ones encode Boolean choices}\label{main:squares}

\subsection{A criterion in terms of partitions}

Consider two row directions $A,B$ and two column directions $C,D$.
For this calculation the letters denote local generators. The identity
\begin{equation}\label{main:plucker}
 [A,C][B,D]-[A,D][B,C]=[A,B][C,D]
\end{equation}
is a two-by-two determinant expansion. If the four cross entries are
ones, the left side must vanish by \eqref{main:balance}. Over a field
this is a choice between two equalities of lines. Either the rows
coincide projectively or the columns do. All four cross pairs must
still be complementary. Conversely those requirements suffice for
the four observations. Over a ring it is the product on the right
that must vanish, and replacing this by a disjunction would change
the scheme.

We first specify when using just the squares accounts for every cycle.
Orient all edges of $H$ from rows to columns. Each cycle has a signed
incidence vector with coefficients $+1$ and $-1$ on alternate edges.
Say that the squares generate if these vectors for cycles of length
four generate the integral cycle lattice $\ker(\partial:\mathbb Z^{E_1}
\to\mathbb Z^{V(H)})$, where $\partial$ takes head minus tail. This
condition includes forests. It also includes chordal bipartite graphs,
where every cycle longer than four has a chord. Indeed a chord splits
a cycle into two shorter ones with cancelling chord coefficients.
Fundamental cycle vectors generate integrally, as is seen by eliminating
all edges outside a spanning forest and then pruning leaves. This is
related to the stronger polynomial generation question for the toric
ideal of a bipartite graph \cite{OH}. In our application all cross
brackets have already been inverted.

\begin{lemma}\label{main:integralcycles}
If the squares generate, their equations \eqref{main:plucker} cut out
$B_M$ in $U_Q$, including its scheme structure.
\end{lemma}
\begin{proof}
Locally choose generators. For an integral edge vector $a$ put
$d^a=\prod_e d_e^{a_e}$, a unit. The equation for a cycle is $d^a=1$.
The identities
\[
  d^{a+b}-1=d^a(d^b-1)+(d^a-1),\qquad
  d^{-a}-1=-d^{-a}(d^a-1)
\]
show that the ideal of equations from any generating list contains
all cycle equations. Multiplication by units converts the square
equations to \eqref{main:plucker}.
\end{proof}

This use of integer coefficients is important. Generation modulo two
would only express parities of edge multiplicities. Taking even powers
of a field element can lose information.

\begin{definition}
A partition $\pi$ of $V(Q)$ is admissible if no edge has both ends
in one block and for every square of $H$ at least one opposite pair
maps to a single block. The two vertices in such a pair may already
have the same image in $Q$.
\end{definition}

\begin{theorem}[Partition test]\label{main:partition}
For a binary pattern in which the squares generate, rank at most two
over $F$ is feasible exactly when some admissible partition has at most
$|\mathbf P^1(F)|$ blocks. In particular, the answer over an infinite
field is independent of the field. The same criterion applies over all
finite fields with $q+1\ge |V(Q)|$ as over infinite fields.
\end{theorem}
\begin{proof}
Take the partition by equality of directions in a solution. Equation
\eqref{main:plucker} gives the required alternative at every square.
Conversely assign distinct directions to distinct blocks, and apply
Lemma~\ref{main:integralcycles} and Theorem~\ref{main:cycle}.
\end{proof}

The partition is a polynomial certificate. There are at most
$|I|^2|J|^2$ squares to test. For an infinite field no elements of
the field need be named by the verifier. The generation hypothesis
can itself be tested in polynomial time. Project the square vectors
onto the coordinates outside a spanning forest. The projection on
the cycle lattice is an integral isomorphism by the fundamental cycle
description. Check that the image spans the full integer lattice by
Smith normal form \cite{KB}.

\subsection{From one change of color to a clause}

\begin{theorem}[Squares suffice for Boolean hardness]\label{main:bool}
Over every fixed field, binary rank-at-most-two completion is
$\mathrm{NP}$-complete under the simultaneous restrictions
\begin{enumerate}
\item at most four observations per row and per column,
\item disjoint paths of zeros,
\item every nontrivial component of the ones is an edge or a square.
\end{enumerate}
The conclusion holds with an independent identity anchor, hence also
for exact rank two on that family. The same reduction from three-literal
satisfiability works for all fields with at least three elements.
\end{theorem}
\begin{proof}
Membership follows from the partition test. For the two-element field
Theorem~\ref{main:subcubic} already suffices. For the other fields there
are at least four directions. Work initially with names for lines,
each of which can be used repeatedly. A single edge between names
requires them to be different. A square with rows $A,B$ and columns
$C,D$ requires all cross inequalities and
\[
                 (A=B)\ \lor\ (C=D).
\]
We explain the removal of repeated names below.

Choose two names $T,F_0$ and impose $T\ne F_0$. Give each propositional
variable $i$ a name $Y_i$. For a clause with three literals introduce
four new names $u_0,u_1,u_2,u_3$, used only for this clause, and require
$u_0\ne u_3$. For its $j$th literal on variable $i$ take the square
\[
  \begin{array}{c|cc}
           &u_{j-1}&u_j\\\hline
      Y_i  &1&1\\
      L_j  &1&1
  \end{array}
   \qquad
   L_j=\begin{cases}
         T&\text{for a positive literal},\\
         F_0&\text{for a negative literal}.
       \end{cases}
\]
The end inequality forces some consecutive pair to differ. At that
position the square forces $Y_i=L_j$. Assign true to every variable
with $Y_i=T$, false to those with $Y_i=F_0$, and arbitrary values to
the others. No variable receives contradictory prescriptions and each
clause has a satisfied literal. In particular no restriction that
$Y_i$ take only two values is needed for soundness.

Conversely, use $T,F_0$ as the truth values and choose two other
distinct directions $P,R$. In each clause select one true position
$j$. Give $u_k$ the value $P$ for $k<j$ and $R$ for $k\ge j$.
All cross inequalities hold. The only square whose columns differ
has equal rows. This proves completeness using just four directions.

Make every occurrence in an edge or a square a fresh vertex. To tie
occurrences of the same name together use the path construction in
Lemma~\ref{main:encode}. In this reduction a name is never used on
both sides of one component of ones, so a direct zero cannot collide
with a one. An inserted vertex is activated by a fresh leaf whose
line can always be chosen different from its neighbor's. Each
occurrence has at most two incident ones and at most two incident
zeros. Every inserted vertex has degree three. Zeros force exactly
the desired identifications, and the scale equations for separate
components can be solved independently by Theorem~\ref{main:cycle}.
The construction is linear in the list of literal occurrences after
unused variables have been removed. We use the classical
$\mathrm{NP}$-completeness of three-literal satisfiability \cite{GJ}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.15cm,y=1cm]
\foreach \j/\y/\t in {0/0/P,1/3/P,2/6/R,3/9/R}{
\node[draw=sea,rounded corners,fill=sea!7,minimum width=14mm] at (\y,0) (u\j) {$u_{\j}=\t$};}
\draw[thick,ink] (u0)--node[above]{$=$}(u1);
\draw[very thick,sea,->] (u1)--node[above]{$\ne$}(u2);
\draw[thick,ink] (u2)--node[above]{$=$}(u3);
\node[ink] at (1.5,-.8) {$Y_i,\ T$};
\node[sea] at (4.5,-.8) {$Y_j=F_0$};
\node[ink] at (7.5,-.8) {$Y_k,\ T$};
\end{tikzpicture}
\caption{The clause $i\lor\neg j\lor k$ with the middle literal selected.
Each segment represents one square, with its two column names above
and its row names below. The middle square permits the change from
$P$ to $R$. The other two squares work for either truth value.}
\end{figure}

\begin{corollary}
Deciding binary rank-at-most-two completion on the class where the
squares generate is $\mathrm{NP}$-complete over each fixed field.
The conclusion also holds on chordal bipartite graphs of ones.
\end{corollary}
\begin{proof}
Use Theorem~\ref{main:bool} for hardness. For membership use the
partition certificate. If recognition of the class is included, one
can test chordality in the bipartite sense directly. For each induced
path $a,b,c,d$ of length three, delete $b,c$, all other neighbors of
$b$ except $a$, and all other neighbors of $c$ except $d$. Test for
a path from $a$ to $d$ in what remains. A shortest such path is induced
and has odd length at least three. Together with the original path
it gives an induced cycle of length at least six. Conversely any such
cycle survives the test for four consecutive vertices on it.
\end{proof}

\subsection{The reduced geometry of the partition test}

Fix an independent anchor and suppose all remaining vertices are active.
Write $\Pi$ for the set of admissible partitions and
$(z)_k=z(z-1)\cdots(z-k+1)$, with $(z)_0=1$. Let
\[
                 A_M(z)=\sum_{\pi\in\Pi}(z)_{|\pi|}.
\]
In the forest case this is the expansion of the chromatic polynomial
by the number of distinct colors. It can also count solutions to many
simultaneous disjunctions.

\begin{theorem}\label{main:strata}
If the squares generate, the following statements hold.
\begin{enumerate}
\item Over every field $K$,
\[
    [(\mathcal X_{M,K})_{\mathrm{red}}]
              =(\mathbb L-1)^c A_M(\mathbb L+1).
\]
In particular the point count over $\mathbb F_q$ is
$(q-1)^c A_M(q+1)$.
\item Geometric irreducible components correspond to admissible
partitions maximal under refinement, that is, admitting no strictly
finer admissible partition. Each component associated to $\pi$ is
defined over the ground field and with its reduced structure is smooth
and rational of dimension $|\pi|+c$.
\item Intersections of these reduced components taken as closed
subschemes of the completion scheme are either empty or smooth, with
the partition obtained by imposing all their equalities.
\end{enumerate}
\end{theorem}
\begin{proof}
For a partition $\pi$ impose equality within its blocks in $U_Q$ to
get a closed subscheme $D_\pi$. It is empty if an edge becomes a loop.
Otherwise it is the open configuration space of the quotient graph.
For admissible $\pi$, at every square at least one factor of
\eqref{main:plucker} vanishes identically on $D_\pi$. Consequently it
lies scheme-theoretically in $B_M$. The union covers its underlying
space, by applying the partition test to the directions at each point
over its residue field. The same is true after pullback to the torus
bundle.

Stratify by the \emph{exact} equality relation. The base stratum at
$\pi$ consists of $|\pi|$ labelled pairwise distinct points of a
projective line. This is the configuration space for the complete
graph, with class $(\mathbb L+1)_{|\pi|}$ by deletion and contraction.
Summing the contributions of the bundles proves the first assertion.

Every nonempty $D_\pi$ is geometrically integral. Its generic
directions on different blocks are distinct. Hence containment in
another such locus is precisely reverse containment of the imposed
equalities. This proves the indexing assertion. Each base is smooth
and rational as an open in a product of projective lines. A nonempty
open trivializing the root line bundles proves rationality of the
total space, and local triviality gives smoothness and the dimension.
Finally, simultaneous diagonal conditions impose their transitive
closure as equations, even on points over rings. They either identify
two ends of an edge or give precisely the indicated configuration
space. Formation of the intersection commutes with pullback.
\end{proof}

The description of components does not imply that the ideal of the
completion scheme is an intersection of their prime ideals. A product
of two linear differences is a reduced equation when the factors are
independent. Several such products can have dependencies that leave
nilpotents in the quotient. We examine this phenomenon next.

\section{A square family with unbounded nilpotence}\label{main:nil}

Here is a test of how much scheme structure is lost by the partition
criterion. We give examples with just two smooth geometric components.
The point count over every finite field has one polynomial formula.
Even the counts over truncated discrete valuation rings admit a uniform
formula near the intersection. Yet the nilpotency index on this
intersection can be made arbitrarily large in characteristic two,
and the integral model need not be flat.

\subsection{A pair of lists}

Fix $d\ge2$ and make two lists of names
\[
             A_0,\ldots,A_d,\qquad B_0,\ldots,B_d.
\]
For every unordered pair of distinct indices $i,j$ make a separate
square with row names $A_i,A_j$ and column names $B_i,B_j$. Use fresh
occurrences, and join the $d$ occurrences of each name in a path as
in Theorem~\ref{main:bool}. They are on the same side, so each of
the $d-1$ joins needs an intermediate vertex with a private leaf.
Adjoin an independent anchor. Denote the pattern by $M_d$ and put
\begin{equation}\label{main:hc}
    h=2(d+1)(d-1),\qquad c=\binom{d+1}{2}+h.
\end{equation}
There are $h$ leaves and $c$ components of the ones outside the anchor.
The maximum observation degree is four, and only three when $d=2$.
Every pair $A_i,B_j$ is required to be complementary, even when $i=j$.

\begin{proposition}\label{main:twolists}
The geometric support of the completion scheme is the union of two
smooth irreducible loci, on which respectively the $A$ list or the
$B$ list is constant. Each has dimension $d+2+h+c$, and they meet
in dimension $2+h+c$. The point count over $\mathbb F_q$ is
\[
         (q-1)^c q^h (q+1)\big(2q^{d+1}-q\big).
\]
\end{proposition}
\begin{proof}
If $A_i\ne A_j$, then $B_i=B_j$. For any $k$, $A_k$ differs from
at least one of $A_i,A_j$, so $B_k$ has that same value. Conversely
constancy on either list suffices once the cross inequalities hold.
With one list constant we are left with an open set in a product of
$d+2$ projective lines, and with both constant in a product of two.
Each leaf contributes a line distinct from one given line, and each
root a frame for its line. This gives the dimensions, integrality and
smoothness, and the two alternatives are distinct over an algebraic
closure. With the $A$ list constant there are $(q+1)q^{d+1}$ choices
before the leaves and scales, and with both constant there are
$(q+1)q$. Inclusion and exclusion gives the formula.
\end{proof}

\subsection{The local algebra over the integers}

Use the affine chart with generators $(1,t)$. Write the two lists of
slopes as
\[
            a,\ a+x_1,\ldots,a+x_d,\qquad
            b,\ b+y_1,\ldots,b+y_d.
\]
At the point where $a=0$, $b=1$ and all $x_i,y_i$ vanish, choose each
leaf slope from $\{0,1\}$ different from its neighbor's, and all root
scales equal to one. This defines an integral section, denoted $p$.
In this chart the square with indices $0,i$ imposes $x_i y_i=0$.
The square with indices $i,j$ imposes
$(x_i-x_j)(y_i-y_j)=0$. Consequently the transverse algebra is
\begin{equation}\label{main:algebra}
 R_d=\mathbb Z[x_1,\ldots,x_d,y_1,\ldots,y_d]/
 (x_i y_i,\ x_i y_j+x_j y_i\ (i<j)),
\end{equation}
where the first list of generators ranges over every $i$. More precisely,
the chart is an open subscheme of
$\operatorname{Spec}R_d\times\mathbb A^{2+h}\times\mathbb G_m^c$.
The open conditions just invert the required differences of slopes.
This description is an isomorphism by Proposition~\ref{main:torus}.
In particular no equation for an unobserved entry remains to be imposed.

\begin{lemma}[Mixed monomials]\label{main:mixed}
Give $R_d$ its bidegree by total $x$ and total $y$ degree and its
additional multidegree by index, counting $x_i$ and $y_i$ together.
The pure pieces are polynomial rings in their respective variables.
In bidegree $(r,s)$ with $r,s>0$ the following is the full list of
additive groups for each index multidegree.
\begin{enumerate}
\item A repeated index gives zero.
\item A set of $r+s=2$ distinct indices gives $\mathbb Z$.
\item A set of $r+s\ge3$ distinct indices gives $\mathbb Z/2\mathbb Z$.
\end{enumerate}
In the last two cases any monomial of the given degrees is a generator.
\end{lemma}
\begin{proof}
All relations respect the stated gradings. If both types occur at the
same index the product is zero. If the repetition is $x_i^2$, use one
factor $y_j$ and replace $x_i y_j$ by $-x_j y_i$. This leaves a factor
$x_i y_i$. The same argument applies to $y_i^2$.

On a squarefree support of size $r+s$ the monomials are indexed by
$r$-subsets, the positions occupied by the $x$'s. Two adjacent subsets,
differing by one exchange, give generators whose sum is zero. These
are all relations in the presentation of this piece, since multiplying
the defining quadrics by monomials gives exactly these relations.
The exchange graph is connected by successive replacements. For two
indices it is a single edge and gives a free cyclic group. For three
or more indices it contains a triangle. If $s\ge2$, fix $r-1$ positions
and vary the last one among three choices. If $s=1$ use complements.
Going around the triangle kills twice the generator. Sending all
monomials of that support and bidegree to one in $\mathbb Z/2\mathbb Z$
respects all relations, proving that the generator survives.
\end{proof}

\begin{theorem}[Characteristic dependence]\label{main:index}
At the point $p$ of the fiber over a field $K$, the nilradical of
the local ring has nilpotency index
\[
 \begin{cases}
  2 &\text{if }\operatorname{char} K\ne2,\\
  \lfloor d/2\rfloor+1 &\text{if }\operatorname{char} K=2.
 \end{cases}
\]
The index means the least positive exponent giving the zero ideal.
For $d\ge3$ the integral completion scheme is not flat over $\mathbb Z$
at the reduction of $p$ modulo two.
\end{theorem}
\begin{proof}
Let $N$ be the ideal of all $x_i y_j$ in the fiber algebra. Killing
it gives the reduced union of the two coordinate spaces, since in the
polynomial ring the ideal of all mixed products is
$(x_1,\ldots,x_d)\cap(y_1,\ldots,y_d)$. A product of $k$ generators
of $N$ has support of size at most $d$ and total degree $2k$. For
$2k>d$ it vanishes by repetition, so $N$ is the nilradical.
The additive presentation in Lemma~\ref{main:mixed} tensors to the
field. Outside characteristic two all mixed terms of degree at least
three vanish, whereas $x_1y_2$ survives. In characteristic two,
\[
                (x_1 y_2)(x_3 y_4)\cdots(x_{2k-1}y_{2k})
\]
survives whenever $2k\le d$.

These nonvanishings persist after adjoining the smooth parameters and
passing to the indicated local ring. Specialize the smooth parameters
to their values at $p$. In the graded algebra an element outside the
homogeneous origin has nonzero constant term and cannot annihilate a
nonzero homogeneous element, by looking at its lowest degree. The same
argument over $\mathbb Z$ at the prime generated by $2$ and all the
variables uses an odd constant term on a class of order two. For
$d\ge3$ take $x_1 x_2 y_3$. Multiplication by two thus fails to be
injective in this local ring, which contradicts flatness.
\end{proof}

For $d=2$ the three equations in four transverse variables are
$xu=yv=xv+yu=0$. The element $xv$ is nonzero and square-zero in
every characteristic. The dimension at the indicated point is $19$,
and the tangent dimension is $21$, since the equations have no linear
parts there. Thus even subcubic observations suffice for nonreduced
completion schemes. There is also a way to get large indices in odd
characteristic without raising the observation degree.

\begin{corollary}
For every $k\ge1$ one binary pattern of maximum degree three has a
point of nilpotency index $k+1$ for its local nilradical over every
field. All its nontrivial components of ones are edges or squares.
\end{corollary}
\begin{proof}
Take $k$ disjoint copies of the part of $M_2$ outside its anchor and
give them a single independent anchor, leaving all other cross entries
free. By normalized factor coordinates this gives the product of the
$k$ schemes. In the indicated charts the sum of the $k$ extended
nilradicals has zero $(k+1)$st power by repetition of a factor.
The quotient is reduced, since it is an open subset of a product of
unions of coordinate spaces with smooth coordinate factors. Equivalently
its monomial ideal is squarefree. The tensor product of the $k$ nonzero
classes $xv$ is nonzero over a field and remains nonzero at the product
point by the same grading argument. It belongs to the $k$th power.
\end{proof}

\subsection{What truncated valuation rings detect}

The mixed algebra gives a way to compare two kinds of experiments
on a singular point. One can lift it along a single uniformizer, or
one can allow independent nilpotent parameters. In the former experiment
even the torsion calculation above is unnecessary.

\begin{proposition}\label{main:jet}
Let $S$ be a discrete valuation ring with residue field of order $q$,
uniformizer $\varpi$, and write $S_k=S/(\varpi^k)$ for $k\ge1$.
The number of lifts of the residue point $p$ of $M_d$ to $S_k$ is
one for $k=1$ and, for $k\ge2$, is
\[
 q^{(k-1)(2+h+c)}q^{dk}
                \big(1+(k-2)(1-q^{-d})\big).
\]
\end{proposition}
\begin{proof}
For a vector $x$ let $\nu(x)$ be the minimum of the coordinate
valuations, truncated at $k$. The equations in \eqref{main:algebra}
are equivalent in $S_k$ to
\[
                       \nu(x)+\nu(y)\ge k .
\]
Sufficiency follows by multiplication. Otherwise divide representatives
by their respective minimal powers and reduce the equations after
removing the common power. Over the residue field this gives two
nonzero vectors $X,Y$ satisfying all the equations. A nonzero $X_i$
implies $Y_i=0$ by the diagonal relation, and then $Y_j=0$ for every
$j$ by the mixed relations. This is impossible.

Without a specified reduction the number of pairs of length $d$ at
precision $k$ is therefore
\[
 \begin{aligned}
 T_k&=q^{dk}+\sum_{i=0}^{k-1}
        (q^{d(k-i)}-q^{d(k-i-1)})q^{di}\\
    &=q^{dk}\big(1+k(1-q^{-d})\big).
 \end{aligned}
\]
The first term allows $x=0$ and the other terms fix $\nu(x)=i$.
Put $T_0=1$. At $p$ both vectors vanish modulo $\varpi$, so extracting
one power from each leaves the same problem at precision $k-2$ with
one free last digit per coordinate. Thus the transverse count is
$q^{2d}T_{k-2}$. The remaining $2+h+c$ parameters lift freely with
prescribed reduction. Every inverted difference is already a unit
modulo $\varpi$, so imposes no further restriction.
\end{proof}

In fact every solution over $S_k$ kills the whole mixed ideal $N$,
by the valuation inequality. Thus passing to the reduced coordinate
union gives exactly the same solutions in this chart over all these
test rings. In contrast take the quotient of $K[x_i,y_i]$ by the
relations of \eqref{main:algebra} and by all monomials of degree
greater than $d$. This is a local Artin algebra, and the tautological
choice of coordinates gives a lift of $p$ which detects every surviving
squarefree mixed class. Taking $d=2$ already distinguishes this test
from all one-parameter truncations. The degree bound on observations
and the simplicity of the point count conceal substantial differences
in the functor of points.

\section{Arithmetic in a rank-two completion}\label{fld:sec}

The next reduction keeps the entries binary, uses one independent variable for every blank, and places simultaneous restrictions on the positions of the zeros and of the ones. We write $\mathsf{ET}(F)$ for the decision problem for existential sentences of a fixed field $F$ in the language of rings with $0,1$. An integer in binary notation can stand for a term constructed using the two constants. This convention does not provide arbitrary constants from an extension field.

\begin{theorem}[Six-cycle realization]\label{fld:main}
Over every fixed field $F$ the following problem is polynomial-time many-one equivalent to $\mathsf{ET}(F)$. Decide whether a binary partial matrix has a completion over $F$ of rank at most two, subject to the restrictions
\begin{enumerate}
\item at most four observations in each row and each column,
\item the prescribed zeros form a disjoint union of paths,
\item every nontrivial connected component of the prescribed ones is a single edge or a cycle of length six.
\end{enumerate}
The matrix may have a prescribed identity block of size two, and one can then ask for rank exactly two. For all fields of cardinality at least five, a single transformation of the input sentence works simultaneously. For that transformation the numbers of vertices and observations are linear in the size of the elementary arithmetic presentation defined below.
\end{theorem}

Throughout the proof the graphs of the two colors have the same row and column vertices. A vertex isolated in one color can have incident edges in the other. In particular we impose no bound on the length of a zero path. The paths transmit values to arbitrarily many different constraints.

Here are the roles of the hypotheses. A specified one forces each endpoint vector to be nonzero. A specified zero between such endpoints identifies their projective classes. The scalar multiplying a representative at a vertex is still free. A single one edge consumes this freedom without requiring an equation beyond distinctness of the endpoint lines. On a six-cycle only five of the six scalar equations can be satisfied successively in this fashion. The sixth tests a product of three ratios. This product will implement arithmetic.

The comparison with other rank models is useful at this point. An affine linear observation may involve many unknown entries at once, as in affine rank minimization \cite{FLmaj}. A positive semidefinite completion works with a Gram representation and can force norm constraints \cite{FLpsd}. Neither assumption is available here. Even specifying that two different blanks have equal values is forbidden by the input format. We must realize any such dependence through the rank bound and single-entry observations. The restrictions concern the observed positions, in contrast with parameters measuring a cover of the missing positions as in \cite{FLganian}.

\subsection{A unit presentation of existential formulas}

We first work in the field without matrices. An \emph{elementary arithmetic system} is a finite list of equations of the forms
\[
 x+y=z,\qquad xy=z,\qquad x=0,\qquad x=1,
\]
where a letter denotes a named field element. Several occurrences can refer to the same letter, even in a single equation. A \emph{unit system} allows addition, multiplication and pins to $1$, with every letter constrained to be a unit. Thus a zero cannot be named in a unit system over a field. For the geometric arguments a unit system over a ring is interpreted in the same way, requiring invertibility of every letter.

\begin{lemma}\label{fld:elementary}
Every existential sentence of the specified language has an effectively constructed elementary arithmetic system of size linear in the number of logical and arithmetic operations, variable occurrences and integer coefficient bits. The sentence is true exactly when the system has a solution. This construction is uniform in the field.
\end{lemma}
\begin{proof}
Evaluate each arithmetic term by naming its successive results. Use a zero wire and an addition equation to take negatives. Repeated doubling and addition build the absolute value of any binary integer, and one more addition equation handles its sign. Replace equality of two terms by the vanishing of their difference. For an occurrence of the atom $f=0$ introduce a bit $b$ and a witness $u$. Impose
\[
 b(b-1)=0,\qquad bf=0,\qquad (1-b)(fu-1)=0 .
\]
A field has only the two idempotents zero and one. At $b=1$ these conditions require $f=0$. At $b=0$ they require $f$ to be invertible. Both converse assignments exist. In the latter case choose $u=f^{-1}$, and in the former case one can take $u=0$. This argument is unchanged in characteristic two.

For negation of a truth value use $1-b$. For conjunction of $b,c$ use $bc$, and for disjunction use $1-(1-b)(1-c)$. These operations preserve the two-element set of truth values in every field. Impose truth of the outermost formula. Each displayed equation abbreviates a bounded number of elementary gates. There is no expansion into disjunctive normal form. The construction works as well on circuits with shared gates, by assigning a single name to each gate output.
\end{proof}

A direct way of avoiding zero intermediate sums is to add one generic constant to both sides of an equation. If one common constant must avoid all partial sums at once, the field-size requirement grows with the length of the equation. The next construction keeps the size requirement independent of that length.

\begin{lemma}[Translating partial sums]\label{fld:units}
An elementary arithmetic system can be converted to a unit system of linear size. Every solution of the latter gives a solution of the former over every field. Conversely every solution lifts over any field with at least five elements. No field parameters occur in the output.
\end{lemma}
\begin{proof}
Represent every original wire $x$ by a pair of units $x^+,x^-$ with interpreted value $x^+-x^-$. To lift $x$, choose $x^-$ outside $\{0,-x\}$ and set $x^+=x+x^-$. The choice is made once per wire. A pin to zero is enforced by identifying the two letters. A pin to one is enforced by $x^-+1=x^+$. The symbol $1$ can be a shared unit letter pinned to one. For addition use the equality of sums
\[
 x^++y^++z^-=x^-+y^-+z^+,
\]
and for multiplication use
\[
 x^+y^+ + x^-y^- + z^-=x^+y^- + x^-y^+ + z^+.
\]
Name each product by a unit multiplication gate. We need to compare the sums without ever naming a zero partial sum.

For a signed sum of units, store its current value as $a-b$ with both letters units. Start with $a=b=1$. To add a unit $t$ to the difference, take a new unit $s$ and impose the three unit additions
\begin{equation}\label{fld:walk}
 a+s=h,\qquad b+s=b',\qquad h+t=a'.
\end{equation}
Continue with $(a',b')$. To subtract $t$ interchange the roles of the two registers, so that the update becomes $a'=a+s$ and $b'=b+s+t$. At a positive step the only forbidden choices for $s$ are
\[
              0,\quad -a,\quad -b,\quad -a-t .
\]
For a negative step the last value is $-b-t$. Even if these values are all distinct there is a permissible choice in a field of size at least five. There is no condition on the new difference, which can vanish. Every step has its own parameter.

Read the left side with positive signs and the right side with negative signs. Require the two final letters to agree, by using the same variable for both. The difference changes by exactly the signed summand at each update, including the last one. Thus the unit system implies the required equality. In the converse direction any choices of the permitted shifts give coincident final values when the equation is true. No compatibility between choices for different equations is needed. There are at most six steps per gate equality.
\end{proof}

\begin{example}
Suppose that an intermediate sum is zero and the next term is a unit $t$. Both registers then have the same value $a$. The forbidden set for the positive step is contained in $\{0,-a,-a-t\}$. If the next term is instead the negative of the current nonzero sum, the forbidden value $-a-t$ coincides with $-b$. In neither situation does the construction need to test whether a sum vanishes. Such tests would complicate a description by one fixed family of observations.
\end{example}

\begin{remark}
The first lemma uses a field property at the truth-value step and another at the inverse witness. Over a ring with nontrivial idempotents a truth wire can run different branches on different summands. A nonzero element can also fail to be a unit. The ring assertions below concern equations on units or the solution schemes of specified patterns, with no extension of the logical equivalence to arbitrary rings.
\end{remark}

\section{From labelled lines to binary observations}\label{fld:projective}

We give a precise version of the copying argument. In addition to the field result we track all the free scalar choices, which will describe the scheme of the reduction on unit systems.

Use a vector in two coordinates at each row and at each column, with the observation at a row $u$ and a column $v$ read as
\[
 [u,v]=u_1v_2-u_2v_1 .
\]
We use the same coordinate order on both sides. This is the ordinary matrix product convention after replacing the column by $(v_2,-v_1)^{\mathsf T}$. At a prescribed $I_2$, the normalized row vectors of Lemma~\ref{main:anchor} are $e_1,e_2$, while the normalized column vectors in bracket coordinates are $e_2,-e_1$. The signs will matter when a distinguished endpoint is attached to the rest of the pattern.

A \emph{line label} asks that specified occurrences have the same projective value. Different labels are allowed to take the same value unless an extra requirement prevents this. A diagram consists of a finite disjoint union of bipartite even cycles and isolated edges. Disjointness refers to the vertices before identifying labels. Call these vertices terminals, assign a label to each, and regard the diagram edges as prescribed ones. We use only labels with at least one occurrence, and we allow repetitions within a component. To test that two labels are different over a field, add an isolated edge between fresh terminals for the two labels, one on each side.

\begin{lemma}[Occurrence paths]\label{fld:paths}
Every such diagram has a binary pattern of linear size with the following properties.
\begin{enumerate}
\item Its one graph is the given diagram together with disjoint single edges. Its zero graph is a union of paths, and the total degree is at most four.
\item Over a field, feasibility at rank at most two is equivalent to choosing one point of $\mathbb P^1$ for each label so that adjacent terminals have distinct points and the alternating product condition of Theorem~\ref{main:cycle} holds on each cycle.
\item If two labels called $0,\infty$ occur, a prescribed $I_2$ can be added with its first row on the path of $0$ and its second row on the path of $\infty$. This imposes precisely distinctness of the two reference labels in addition to the previous conditions. The bounds in the first assertion are unchanged, counting the two unit edges of the anchor among the single edges.
\end{enumerate}
\end{lemma}

\begin{proof}
For each label place its terminals in any linear order. Between consecutive terminals on opposite sides prescribe one zero edge, subject to the precaution below. For terminals on the same side insert one auxiliary vertex of the other side and prescribe a zero on each of the two new edges. When consecutive terminals on opposite sides are already joined by a one, omit the direct zero connection and insert two auxiliary vertices in alternating order to obtain a zero path of length three. One can simply use length three for all opposite-side connections. Give every auxiliary vertex a new private neighbor on the opposite side with a single one edge to this vertex. None of these private neighbors has any other incidence. These prescriptions cannot conflict.

Each terminal has at most two incident ones and at most two zeros. Each auxiliary vertex has one unit witness and two zeros. The zero edges give one path per label, with isolated vertices allowed. Every vertex on a path has a nonzero vector in any solution because of an incident one. Along the path the zero determinant forces the projective point to be fixed. The prescribed ones imply distinctness at their endpoints. Their alternating products on a cycle cancel the scalar representatives at each vertex, giving the claimed necessary conditions.

For sufficiency, take one nonzero representative per label. All representatives on a given path may be rescaled independently, since each zero persists under rescaling. On a single one edge choose the scale at the first endpoint freely and solve for the other using the nonzero determinant. Around a cycle do this successively. The final equation is exactly the alternating product condition. The auxiliary vertices can take the path representatives, and every private neighbor can be chosen with determinant one in the required orientation. The factors then specify a full completion.

For the last assertion start the two distinguished paths with the off-diagonal zeros of the anchor. Continue each path from its anchor row to its designated terminals, inserting auxiliary vertices as necessary. The two anchor columns are the other endpoints of the initial zero edges. The two ones in the anchor are separate components. No other one touches any anchor vertex. We may choose the standard normalized representatives at these vertices by sending the two distinct reference lines to the coordinate lines. Indeed a common invertible linear transformation multiplies each bracket by the same determinant, which cancels in the cycle conditions. The old components still admit their own scales. Each anchor row now has at most three entries prescribed and each anchor column has two. This proves all assertions.
\end{proof}

\subsection{The equation contributed by a cycle}

For the rest of the construction let the three row labels on a cycle be $R_0,R_1,R_2$ in cyclic order. Its column $C_i$ is incident to the rows with labels $R_i,R_{i+1}$, subscripts taken modulo three. When all adjacent brackets are nonzero, the cycle condition reads
\begin{equation}\label{fld:ratio}
 \prod_{i=0}^2 \frac{[R_i,C_i]}{[R_{i+1},C_i]}=1 ,
\end{equation}
where we temporarily use the labels to denote chosen representatives. In fact if $\alpha_i$ is the scale of the $i$th row and $\beta_i$ the scale of the $i$th column, one must have
\[
 \alpha_i\beta_i[R_i,C_i]
 =\alpha_{i+1}\beta_i[R_{i+1},C_i]=1.
\]
Dividing gives the next row scale from the preceding one. This explains why the ratios in \eqref{fld:ratio} use the same ordered row--column convention at both ends of an edge pair. Reading a directed walk of six determinants and reversing every second bracket would introduce an erroneous sign in odd characteristic.

Introduce labels $0,1,\infty$ and require the three pairwise distinctions. They determine a projective frame. Choose representatives
\[
              r_t=(1,t),\qquad r_\infty=(0,1).
\]
The notation $r_t$ here denotes a point representative in either orientation. In particular $r_0=(1,0)$ and $r_1=(1,1)$. Such a normalization exists since an invertible transformation can put the first and last reference lines on the axes, after which a diagonal rescaling sends the third to the line of $(1,1)$. If a matrix anchor has already been normalized, use the same calculation only to evaluate ratios. It does not alter the normalized anchor of the matrix.

An ordinary arithmetic label is required to differ from $\infty$ and $0$. It represents a finite nonzero value. Some auxiliary labels are required only to differ from $\infty$. For every test of distinctness we allocate fresh terminals. In particular, different six-cycles in the pattern never share a one edge or even an endpoint of a one edge.

\begin{lemma}[Three uses of one cycle]\label{fld:ratiolemma}
Take row labels $0,1,\infty$, in that order. The following table gives all conditions on the finite labels for the indicated cycles. Distinctions required by the cycle itself are included.
\[
\begin{array}{c|l}
 (C_0,C_1,C_2)&\text{condition}\\ \hline
 (\infty,x,y)& y=x-1,\quad y\ne0\\
 (\infty,0,m)& m=-1\\
 (x,y,z)& x\ne0,1,\quad y\ne1,\quad z\ne0,\quad
                         z(x-1)=x(y-1).
\end{array}
\]
\end{lemma}
\begin{proof}
For finite $u,v$ one has $[r_u,r_v]=v-u$, while $[r_u,r_\infty]=1$ and $[r_\infty,r_u]=-1$. The first row of the table gives ratios $1,-(x-1),-1/y$. The second is its specialization at $x=0$. The last row gives
\[
                \frac{x}{x-1},\qquad -(y-1),\qquad -1/z .
\]
Requiring each adjacent bracket to be nonzero and multiplying the three ratios proves the table in both directions.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 rw/.style={circle,draw=ink,fill=ink!7,minimum size=8mm,inner sep=1pt},
 cl/.style={rectangle,draw=sea,fill=sea!7,minimum size=8mm,inner sep=1pt}]
\node[rw] (a) at (0,1.7) {$0$};
\node[cl] (x) at (1.95,.86) {$x$};
\node[rw] (b) at (1.95,-.86) {$1$};
\node[cl] (y) at (0,-1.7) {$y$};
\node[rw] (c) at (-1.95,-.86) {$\infty$};
\node[cl] (z) at (-1.95,.86) {$z$};
\draw[very thick,ink] (a)--node[above right] {$x$} (x)
 (b)--node[below right] {$y-1$} (y)
 (c)--node[left] {$-1$} (z);
\draw[thick,sea,dashed] (x)--node[right] {$x-1$} (b)
 (y)--node[below left] {$-1$} (c)
 (z)--node[above left] {$z$} (a);
\node[align=left] at (6.2,0) {$\displaystyle
\begin{array}{c|ccc}
  &x&y&z\\\hline
  0&1&*&1\\
  1&1&1&*\\
  \infty&*&1&1
\end{array}$};
\end{tikzpicture}
\caption{All six edges are prescribed ones. The labels on the edges
are brackets \emph{before} scaling. Multiplying the three solid labels
and the three dashed labels gives $-x(y-1)$ and $-(x-1)z$. The symbols
inside the vertices name the projective directions.}
\label{fld:hexpic}
\end{figure}

Write $G(x,y,z)$ for the last row of the table. We also use a finite label $d$ required to satisfy $d-1=1$ by the first row. In characteristic two this label must equal zero, and the second row gives $m=1$. It is essential that the only extra restriction on $d$ be finiteness. No choice of three distinct constants inside the affine line is necessary.

\subsection{An eight-by-eight array that distinguishes fields}

We give a complete instance small enough to read without any copying
conventions. It uses two six-cycles and no prescribed constants other
than zero and one. In particular it demonstrates field dependence
without invoking any complexity theorem. Consider
\begin{equation}\label{fld:smallmatrix}
 B=
 \left(\begin{array}{ccc|ccc|cc}
 1&*&1&*&*&*&0&*\\
 1&1&*&*&*&0&*&*\\
 0&1&1&*&*&*&*&*\\\hline
 *&*&*&1&*&1&0&*\\
 *&*&*&1&1&0&*&*\\
 0&*&*&*&1&1&*&*\\\hline
 *&*&0&0&*&*&1&*\\
 *&0&*&*&0&*&*&1
 \end{array}\right).
\end{equation}

\begin{proposition}\label{fld:small}
Over any field $F$ the array \eqref{fld:smallmatrix} has a completion
of rank at most two if and only if $X^2-X+1$ has a root in $F$.
Every such completion has rank two. If $F$ has $q$ elements the number
of different completed matrices is
\[
       q(q-1)^3\,\#\{x\in F:x^2-x+1=0\}.
\]
\end{proposition}
\begin{proof}
Number the rows and columns separately from one. All vertices are
active, and the zero in the third row and first column already
excludes rank one. The paths of zeros identify precisely the following
names, where a repeated name denotes the same direction but no
inequality is initially imposed between different names:
\[
\begin{array}{c|cccccccc}
 \text{index}&1&2&3&4&5&6&7&8\\\hline
 \text{row}&0&1&\infty&0&1&\infty&x&y\\
 \text{column}&\infty&y&x&x&y&1&0&v
\end{array}
\]
For example the first column equates the two occurrences of the
third row direction. The seventh column equates the first and fourth
row directions. Its one in row seven activates the two intermediate
vertices carrying names $0,x$ with a single observation.

The first three names $0,1,\infty$ are pairwise distinct. The first
column separates $\infty$ from $0,1$, and the sixth column separates
$1$ from $0$. Normalize this ordered triple to the standard frame.
The third row forces $x,y$ finite. The two cycles have respective
column triples $(\infty,y,x)$ and $(x,y,1)$. By
Lemma~\ref{fld:ratiolemma} they give
\[
                    x=y-1,\qquad x-1=x(y-1).
\]
These yield $x^2-x+1=0$. Conversely a root avoids both zero and one,
so $y=x+1$ differs from one. Thus all required cross brackets are
nonzero, including the one in position $(7,7)$. The only remaining
choice of direction is $v\ne y$. The two cycle equations suffice by
Theorem~\ref{main:cycle}. In characteristic three the unique root is
$-1$ and $y=0$, which is allowed. In characteristic two the signs in
the equation change together and the same proof applies.

For the count, there are $(q+1)q(q-1)$ ordered triples of distinct
directions. Each is taken to the standard triple by a unique projective
linear map, as one sees by first choosing axes and then the ratio of
their scales. For each triple and each root, $y$ is determined and $v$
has $q$ choices. The two cycles and two single edges give four
independent root scales. This counts factorizations, since $B$ has no
independent anchor. Every completed matrix of rank two has exactly
$|\mathrm{GL}_2(F)|=(q^2-1)(q^2-q)$ factorizations of inner dimension
two. Indeed the two columns of the left factor are an ordered basis
of the column space and determine the right factor. Dividing by this
order gives the stated count.
\end{proof}

Over $\mathbb R$ the polynomial equals $(X-1/2)^2+3/4$, whereas
over $\mathbb C$ it has two distinct roots. Over $\mathbb F_q$ of
characteristic different from three it has two roots if
$q\equiv1\bmod3$ and none otherwise. Indeed $-x$ must be a nontrivial
cube root of unity, and the multiplicative group is cyclic. In
characteristic three the polynomial is $(X+1)^2$. The count thus
depends on more than a polynomial in $q$, in contrast with the square class in
Theorem~\ref{main:strata}. More precisely, infinitely many powers
of two give zero and infinitely many give positive counts, which is
impossible for a single polynomial.

\subsection{Products, sums and their admissible parameters}

\begin{lemma}\label{fld:arith}
A product $ab=c$ or a sum $a+b=c$ on three nonzero scalar labels can be imposed by a bounded number of the six-cycles and isolated edges above. Every realization implies the required relation over any field. Every assignment satisfying the relation extends when the field has at least four elements.
\end{lemma}
\begin{proof}
First suppose $a\ne1$. Take finite auxiliary labels $x,y$ and impose
\[
               G(x,d,a),\qquad y-1=b,\qquad G(x,y,c).
\]
The first constraint gives $a=x/(x-1)$ because $d-1=1$. It forces $a\ne1$ since $x=x-1$ is impossible. Its unique inverse is $x=a/(a-1)$, which avoids both zero and one. The second equation fixes $y=b+1$, possibly zero. The last equation now says $c=ab$ and has all its required distinctions. Call this construction the restricted product. It needs the first input to differ from one, not the second input.

For general $a,b,c$ take additional unit labels $p,q,u$ and impose the three restricted products
\begin{equation}\label{fld:prod}
                   pq=a,\qquad qb=u,\qquad pu=c .
\end{equation}
If these hold then $c=ab$. Conversely, given a valid product, choose
\[
                  p\in F\setminus\{0,1,a\},\qquad
                  q=a/p,\qquad u=qb .
\]
Both $p$ and $q$ differ from one and are nonzero. Every other auxiliary label is uniquely determined once $p$ is chosen. This works when $a=1$ as well, with only two forbidden choices for $p$ in that case. We always use the three-product construction for an unrestricted product, independently of the actual values. Thus the diagram can be written before finding a solution.

For addition introduce nonzero $u,v,w$ and impose
\[
                 uc=a,\qquad vc=b,\qquad mv=w,\qquad u-1=w .
\]
Use the unrestricted product for each of the first three constraints. The last constraint is a translation with a nonzero result. They give $a/c-1=-b/c$, which is the desired equality. Conversely $u=a/c$, $v=b/c$ and $w=-v$ supply a lift of the equality, including in characteristic two.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fld:main}]
For fields with at least five elements first apply Lemmas~\ref{fld:elementary} and~\ref{fld:units}. Give each unit variable a line label as above and identify labels pinned to one with the reference label $1$. Lemma~\ref{fld:arith} provides the diagram. Expand its labels to paths by Lemma~\ref{fld:paths}, including the optional anchor. This is a purely syntactic construction. Choosing shifts, nonzero representatives and auxiliary parameters was required only in proving solvability equivalence. In particular, none of the field operations in the proof requires a computational presentation of $F$ for the reduction.

Each gate contributes a constant number of occurrences. A label with $l$ occurrences uses at most $2(l-1)$ additional path vertices and as many private witnesses, in addition to a bounded cost for the reference labels. The observation list therefore has linear size in the elementary presentation when measured in vertices and edges. Writing binary indices for these entries costs at most an additional logarithmic factor. Even writing out the full rectangular array costs only polynomial time.

For any remaining fixed finite field use the subcubic reduction of Theorem~\ref{main:subcubic}. The existential theory is in $\mathsf{NP}$ because assignments have bounded cost per variable and formulas can be evaluated in polynomial time. The finite-field hard instances have the ones forming a matching and the zeros forming paths. A disjoint identity anchor preserves both properties because its two zeros are disjoint edges, as are its two ones. The reduction through $\mathsf{NP}$ suffices for the polynomial-time equivalence. The linear-size observation count asserted for the uniform construction concerns the fields of size at least five.

For the reverse reduction over any field, quantify two coordinates for each row and each column and impose the prescribed pairings. This existential formula is polynomial in size. All accepting anchored matrices have rank two. This proves the result.
\end{proof}

\section{The parameters of the six-cycle construction}\label{fld:schemes}

Write $X_M=\mathcal X_M$ for the scheme of completions. The field proof made three kinds of choices. It used scalar representatives of lines, starting scales on the components of the one graph, and auxiliary factors in the three-product construction. We now separate the choices. The third kind contributes open subsets of affine spaces that depend on the prescribed computation. Keeping this dependence is essential to a correct point count.

\subsection{The solution scheme for unit inputs}

Let $Y$ be the solution scheme over $\mathbb Z$ of a unit system. Thus one starts with a Laurent polynomial ring on its letters and takes the quotient by its equations. Build a diagram for this system by the following conventions.
\begin{enumerate}
\item Include the frame with three isolated tests of pairwise distinction and both constant constructions for $m$ and $d$. Test finiteness of every finite label and additionally test distinction from zero for every unit label. Include letters without gate occurrences. Use fresh terminals in all tests.
\item For every multiplication use \eqref{fld:prod}. For every addition first make the three multiplications in the addition proof and apply \eqref{fld:prod} separately to each. All intermediate labels for separate uses are fresh, except for shared inputs, outputs and designated constants.
\item Use the anchored construction of Lemma~\ref{fld:paths}. Denote the resulting partial matrix by $M$.
\end{enumerate}
Write $k$ for the number of unrestricted multiplications, counted before their expansion to restricted products. Let $a_j$ be the first input of the $j$th unrestricted multiplication, viewed as a regular unit on $Y$. This makes sense even for an addition $a+b=c$, since its three first inputs are $a/c$, $b/c$ and $-1$. Put
\[
 P=\left\{(y,p_1,\ldots,p_k)\in Y\times\mathbb A^k:
       \prod_{j=1}^k p_j(p_j-1)(p_j-a_j(y))\text{ is a unit}\right\}.
\]
Here and below this description by ring points denotes a principal open. Write $c_0$ for the number of components of the diagram, counting its isolated test edges and cycles, before adding the anchor or extending paths. Let $h$ count the auxiliary vertices inserted into paths, excluding their private neighbors and the four vertices of the anchor. Products of schemes without a specified base are over $\mathbb Z$.

\begin{theorem}[Parameters of the anchored cycle construction]\label{fld:cyclebundle}
There is an isomorphism over $\mathbb Z$
\[
                 X_M \simeq
        P\times\mathbb G_m^{\,1+c_0+h}\times\mathbb A^h.
\]
In particular the map to $Y$ is smooth and surjective, of relative dimension $k+1+c_0+2h$. Every point of $Y$ valued in a field of size at least four lifts over that same field.
\end{theorem}

\begin{proof}
We give the changes of variables over any commutative ring $A$. We work with normalized factors, using Lemma~\ref{main:anchor}. Every vector on a path is unimodular, meaning its coordinates generate the unit ideal of $A$, since it participates in a bracket equal to one. If $u$ is such a vector, choose $w$ with $[u,w]=1$. Then any vector $v$ satisfies
\[
                       v=[v,w]u+[u,v]w .
\]
Thus two unimodular vectors with bracket zero differ by a unique unit multiple. The multiplier is a unit because its principal ideal contains the coordinates of the second vector. In particular, zero paths identify free rank-one summands, even over a ring where a general rank-one projective module might have no global generator. Here each summand already comes with a generator at each occurrence.

The anchor fixes the lines $0$ and $\infty$ to be those generated by $e_1$ and $e_2$. A terminal of the label $1$ in the test against $\infty$ has invertible first coordinate. Its second coordinate is also invertible by the test against $0$ and the path property. Hence the label $1$ has a unique representative $(1,\lambda)$ with $\lambda$ a unit. Every finite label has a unique representative of the form
\[
                      (1,\lambda x),\qquad x\in A.
\]
The distinction test against zero, when present, requires $x$ to be a unit. Conversely these unit conditions suffice for the test edges. Keep $e_2$ for $\infty$. In passing from the old representatives to these, the common linear map $\operatorname{diag}(1,\lambda)$ contributes the same unit determinant to all brackets, and a further unit rescaling of the representative of $\infty$ restores $e_2$. All these factors cancel in \eqref{fld:ratio}. The variable $\lambda$ is unrestricted in $\mathbb G_m$.

Each diagram edge requires the bracket of the representatives to be a unit. The table of Lemma~\ref{fld:ratiolemma} holds with invertibility in place of nonvanishing for each bracket condition. Indeed the displayed ratios were obtained by division only by adjacent brackets. In the restricted product the equation $a=x/(x-1)$ forces
\[
                     a-1=(x-1)^{-1}.
\]
It follows that $a-1$ must be a unit, and conversely this condition and $a$ invertible give the admissible $x=a/(a-1)$. The formula for $y=b+1$ requires only that $b$ be invertible. In \eqref{fld:prod} we may now eliminate $q=a/p$ and $u=qb$. The two restrictions $p-1$ and $q-1$ invertible are exactly $p-1$ and $p-a$ invertible, given that $p$ is a unit. The remaining equation is $ab=c$. For addition the forced values $a/c,b/c,-b/c$ involve only inversion of a unit. The translation test in Lemma~\ref{fld:arith} is then equivalent to $a+b=c$. This identifies the arithmetic labels, including all their auxiliary choices, with $P(A)$.

Fix one terminal per diagram component and choose its scale in $A^\times$. On an edge joining representatives with bracket $D$, if the scale at one end is $s$, that at the other must be $(sD)^{-1}$. Use the row-first order for $D$ in either direction of travel. This gives exactly one extension to the whole component because the consistency test on any cycle already holds. This accounts for $c_0$ free units. The anchor scales are fixed by normalization.

There remains one scale per inserted path vertex. Given such a scale $\sigma$, let $v=\sigma r$ be its actual vector, where $r$ is the chosen representative. A complement $w$ satisfying $[v,w]=1$ is $\sigma^{-1}e_2$ for finite labels and $-\sigma^{-1}e_1$ for $\infty$. The private neighbor is precisely
\[
                w+t v\quad\text{or}\quad -w+t v,\qquad t\in A,
\]
according as the path vertex is a row or a column. Conversely $t$ is the bracket of the private neighbor with $w$, in that order. These vertices contribute $h$ free units and $h$ affine coordinates. This exhausts the factors, hence the matrix, as all its entries are fixed by the normalized factors.

The extraction and reconstruction use polynomial operations and inverses of units. Path multipliers are recovered using a chosen incident unit edge to supply the complement in the first identity of the proof. The formulas are inverse under arbitrary base change. They therefore give the asserted scheme isomorphism, including on nonreduced bases.

Projection from an open subset of an affine space over $Y$ is smooth of the stated relative dimension here. Every geometric fiber has points since each $p_j$ avoids only finitely many elements of an algebraically closed field. This proves surjectivity of the morphism. At most three elements per parameter are forbidden over a field, which gives the same-field lifting assertion.
\end{proof}

\begin{corollary}[Counting completions]\label{fld:count}
For $q$ a prime power, the number of rank-two completions over $\mathbb F_q$ for this construction equals
\[
 q^h(q-1)^{1+c_0+h}
     \sum_{y\in Y(\mathbb F_q)}
        \prod_{j=1}^k
          \big(q-3+\mathbf 1_{\{a_j(y)=1\}}\big).
\]
\end{corollary}
\begin{proof}
At $y$ the exclusions $0,1,a_j(y)$ occupy two positions if $a_j(y)=1$ and three otherwise. The choices at distinct multiplications are independent. The remaining factors are counted by the two powers outside the sum. Anchor normalization ensures that this counts matrices once each.
\end{proof}

\begin{example}
Over $\mathbb F_3$ the unit system with a single product $ab=c$ on three free letters has four solutions. Exactly the two with $a=1$ contribute to the sum, each with weight one. The other two would require a choice outside the whole field. The morphism to the unit system is still surjective on geometric points by Theorem~\ref{fld:cyclebundle}. Thus surjectivity alone would give the wrong answer to a lifting question over the ground field.
\end{example}

\subsection{Arithmetic schemes with zero coordinates}

There is also a description starting with the elementary equations themselves, before the conversion to unit inputs. It gives a way of tracking infinitesimal structure through the partial-sum translations. The truth-value reduction for Boolean formulas is unnecessary here.

\begin{corollary}\label{fld:open}
For every affine scheme $S$ of finite type over $\mathbb Z$ there are an integer $N$ and a binary anchored pattern $M$ satisfying all three restrictions of Theorem~\ref{fld:main} for which $X_M$ is isomorphic to a principal open in $S\times\mathbb A^N$. Its projection to $S$ is smooth and surjective. It admits a section on a Zariski neighborhood of each point whose residue field has at least five elements.
\end{corollary}
\begin{proof}
Present $S$ by finitely many polynomial equations over $\mathbb Z$. Evaluate the polynomials by successive named arithmetic operations, adjoining the output of each operation and its defining equation. Subtraction can be handled by $b+z=a$ to define $z=a-b$. The new coordinates are uniquely determined polynomials in the original coordinates. Eliminating them gives back $S$ as a scheme, and the larger presentation is elementary.

In Lemma~\ref{fld:units} take $x^-$ as one free parameter per wire $x$ and take the shift $s$ at each step as a further free parameter. The other letters are polynomials in the coordinates of $S$ and these parameters. Require the product of the letters to be invertible. Identifications at the end of each register comparison hold identically by the defining equations of $S$. Conversely the difference $x^+-x^-$ recovers each wire, and the difference calculation for each signed sum is a polynomial identity over $\mathbb Z$. Reading off the parameters from their names in the unit system gives the inverse isomorphism. Thus $Y$ is itself a principal open in an affine space over $S$. The register proof works over every ring with the stated invertibility conditions.

Apply Theorem~\ref{fld:cyclebundle}. Successive principal opens here combine into one, since a function in a localization is a quotient with an already invertible denominator. The torus factors are themselves principal opens in affine space. Over any geometric point the parameter choices exist, by the finite exclusion lists in both constructions. Over a residue field of size at least five the same argument works directly. At such a point choose the parameter values in the residue field, lift them to the local ring of $S$, and represent them by regular functions on a common open neighborhood. Shrink this neighborhood to where the defining product is invertible. The resulting functions define a section.
\end{proof}

For example, take $S=\operatorname{Spec}\mathbb Z[z]/(z^n)$ with $n\ge2$. Over any field of cardinality at least five there is a completion above $z=0$ defined over the field itself. The local ring in the field fiber at this completion contains a nilpotent of exact order $n$. Indeed the local model is an open in the product of this thickened point with affine space, and the section gives a left inverse to the local ring map. More generally, for a rational lift over a field $F$ of an $F$-rational point $s$ of $S_F$, the completed local ring in the field fiber is
\[
               \widehat{\mathcal O}_{S_F,s}[[t_1,\ldots,t_N]].
\]
Translate the chosen parameter values to the origin. The principal open does not change the local ring at the point, and completion in the maximal ideal and the translated coordinates gives the displayed series ring. Thus the same equations that encode solvability also preserve this local information.

\section{Four observations suffice for arbitrary binary patterns}\label{fld:sparsesection}

The six-cycle proof exploits that the arithmetic representation can be chosen freely. Consider instead a prescribed binary pattern $B$ recording some specific geometry. Replacing its existential equations by new arithmetic expressions may introduce parameters restricted by the residue field. We prove a second degree reduction that applies to $B$ itself. Its parameter spaces have a constant form over the integers. This time we make no restriction on the cycles of ones.

\begin{theorem}[Splitting incidences]\label{fld:ports}
There is a transformation of binary partial matrices $B\mapsto D$ with the following properties.
\begin{enumerate}
\item The output is binary with at most four observations in every row and column. Its number of vertices and observations is linear in the input number of vertices and observations.
\item The same output works simultaneously over all fields. It has a completion of rank at most two if and only if $B$ does.
\item If $B$ has a specified identity anchor, the output can retain it. Then over every commutative ring $A$ we have
\[
                     X_B(A)\ne\varnothing
              \quad\Longleftrightarrow\quad
                     X_D(A)\ne\varnothing.
\]
\end{enumerate}
\end{theorem}

\subsection{Forcing vector equality with a private basis}

In this section use the dot product, writing the two coordinates of a column as a vector as well. Define $J(x_1,x_2)=(-x_2,x_1)$. In particular $(Jx)\cdot(Jy)=x\cdot y$ and $x\cdot Jx=0$ over any commutative ring.

A \emph{port} is a row or column vertex used in place of an occurrence of an original vertex. Ports of one original vertex should carry identical vectors. Projective equality alone gives no control over rescalings that could alter its prescribed ones. We therefore choose two independent tests for each port.

\begin{lemma}\label{fld:private}
Take two or three row ports with vectors $x_i$. Add private columns $U,V$ and a private row $T$ with the observations
\[
             x_i\cdot U=1,\qquad x_i\cdot V=0,\qquad T\cdot V=1 .
\]
Over any commutative ring the private factors exist precisely when all $x_i$ are equal to a single unimodular vector. The transposed statement holds for column ports.
\end{lemma}
\begin{proof}
For one port $x$ the matrix of pairings is
\[
 \begin{pmatrix}x_1&x_2\\T_1&T_2\end{pmatrix}
 \begin{pmatrix}U_1&V_1\\U_2&V_2\end{pmatrix}
       =\begin{pmatrix}1&0\\ T\cdot U&1\end{pmatrix}.
\]
The product of the two determinants is one. Hence each is a unit, so pairing with $U,V$ determines a row uniquely. All the ports with pairings $(1,0)$ coincide, and the first pairing witnesses unimodularity. Conversely choose $U$ with $x\cdot U=1$, then put $V=Jx$ and $T=JU$. These choices give the required pairings. Transposition preserves the equations.
\end{proof}

The blank at $(T,U)$ is useful. Its value can vary, since triangularity already forces the change of coordinates to be invertible. The column $U$ uses at most three observations, the column $V$ at most four, and the row $T$ only one. A port spends two observations on this test. In particular, an internal port carrying no original observation can participate in two tests. This is the reason for allowing three ports to share a test.

\subsection{The chain of copies}

Call a vertex active if it meets a prescribed one. Let $B^\circ$ be obtained by keeping just the active vertices, retaining every observation between them. All deleted observations are zeros. Every retained vertex still meets a one since the other endpoint of that edge is itself active. Over any ring a solution by two-coordinate pairings restricts to the active part, and any solution there extends by zero vectors on the discarded vertices. In particular pruning preserves existence of such solutions. The identity anchor, if present, survives.

\begin{proof}[Proof of Theorem~\ref{fld:ports}]
At a vertex of $B^\circ$ make a list of its incident observations. For an anchor vertex, group the two anchor entries into one item. Each other observation is a separate item. Replace the vertex by one port per item, on the same side as the vertex. Insert each original observation once at the pair of ports corresponding to its two endpoint items. The four grouped ports still carry the identity block.

Suppose there are $d$ items at the vertex. For $d=1$ there is nothing to join. For $d=2$ or $3$ use a single test of Lemma~\ref{fld:private}. For $d\ge4$ arrange $d-2$ tests in a chain. Each consecutive pair shares one new port, different for every link of the chain. Put two item ports in the first test, two in the last and one in each interior test. There are exactly $2+2+(d-4)=d$ item positions. All tests now use three ports. Internal shared ports have no other observations. The private vertices are fresh for every test.

Each item port participates in at most one test. This uses at most four observations even at a grouped anchor port. Every shared port has four observations, and the private vertices respect the bound by the preceding calculation. Each test has at most seven observations, and the number of tests at each vertex is at most its degree. Summing over the incidence graph gives the claimed linear bound. An empty active part with no anchor can simply be replaced by one isolated observed one, a feasible instance over every field.

Any factor solution on the active pattern has unimodular factors since all its vertices meet ones. Copy these factors to their item ports and all shared ports of the same vertex. The lemma extends this assignment independently through every private test. Conversely, along any chain the shared ports force the common values in consecutive tests to agree. Thus a solution gives one vector per original active vertex, and the observations between the item ports are exactly the original constraints. Add zero vectors at discarded vertices. Both implications preserve the normalized anchor when one was present.

Over a field every rank-at-most-two completion has two-coordinate factors, and such factors always give a completion of rank at most two. For the ring assertion, apply Lemma~\ref{main:anchor} at the retained identity blocks in both directions. This finishes the proof.
\end{proof}

\begin{remark}
An unanchored instance over a field can first be given a disjoint identity block with the cross entries blank. Independent factors for the old rows and columns and the four new coordinate vectors give the extension. Restriction gives the converse. This operation makes the new threshold exact. Over rings, the disjoint anchor encodes existence of a factorization through a free module of rank two. The ring statement above uses an anchor from the outset so that vanishing minors are equivalent to the chosen factorization condition.
\end{remark}

\subsection{A global product for the solution scheme}

The copying tests have particularly simple fibers. There is a possible global difficulty since a vector $x$ can have many complements and a local selection of a complement might produce different coordinates on different charts. Here the original observations already give a distinguished complement at each active vertex. This permits a product decomposition over the entire scheme.

\begin{theorem}[Free parameters of the copying tests]\label{fld:bundle}
Let $B$ be anchored, and let $g$ be the number of tests of Lemma~\ref{fld:private} used in forming $D$ from its active part. Over $\mathbb Z$ there is an isomorphism
\[
             X_D \simeq X_{B^\circ}\times
                      \mathbb A^{2g}\times\mathbb G_m^g .
\]
The projection to $X_{B^\circ}$ takes the common factor at the ports of each original vertex.
\end{theorem}
\begin{proof}
For each original active vertex fix an incident one and use the opposite factor $U_0$ on that edge. This is a regular choice on the normalized factor scheme, with $x\cdot U_0=1$ for the given vertex $x$. All the item and shared port values are forced once $x$ is given.

For a row test the full list of private choices, with $s,t$ arbitrary and $\lambda$ a unit, is
\begin{equation}\label{fld:privatepar}
 U=U_0+sJx,\qquad V=\lambda Jx,\qquad
 T=\lambda^{-1}JU+t x .
\end{equation}
Indeed $U_0,Jx$ form a basis since the determinant of these columns is $U_0\cdot x=1$. The equations for $U,V$ therefore give the first two expressions, initially with arbitrary $\lambda$. The equation $T\cdot V=1$ makes $\lambda$ a unit. The displayed particular choice $\lambda^{-1}JU$ pairs to one with $V$, and the kernel of pairing with $V$ is spanned freely by $x$, since $x,JU$ have determinant $x\cdot U=1$. This proves the third expression.

To recover the parameters explicitly, pair $U-U_0$ and $V$ with $JU_0$ to obtain $s,\lambda$ respectively. The expression $T\cdot Jx$ equals $\lambda^{-1}$. Pair $T-\lambda^{-1}JU$ with $U_0$ to obtain $t$. The same formulas in exchanged roles apply to column tests. These regular maps and their inverses respect changes of the coefficient ring. Since no private vertex of a test occurs in another one, all parameters are independent. Finally the passage from normalized factors to completions is an isomorphism by Lemma~\ref{main:anchor}.
\end{proof}

The distinction between $X_B$ and $X_{B^\circ}$ in this statement matters. For example, begin with the identity block and add a row with a zero in its first position and a blank in its second. Its first coordinate is fixed to zero and its other coordinate is arbitrary. Thus $X_B$ is an affine line. The active pattern is just the identity, with solution scheme a point. The zero extension used in the existence proof selects one point of the affine line. In general restriction to the active part has a section of exactly this kind, but its fibers may change as the active vectors vary.

\begin{corollary}
If $B$ is anchored and every vertex is active, then for every finite commutative ring $A$,
\[
             |X_D(A)|=|A|^{2g}|A^\times|^g |X_B(A)|.
\]
Moreover $X_B$ is a retract of $X_D$ over $\mathbb Z$, and for every field $F$ the dimensions of the Zariski tangent spaces at corresponding $F$-points of the field fibers differ by $3g$.
\end{corollary}
\begin{proof}
Count the independent parameters of \eqref{fld:privatepar}. The section sets $s=t=0$ and $\lambda=1$ at each test. For the tangent space use the product description over $F[\epsilon]/(\epsilon^2)$. Each of $s,t,\lambda$ has one free infinitesimal coefficient because a unit remains invertible under arbitrary infinitesimal changes.
\end{proof}

\section{Consequences for real and arithmetic inputs}\label{fld:consequences}

\subsection{Real feasibility and minimum rank}

\begin{corollary}\label{fld:real}
The real rank-at-most-two problem with all three restrictions of Theorem~\ref{fld:main} and with a specified identity anchor is $\exists\mathbb R$-complete.
\end{corollary}
\begin{proof}
The dot product formulation is an existential real formula. In the other direction take a formula for the existential theory of the ordered real field as in \cite{Compendium}. First push negations to the atoms, using the dual Boolean operations. An inequality can now use fresh existential witnesses. In particular
\[
             f>0\ \Longleftrightarrow\ (\exists t)\,ft^2=1,
       \qquad
             f\ge0\ \Longleftrightarrow\ (\exists u)\,f=u^2 .
\]
Take differences of terms and change signs as necessary. For a formula presented by a circuit, one can represent both polarities at every Boolean gate to keep linear size. All newly introduced quantified subformulas occur positively, so pulling their fresh variables to the front preserves truth. The resulting ring sentence is handled by Theorem~\ref{fld:main}.
\end{proof}

For any field $F$ let $\rho_F(M)$ be the least rank among all completions. Every partial matrix considered here admits an unrestricted completion, for instance by setting all blanks to zero. For the anchored instances in our reduction there are two alternatives
\[
             \rho_F(M)=2\qquad\text{or}\qquad \rho_F(M)\ge3.
\]
The alternatives apply without an additional promise on no instances. Suppose a procedure returns an encoded number $v$ comparable with $3$ and guaranteed to obey
\[
                \rho_F(M)\le v\le \alpha\,\rho_F(M),
                \qquad 1\le\alpha<3/2 .
\]
Then $v<3$ decides the first alternative. In particular such an upper approximation over the reals suffices to solve every problem in $\exists\mathbb R$ under polynomial-time reductions when the comparison is polynomial-time. The direction of the error guarantee matters for this deduction. It uses an upper bound, as supplied for example by the rank of a feasible completion.

A related consequence for each fixed threshold $r>2$ follows by adjoining $I_{r-2}$ diagonally to the matrix and observing every cross entry as zero. The minimum rank increases by exactly $r-2$ by the direct sum formula. Over the reals this gives $\exists\mathbb R$-completeness at every such fixed threshold with binary observations, since the factor description with $r$ coordinates still gives membership. This padding uses unrestricted observation degrees.

\subsection{A fixed width bound over totally real number fields}

The bit length of an integer can enter a system through one long chain of doublings. The projective construction allows us to keep even the reference lines local along this chain. For a graph $G$ its bandwidth is the least $b$ for which its vertices admit a linear ordering with the positions of the endpoints of each edge differing by at most $b$. Here $G$ is the bipartite graph of all observations, with rows and columns ordered together.

\begin{theorem}\label{fld:arithhard}
Fix a totally real number field $K$, in particular $K=\mathbb Q$ is allowed. Using the Diophantine definition in \cite[Corollary~1.1(1)]{FLBB}, there is a constant $b_K$ such that the following problem is recursively enumerable complete under computable many-one reductions. Decide rank-two feasibility over $K$ for binary anchored patterns satisfying the three restrictions of Theorem~\ref{fld:main} and having observation graph of bandwidth at most $b_K$. An ordering certifying the bandwidth bound may be provided in the input.
\end{theorem}

\begin{proof}
Membership in the recursively enumerable sets follows by enumerating factors over $K$ in rational coordinates in a fixed basis, testing their finitely many pairings by exact field arithmetic. The input restrictions are decidable, even if the bandwidth ordering must be found by exhaustive search.

Fix a recursively enumerable complete set $E$ of nonnegative integers. By the Davis--Putnam--Robinson--Matiyasevich theorem \cite{FLDPR,FLMat} there is a fixed polynomial $H$ with integer coefficients such that for $n\ge0$,
\[
       n\in E\quad\Longleftrightarrow\quad
         (\exists z_1,\ldots,z_l\in\mathbb Z)\ H(n,z_1,\ldots,z_l)=0 .
\]
If using a presentation over nonnegative integers, substitute a sum of four integer squares for each nonnegative witness. Bhargava and Burungale give a polynomial with integer coefficients whose projection over $K$ is precisely $\mathbb Z$ \cite{FLBB}. Apply this fixed polynomial separately to each $z_i$, with its own tuple of witnesses. This gives a fixed elementary arithmetic system over $K$ with one distinguished input $n$. All coefficients in this system other than the distinguished input have fixed descriptions. The external number-theoretic result is used only in this step.

Given a binary expansion of $n$, start with $v_0=0$ and for each digit $\epsilon_i$ from most to least significant impose
\[
         v_{i-1}+v_{i-1}=w_i,\qquad
         w_i+e_i=v_i,\qquad e_i=\epsilon_i .
\]
Use a new constant wire $e_i$ even when the digit repeats. Feed the last $v_i$ to the fixed system. This gives an initial layer, one bounded layer per digit and a final layer of fixed size. The only arithmetic wire crossing each layer boundary is the successive value of $v_i$. Use at least one digit, including for $n=0$.

Apply the unit translation of Lemma~\ref{fld:units} and the diagrams of Lemma~\ref{fld:arith} gate by gate within these layers. Each $v_i$ uses its own pair of unit labels, with its two finiteness and nonvanishing requirements imposed where the pair is introduced. The pair is used in at most the next layer after that. Give every other intermediate quantity local labels. The only labels needed in arbitrarily many layers are the frame and the two constants $m,d$. Construct their defining tests once in the initial layer and keep the anchor there as well. In every layer give these five labels fresh occurrences, if needed, by redundant isolated tests of $0$ against $\infty$, $1$ against $\infty$, $m$ against $\infty$ and $d$ against $\infty$. These tests hold by finiteness and do not further restrict the constants. In this way no global label has an intervening layer without an occurrence.

For each label order its occurrences layer by layer and use the paths of Lemma~\ref{fld:paths}. Consecutive occurrences belong to the same or adjacent layers. Place any inserted vertices and their private neighbors in the earlier layer of their two endpoints. Since each terminal lies on only one path and has at most two path neighbors, the layer sizes remain bounded by a constant $L$ independent of $n$. Every observation stays in one layer or joins consecutive layers. Ordering the vertices by layers now certifies bandwidth at most $2L-1$. The construction has size linear in the number of digits when measured in vertices and observations. The field $K$ is infinite, so all the choices in the conversion exist, and the final pattern is feasible precisely for $n\in E$.
\end{proof}

The bound $b_K$ is an existence assertion using a fixed Diophantine presentation. No numerical bound on its size or uniform construction of the presenting polynomial as $K$ varies is required. In particular the reduction has a fixed final layer, however large that layer may be. For a fixed finite field the same bandwidth condition admits a direct finite search along the ordering. Keep the assignments of two-coordinate factors on the last $b_K$ vertices that extend to a valid assignment on the prefix. When a vertex arrives, all its earlier neighbors are still present, so testing all its possible factors and then forgetting the oldest vertex gives exactly the next table. For a field of size $q$ this takes at most $q^{2(b_K+1)}$ assignment trials per vertex. The arithmetic theorem shows how much can change with the permitted scalar domain even with a constant bound on this number of retained vertices.

\section{Arithmetic with no short observation cycles}\label{main:stretch}

The use of a six-cycle might suggest that the reduction can be detected
by finding a small dense submatrix. We now remove all short cycles
from the full observation graph. The relevant transformation preserves
the product around a cycle by repeating a direction. A separate
subdivision carries the equalities of directions far apart. The two
operations have different costs, and the second one must account for
the new occurrences introduced by the first.

\begin{lemma}[Lengthening a component]\label{main:stretchlemma}
Let a diagram in the sense of Lemma~\ref{fld:paths} have an edge
between a row labelled $A$ and a column labelled $B$ in a cycle.
Replace this edge by an alternating path of $2s+1$ edges, keeping
its ends and giving each new row label $A$ and each new column
label $B$. All its edges are ones. Then the admissible assignments
of directions to the label names are unchanged, as are the equations
on their complementary-line open subscheme.
\end{lemma}
\begin{proof}
Every new edge tests the old complementarity condition. With the same
local generators, the path contributes $s+1$ copies of the same unit
bracket to one alternating product and $s$ to the other. Removing the
common unit recovers exactly the old equation, with the same parity
for the rest of the cycle. Repeated labels do not identify the actual
vertices, so the new scales are still determined by propagation from
a single root.
\end{proof}

For a binary pattern with all vertices active, replacing a prescribed
zero between a row and a column by a path of odd length of zeros has a
different effect. Give each new internal vertex a private one to a new
leaf on the opposite side. The endpoint directions are then equal if
and only if they extend to the path. Each internal vector can be chosen
independently on the line, and its private neighbor can always be
chosen to have the specified pairing. If the original zero lies
between two terminals connected by a one in a diagram, use length at
least three from the outset, never prescribing both values at one
position. Leaves do not belong to a simple cycle.

\begin{theorem}[Girth and a single allowed cycle length]\label{main:girth}
For every fixed even $\ell\ge6$, the equivalence to the existential
theory of each fixed field persists with the following restrictions.
\begin{enumerate}
\item Maximum observation degree four, with zeros forming disjoint paths.
\item Each nontrivial component of the ones is a single edge or a cycle
of length exactly $\ell$.
\item The full observation graph has girth at least $\ell$.
\end{enumerate}
The same assertion with $\ell=4$ and $\mathrm{NP}$-completeness in
place of existential equivalence follows from the square construction.
These assertions hold for rank at most two and for rank exactly two.
\end{theorem}
\begin{proof}
In the six-cycle construction retain the isolated tests of distinctions
between the three reference labels, but omit the optional anchor. A
projective frame can be normalized in the proof over a field without
any prescribed coordinates. Apply Lemma~\ref{main:stretchlemma} with
$s=(\ell-6)/2$ on one edge of each six-cycle. Form the paths connecting
occurrences of each name with length $\ell$ for same-side connections
and $\ell+1$ for opposite-side connections. Use private one leaves as
above. Every terminal has at most two incident zeros and two incident
ones, and every added path vertex has degree three. A simple cycle
meeting a zero must contain a whole connection between terminals
because each interior vertex has just two nonleaf incidences. Such a
cycle has length at least $\ell$. Cycles consisting of ones already
have length $\ell$.

For the small finite fields in Theorem~\ref{fld:main}, start with the
matching construction, using the same long connections between the
original occurrences. For isolated vertices of the input graph, retain
the private one as before. For squares use the diagram from the proof
of Theorem~\ref{main:bool}, with the matching alternative for the
two-element field. These changes are polynomial for fixed $\ell$ and
do not affect the membership arguments.

Finally append a disjoint path with three observations in sequence
$1,0,1$, all cross entries left free. It has a rank-two solution by
Proposition~\ref{main:two}, and rank one is excluded by the active
zero. Arbitrary factors on the other components and on this path
coexist in the same two-dimensional space. This forces exact rank
without introducing the four-cycle of an identity anchor. For the
reverse reduction of the exact-rank problem on general inputs of
the class one can require some two-by-two minor to be nonzero in
the factor description. For the square class at length four, exact
rank membership also follows from the argument below.
\end{proof}

\begin{lemma}[The exact-rank qualification]\label{main:exact}
Over every field, if a pattern is feasible at rank at most one,
exact rank two is possible precisely when at least one two-by-two
minor is a nonzero polynomial in the blanks. This test is polynomial
for binary data.
\end{lemma}
\begin{proof}
Necessity is immediate. Fix a completion of rank at most one. Use
the changes from its entries as independent indeterminates at the
blanks. Translation preserves the property of a minor being a
nonzero polynomial. Its constant term is zero. A nonzero linear
coefficient permits changing just one blank by one. The resulting
rank is at least two by the minor and at most two by subadditivity.

If no minor has such a coefficient, a nonzero quadratic term gives
two blanks $(i,j),(k,l)$ on distinct rows and columns. The coefficient
of the change at $(i,j)$ in every minor containing it is up to sign
the entry at the opposite corner. All entries outside row $i$ and
column $j$ therefore vanish in the chosen completion. Applying the
same argument at $(k,l)$ leaves support only at $(i,l),(k,j)$. At
most one of those entries is nonzero by the rank assumption. Setting
the two blanks to one now gives a nonzero two-row minor in a matrix
supported on two rows. The minor polynomials have constant size and
can be tested directly without making the initial completion.
\end{proof}

Thus on the square class one can first test rank at most one, use
Lemma~\ref{main:exact} if feasible there, and otherwise use the
partition certificate. The proof works even over the two-element
field, where a general argument by avoiding the zeros of a polynomial
would require care.

\subsection{Growing girth and small subinstances}

The size cost allows a stronger form of Theorem~\ref{main:girth}.
Here $N$ denotes the number of vertices of the observation graph,
including all rows and columns. In particular it is not the length
of a dense rectangular encoding. A forest has infinite girth.

\begin{corollary}\label{main:powergirth}
Fix a rational $0<\epsilon<1/2$. Over every fixed field, the
existential theory reduces in polynomial time to binary exact
rank-two feasibility with maximum observation degree four, disjoint
zero paths and girth at least $N^{1/2-\epsilon}$. All nontrivial
components of the ones are edges or cycles of one common even length,
which may vary with the input. The same reduction works for rank at
most two.
\end{corollary}
\begin{proof}
Let $m\ge2$ bound the number of occurrences, edges and labels before
lengthening, together with the constant cost of the final rank witness.
Choose an even length $\ell\ge6$. The number of terminals after the
first replacement is at most a constant times $m\ell$. Each terminal
starts at most one connection, which uses at most $\ell$ internal
vertices and as many leaves. Consequently $N\le C m\ell^2$ with an
absolute constant $C$. The same estimate holds for the matching
alternative. Choose an integer $t$ with
$2\epsilon t>1/2-\epsilon$, and take $\ell$ an even integer of order
$m^t$ with a sufficiently large fixed leading constant. Then
\[
       (Cm\ell^2)^{1/2-\epsilon}\le \ell.
\]
The estimates in the theorem apply without change. Both the list and
the dense array remain polynomial in input length.
\end{proof}

Every set of fewer than $N^{1/2-\epsilon}$ observations in this family
is feasible at rank at most two. Indeed its graph is a forest. For
completeness, a forest of arbitrary scalar observations has a direct
construction over every commutative ring. Start with one standard
basis vector at each root and inductively keep each assigned vector
unimodular. Given a unimodular predecessor $u$, choose a vector $w$
with determinant one in the required order. Taking the successor to
be $u+bw$ gives the prescribed determinant $b$ and is unimodular
since it has first coefficient one in the basis $u,w$. For a new row require $[w,u]=1$ and for a new column require $[u,w]=1$.
Different branches are independent.

The small-subinstance assertion concerns exact consistency on each
selected set, with different witnesses allowed for different sets.
It gives no conclusion about the running time of algorithms using
the full list. For instance, over a fixed finite field an ordering of
bounded bandwidth gives a finite dynamic program even when all short
cycles have been removed.

\subsection{A field comparison on the same sparse family}

Fix a totally real number field $K$ and a constant even $\ell\ge6$.
The reduction of Theorem~\ref{fld:arithhard} can simultaneously
satisfy the conclusions of Theorem~\ref{main:girth} with a constant
bandwidth bound depending on $K,\ell$. To see this, use the same
layers of arithmetic gates, inserting the new repetitions of labels
within the layer of the original cycle. Keep the repeated distinction
tests on the global labels and omit the optional anchor. The first
replacement increases the number of terminals per layer by at most
a constant depending on $\ell$. Connect occurrences in layer order
and assign the entire interior and all its leaves to the earlier of
the two endpoint layers. Since no connection skips a layer, this
preserves the bound up to another constant. Put the final three-edge
rank witness in its own layer. The argument uses a fixed girth target,
in contrast to the growing length in Corollary~\ref{main:powergirth}.

There is an elementary example of what field dependence means here.
Use the elementary system imposing $t^2+1=0$. Over every field of
size at least five the reduction produces the very same array.
It has a complex completion and none over the reals. Over a finite
field of odd size $q\ge5$ it has a completion precisely for
$q\equiv1\bmod4$, because the multiplicative group is cyclic and
$-1$ is its element of order two. In characteristic two the value
$t=1$ works, so the same array succeeds over fields of characteristic
two with at least five elements. The conclusion does not prescribe
its behavior over the smaller fields. No array whose squares generate
can display this contrast between two infinite fields, by
Theorem~\ref{main:partition}. This distinguishes the two classes of
patterns without any assumption about separation of complexity classes.

\section{A unique completion for every assignment of units}\label{geo:sec}

The geometric question asks what the unobserved entries actually
parametrize. A reduction preserving solvability may have a large fiber
over every solution. Even a bijection over every field could miss a
nilpotent thickening. We will keep track of every auxiliary coordinate
over arbitrary commutative algebras. The payoff is that the coordinate
rings, including their nilpotents, can be recovered by substitution.

For perspective, the scheme-theoretic incidence constructions of Lee
and Vakil \cite{GEOLee} realize singularity types in the sense of
Murphy's law \cite{GEOVakil}. In that setting one allows equivalence
generated by smooth morphisms. Here the intermediate object will be an
actual open subscheme of the input scheme. It will occur as the entire
completion scheme of the output matrix. The distinction matters even
over a smooth point, since introducing an extra freely varying parameter
changes the local ring. Shitov's universality for nonnegative
factorizations \cite{GEONonnegative} uses a different solution space,
with a permutation symmetry of the factors. The rank-three
completion reduction in \cite{Shitov} concerns polynomial solvability.
Our construction uses rank two and separately controls the number of
observations and the parameters introduced in copying data.

\subsection{The integral statement}

For a finite list of labels $I$, start with the Laurent polynomial
ring $\mathbb Z[x_i^{\pm1}:i\in I]$. Impose finitely many equations
of the forms below, allowing repeated labels and discarding
duplicate equations.
\begin{equation}\label{geo:types}
 xy=z,\qquad x+y=z,\qquad x=1.
\end{equation}
Denote the spectrum of the resulting ring by $U$. A point of $U$
over a commutative ring $R$ assigns a unit of $R$ to every label
and satisfies the equations. This requirement on the variables is
part of the definition. For example, the equation $x+y=z$
requires the sum of two units to be a unit.

\begin{theorem}[Integral realization with unique witnesses]\label{geo:units}
From such a list of labels and equations one can construct a binary
partial matrix $M$ containing an observed identity block of order two
and having at most five observations in every row and every column.
There is an isomorphism of schemes over $\mathbb Z$
\[
                    X_M \simeq U .
\]
The numbers of rows, columns and observations are each at most a
constant times one plus the number of labels and equations. The
isomorphism is uniform under base change. In the direction from
completions to assignments each label is read from one matrix entry.
\end{theorem}

We first realize $U$ without imposing a bound on individual observation
counts. A separate argument afterward redistributes the observations.
It uses the fact that every vector in the first construction has at
least one designated position whose value is known to be a unit on the
entire solution scheme. The value need not be $1$ and the position
need not itself be observed.

\subsection{Coordinates and signed constants}

Use the two anchor rows and two anchor columns of
Lemma~\ref{main:anchor}. In these coordinates a row is a vector
$r=(r_1,r_2)$ and a column is a vector $c=(c_1,c_2)^{\mathsf T}$.
We suppress transposes when displaying a vector of known orientation.
The corresponding entry is $rc=r_1c_1+r_2c_2$. In particular the
ambient matrix has no remaining parameters once all its vectors
have been determined. We use the standard basis vectors $e_1,e_2$
in both orientations. Prescribing one coordinate to be $0$ or $1$
uses a single pairing with an appropriate standard vector.

The following elementary details allow negative coordinates with
only binary observations. First create a row and a column $(1,1)$
using two coordinates each. Pair a vector with the opposite $(1,1)$
to zero, prescribing one coordinate to be one. This gives either
$(1,-1)$ or $(-1,1)$. In a vector with second coordinate zero require
pairing to one with $(-1,1)$, obtaining $(-1,0)$. The same operation
with first coordinate zero and $(1,-1)$ gives $(0,-1)$. These steps
are carried out in both orientations. Thus a coordinate can be
required to equal $-1$ by pairing to one with a negative basis
vector. Pairing to zero with $(1,-1)$ requires equal coordinates.
No division by two has taken place. The construction still determines
the announced values in characteristic two, although some of the
separately named vectors then agree.

\subsection{Making both coordinates of both orientations available}

For a label $x$ introduce a row $R_x$ with second coordinate $1$.
Read the first coordinate as $x$. For each of the following lines
take a new vector. The middle column describes the restriction
imposed by the constant vectors. The next column gives one further
observation. A designation of equal coordinates uses the preceding
constant test.
\begin{center}
\begin{tabular}{llll}
\toprule
Vector & Restriction & Observation & Coordinates\\
\midrule
Column $U_x$ & second $0$ & $R_x U_x=1$ & $(x^{-1},0)$\\
Row $D_x$ & equal & $D_x U_x=1$ & $(x,x)$\\
Column $V_x$ & first $0$ & $D_x V_x=1$ & $(0,x^{-1})$\\
Column $K_x$ & first $-1$ & $R_x K_x=0$ & $(-1,x)$\\
Row $Q_x$ & first $0$ & $Q_x K_x=1$ & $(0,x^{-1})$\\
Column $L_x$ & equal & $Q_x L_x=1$ & $(x,x)$\\
Row $P_x$ & second $0$ & $P_x L_x=1$ & $(x^{-1},0)$\\
\bottomrule
\end{tabular}
\end{center}

The first observation says $xu=1$ for the first coordinate $u$ of
$U_x$. Since the coefficient ring is commutative, $x$ is a unit and
$u=x^{-1}$. Each subsequent line is a linear equation in one remaining
unknown with unit coefficient. For example $K_x$ is found by solving
$-x+(K_x)_2=0$, so $Q_x$ can be determined even without an independent
copy of $x$ in a row with first coordinate zero. These computations
prove uniqueness over rings with zero divisors as well.

Now a pairing of a fresh row to one with $U_x$ sets its first
coordinate to $x$, and pairing to one with $V_x$ sets its second
coordinate to $x$. For a fresh column the corresponding rows are
$P_x$ and $Q_x$. In particular one can require a vector to have
both coordinates equal to $x$ without any repeated observation of
the same entry. The constant constraint $x=1$ uses the still free
observation against the first coordinate of $R_x$.

\subsection{Two arithmetic operations}

For each requested equation $xy=z$ prescribe the coordinates of a
new row $(x,z)$ and a new column $(y,-1)$. Require their pairing
to be zero. Its value is exactly $xy-z$. Even if $x=y=z$ the
new row and column are separate, and the two copied coordinates in
the row use different vectors of the table.

For $x+y=z$ use two new unit labels $u,v$. Require $uz=x$ and $vz=y$
by the multiplication construction. Require the pairing of a new
row $(u,v)$ with the fixed column $(1,1)$ to be one. In the coordinate
ring of the two multiplication tests,
\[
 u=xz^{-1},\qquad v=yz^{-1},\qquad
 u+v-1=z^{-1}(x+y-z).
\]
The last equation therefore cuts out exactly the required ideal.
Both new unit labels are uniquely determined and are automatically
units whenever the original labels are units. No recursively generated
addition tests are required.

\begin{lemma}\label{geo:unbounded}
The construction up to this point gives a binary partial matrix $M_0$
with $X_{M_0}\simeq U$ over $\mathbb Z$. Every nonanchor vector has
a designated coordinate invertible in the coordinate ring of
$X_{M_0}$.
\end{lemma}
\begin{proof}
For any $R$, read the labels from a completion and use the table to
obtain inverses in $R$. The arithmetic tests then hold in $R$. Given
an assignment, the preceding formulas recover every vector and hence
every matrix entry. Starting with a completion, uniqueness at
each step recovers the original completion. Starting with an
assignment, the recovered first coordinates of the $R_x$ are the
original values. All formulas are natural in $R$, proving the scheme
isomorphism. Signed basis vectors have a unit coordinate by
construction, the table has this property because $x$ is a unit,
and the arithmetic tests use vectors with unit entries.
\end{proof}

\subsection{Copying a vector by a succession of inverse frames}

The larger the number of occurrences of a label, the more often the
same vector is used. For a scheme isomorphism the price of copying
cannot include an unspecified choice of a complementary vector.
We give the redistribution as a separate statement, so it also
applies to systems other than \eqref{geo:types}.

\begin{proposition}\label{geo:frames}
Let $M_0$ be an anchored binary partial matrix. Suppose for each
nonanchor row and column a coordinate in the anchor chart is specified
that is a unit on $X_{M_0}$. There is an anchored binary partial matrix
$M$ with $X_M\simeq X_{M_0}$ and at most five observations in each
row and column. The new order and number of observations are linear
in the sum of the old numbers of rows, columns and observations.
The construction uses only the pattern, values and designated
coordinate indices.
\end{proposition}
\begin{proof}
A row frame consists of two rows stacked in order to form a square
matrix $A$ in anchor coordinates. A column frame similarly has its
two columns juxtaposed to form a square matrix $B$. Connect opposite
frames by prescribing the four observations of $AB=I_2$. Over any
commutative ring this forces both matrices to be invertible, since
$\det A\det B=1$, and $B=A^{-1}$. In particular, if two consecutive
connections in a chain give $AB=A'B=I_2$, then $A'=A$. For a chain
starting with columns the argument is identical with multiplication
on the other side. No pairings between nonconsecutive frames need
to be prescribed.

Start one chain with the two anchor rows followed by the two anchor
columns. Extend by alternating fresh row and column frames. Every frame
on this chain is the standard frame, since the coordinates of the
anchors are fixed. We will take sufficiently many frames to allocate
each use of a standard basis vector a distinct occurrence with the
correct index and orientation.

For every original nonanchor vector start a separate chain, with
the original vector first in the initial frame. If its designated
coordinate is the first coordinate, take as second vector a new
copy of $e_2$, and if the second, take a new copy of $e_1$. Pin this
companion by two observations against standard basis vectors from the
standard chain. For example, the initial row frame and the next two
frames for a row $(a,b)$ with $a$ a unit are
\[
 \begin{pmatrix}a&b\\0&1\end{pmatrix},
 \qquad
 \begin{pmatrix}a^{-1}&-a^{-1}b\\0&1\end{pmatrix},
 \qquad
 \begin{pmatrix}a&b\\0&1\end{pmatrix}.
\]
The only observations within the chain are the identity blocks.
Take at least one connection even if there are no further uses of
the vector. In a completion of the original matrix the initial
determinant is a signed unit by hypothesis. Conversely, in a
completion of the new matrix the first connection forces this
determinant to be a unit \emph{before} we have recovered any of the
old constraints. This order of implications avoids using a property
of the old scheme to assume the correctness of the copies.

Place each original observation other than the anchor identity
between distinct allocated occurrences of the two endpoints, using
the first vector in an even-numbered frame on the appropriate
nonstandard chain, numbering from zero. For an anchor use the
standard chain. The two endpoints belong to different chains, since
the only observations of the old matrix joining two anchors were
in the identity block. The companion pins occur on second vectors
of initial frames and thus cannot conflict with an old observation.
Every used occurrence on the standard chain can be assigned separately,
including those used for companion pins. All new incidence positions
are therefore consistent.

Each vector at an interior frame has at most four observations
within the chain, two to each neighboring frame. Only one additional
observation is placed on each such vector. The initial companion
uses two pins and two observations to the next frame, and the anchor
block counts as a connection on the standard chain. This proves the
bound of five. For a vector with $d$ old uses one can allocate at
most $2d+2$ frames. The standard chain needs at most two new frames
per requested occurrence. Every connection has four observations,
proving the size bound.

Read the original vectors from the initial frames. Every old
observation is satisfied, by alternation. Conversely each old
completion extends uniquely to all frames by the inverse formulas.
Every remaining matrix entry is then determined by the anchor
chart, including entries between vectors that are widely separated
along a chain. This holds over each test ring and commutes with maps
of rings, proving the isomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{geo:units}]
Apply Proposition~\ref{geo:frames} to Lemma~\ref{geo:unbounded}.
The original rows $R_x$ remain first vectors in their initial frames.
The entries where they meet the first anchor column still give the
labels, even if observations have moved to other positions.
\end{proof}

The five-observation bound is a sufficient bound for this unique
extension argument. The four-observation reduction for existence has
a different objective. The ability to find a suitable auxiliary
frame at a field point does not by itself select a frame functorially
over all coefficient rings.

\section{Prescribed open subschemes and formally real points}\label{geo:opens}

We pass from Laurent equations to ordinary polynomial equations
over $\mathbb Q$. It is useful to distinguish two kinds of data
that one may wish to retain. One is a finite set of points of
an affine scheme, possibly including nonclosed points. The other
is a class of field-valued points, possibly spread over infinitely
many field extensions. A single choice of coordinates can retain
both.

\begin{theorem}\label{geo:open}
Let $X=\operatorname{Spec}A$ be an affine scheme of finite type
over $\mathbb Q$. For any finite set $S$ of points of $X$ there
exist $p\in A$ and an anchored binary partial matrix $M$ with at
most five observations in every row and column such that
\[
             X_{M,\mathbb Q}\simeq D_X(p)=\operatorname{Spec}A[1/p].
\]
The principal open contains $S$, contains every associated point
of $X$ and is schematically dense. For every formally real field
$F$ the inclusion $D_X(p)\to X$ induces a bijection on $F$-points.
\end{theorem}

Here $X_{M,\mathbb Q}$ denotes base change to $\mathbb Q$.
A formally real field is one admitting a field ordering, equivalently
one in which $-1$ is not a sum of squares \cite{GEOReal}. The maps
of the theorem do not depend on the choice of an ordering. The
inclusion of the open subscheme is given by reading some entries
of the completion and subtracting others.

\subsection{A pair of everywhere positive coordinates}

A translation $x\mapsto x+c$ can avoid zero at any given finite
list of characteristic-zero points. It can fail on the real line
at $x=-c$. We will use two positive quantities with difference $x$.
For a positive integer $c$ put
\[
                    a=x^2+c,\qquad b=x^2+x+c.
\]
In an ordered field $a>0$ and $4b=(2x+1)^2+4c-1>0$.
The two coordinates are specified relative to one another by the
single equation
\begin{equation}\label{geo:pair}
                      a+2ab=b^2+a^2+c.
\end{equation}
Indeed $x=b-a$ and rearranging gives $a=(b-a)^2+c$. In particular
the polynomial substitution and its inverse work over rings with
nilpotents. There is no square-root choice.

Let $S'$ be the union of $S$ and the associated points of $X$.
It is finite, since $A$ is Noetherian \cite{GEOAssoc}. For each
coordinate function $x$ we can choose $c$ so that both $a,b$ remain
nonzero in the residue field of each point of $S'$. Each point
forbids at most two positive integers, by characteristic zero.
One of the first $2|S'|+1$ positive integers therefore works. A
different integer can be used for each coordinate.

\subsection{Encoding a polynomial presentation}

Write down a finite polynomial presentation of $X$ and put a new
coordinate on each intermediate wire of an arithmetic circuit for
its equations. Include its output tests. Every new equation defining
a wire has the form $y-g=0$ with $g$ in earlier variables. Successive
substitution therefore eliminates all added coordinates as rings,
without any hypothesis that $X$ is reduced. One may arrange that
every equation involves a bounded number of wires, with operations
addition, negation and multiplication and tests for zero or one.
A rational constant $m/n$, $n>0$, can be encoded by $ny=m$ using
integer arithmetic, since $n$ is invertible over $\mathbb Q$.
Generate the integers themselves in binary by doubling and adding
one, with an optional negation. Thus this presentation is also
available in polynomial time from rational circuits.

Use a pair $(a,b)$ for each original or intermediate wire, choosing
the constants as above on the isomorphic scheme with wires. Replace
each wire by $b-a$, impose \eqref{geo:pair}, and move negative
monomials of every equation to the other side. As an illustration
the multiplication $xy=z$ becomes
\begin{equation}\label{geo:splitmul}
 b_x b_y+a_x a_y+a_z=b_x a_y+a_x b_y+b_z.
\end{equation}
Equality of a wire to zero simply requires $b=a$. Equality to one
requires $b=a+1$. At this stage we have a polynomial presentation
of the \emph{whole} original scheme, with each side of each equation
a sum of monomials with positive coefficients, allowing an empty sum.

Every monomial in the paired variables is nonzero on $S'$ and
positive at all points over ordered fields. Its construction by
multiplication thus uses intermediate values with both properties.
A sum of these monomials can vanish at a point whose residue field
has no ordering. To guard against cancellation, start both sides
of each equality with the same positive integer $h$. Add the
monomials to $h$ one at a time, in any fixed order, and identify
the two final outputs. For any point of $S'$ and any initial
segment on either side, at most one integer $h$ makes the
corresponding partial sum vanish in the residue field. There are
only finitely many such tests. Choose $h$ independently for each
equation to avoid them all. This procedure applies also to
\eqref{geo:pair}, where the offset is separate from $c$. Constants
and their intermediate positive-integer values can all be built
from the unit label $1$.

\begin{proof}[Proof of Theorem~\ref{geo:open}]
Before requiring invertibility, the resulting equations still
present $A$ over $\mathbb Q$. In fact the two occurrences of $h$
cancel, every intermediate operation defines its output uniquely,
and identification of the two final labels is precisely the quotient
by their difference. Conversely reconstruct the wires by $x=b-a$.
These are inverse substitutions modulo the defining equations.

Let $p$ be the product in $A$ of all labels in the resulting
presentation. In a commutative ring a finite product is a unit
precisely when every factor is a unit. The presentation by unit
equations therefore gives $A[1/p]$. It uses only the equations
\eqref{geo:types}, so Theorem~\ref{geo:units} gives $M$ as asserted.
The construction ensures $p$ vanishes at none of the points in
$S'$ and at no formally real field point. Hence all the required
points factor through the open, uniquely.

For schematic density it suffices that $A\to A[1/p]$ be injective.
The zero divisors in a Noetherian ring form the union of its
associated primes \cite{StacksZero}. Here $p$ lies in none of them.
Consequently no nonzero element is killed by a power of $p$.
In particular the argument retains information at embedded
associated points as well as the generic points of irreducible
components. The empty scheme also satisfies the statement, with
its zero coordinate ring.
\end{proof}

\subsection{The effective construction}

The choice of $c,h$ just made uses the points the open should contain.
There is a uniform alternative if the only points to be retained
are the formally real ones. This version matters for complexity
statements because its cost does not involve testing nonvanishing
on arbitrary components.

\begin{theorem}[Preservation of all formally real points]\label{geo:effective}
From an affine $\mathbb Q$-scheme $X$ given by arithmetic circuits
for polynomial equations, one can construct in polynomial time an
anchored binary $M$ with at most five observations per line and an
isomorphism
\[
                  X_{M,\mathbb Q}\simeq D_X(p)
\]
for some $p$ given by a polynomial-size circuit. The induced maps
\[
                     X_M(F)\ \longleftrightarrow\ X(F)
\]
are mutually inverse for every formally real field $F$, by the
same formulas for all $F$. They can be computed by polynomial-size
arithmetic circuits allowing division by quantities that are nonzero
on the indicated sets. No density requirement on $D_X(p)$ is made
in this effective assertion.
\end{theorem}
\begin{proof}
Take $c=h=1$ throughout. Every label is then positive in every
ordering at each point over an ordered field. The coordinate ring
and localization arguments of Theorem~\ref{geo:open} are independent
of the size of the chosen positive integers. Each original gate
has bounded arity and degree in its wire variables. Replacing the
wires by differences and expanding that gate takes bounded size.
Here it is important to expand one gate at a time. Expanding a
polynomial computed by the entire circuit might be exponentially
expensive. The constant preparation, assignment of vectors and
copying by inverse frames have polynomial cost by
Theorem~\ref{geo:units}. The product of all resulting labels also
has a circuit of polynomial size.

On going from a point to a matrix we use division only to invert
known units or invert the frames with their signed unit determinants.
Filling all entries by pairings takes a quadratic number of operations
in the sum of the matrix dimensions. Going back uses only entries
against anchor columns and subtraction of paired coordinates.
The size bound concerns the description and the arithmetic circuit,
without claiming that all rational numbers evaluated by that circuit
have polynomial bit length.
\end{proof}

There is a reason for the density qualification. On the affine
scheme with one coordinate $x$ satisfying $x^2+1=0$, taking $c=1$
makes $a=0$ identically, so the resulting open is empty. There
were no formally real points to preserve. The adjustable constants
in Theorem~\ref{geo:open} avoid this failure. In particular the
fixed choice and the choice retaining additional prescribed points
give different guarantees.

\begin{corollary}\label{geo:realsets}
Over $\mathbb R$ the maps of Theorem~\ref{geo:effective} are
semialgebraic homeomorphisms for the Euclidean topologies. If
$X(\mathbb R)$ is compact then the full space of real rank-two
completions is compact. If $X(F)$ is finite for a formally real
field $F$, the number of completions over $F$ is exactly its
cardinality.
\end{corollary}
\begin{proof}
Both directions are given by regular functions on neighborhoods of
all the relevant real points and hence are continuous semialgebraic
maps. The last assertion uses the pointwise bijection.
\end{proof}

For example, use the equations $x_i^2=x_i$ for Boolean inputs and
represent negation and conjunction by $1-x$ and $xy$, respectively.
Require the output of an acyclic Boolean circuit to equal one.
Each satisfying bit string has a unique extension to the wires and
each wire is idempotent on those assignments. Over $\mathbb Q$
the input algebra before imposing the final test is a product of
one copy of $\mathbb Q$ per bit string, by the Chinese remainder
theorem and substitution of the wires. The final test retains
precisely the satisfying factors. Every retained point is rational.
Thus the effective construction gives one completion per satisfying
assignment, and the resulting scheme over $\mathbb Q$ is reduced,
with no further points over any extension of $\mathbb Q$. The
counting reduction is parsimonious. We do not need a general
assertion about membership of a real solution-counting problem
in a discrete counting class.

\section{Whole finite schemes and local geometry}\label{geo:finitepart}

The examples over Boolean inputs have no infinitesimal ambiguity.
We now allow arbitrary local algebras. The distinction between
retaining every point and retaining a prescribed finite set of
points is particularly simple in dimension zero.

\begin{corollary}\label{geo:finite}
Every finite $\mathbb Q$-scheme is isomorphic to $X_{M,\mathbb Q}$
for some binary partial matrix with an observed identity of order
two and at most five observations per line. For any affine scheme
$X$ of finite type over $\mathbb Q$, its local rings at any finite
list of points occur simultaneously as the local rings of one
such completion scheme.
\end{corollary}
\begin{proof}
A finite $\mathbb Q$-scheme is affine with Artinian coordinate
ring. Its topological space is finite. Retain all points in
Theorem~\ref{geo:open}. The element $p$ avoids every maximal ideal
and hence is a unit. In general retain the points in the given
list. The localization $A[1/p]$ localized further at such a point
has local ring $A_{\mathfrak p}$ since $p\notin\mathfrak p$.
\end{proof}

One can also retain any chosen finite closed subscheme supported on
the selected points. Indeed the pullback of the open to that
subscheme contains its entire underlying space, so the pullback is
the full subscheme. This gives a simultaneous statement for systems
of infinitesimal neighborhoods. For a rational point $x$ in the open
and any local Artinian $\mathbb Q$-algebra $B$ with residue field
$\mathbb Q$, consider the diagram
\[
\begin{array}{ccc}
 X_M(B)&\longrightarrow& X(B)\\
 \downarrow && \downarrow\\
 X_M(\mathbb Q)&\longrightarrow& X(\mathbb Q).
\end{array}
\]
Over the corresponding bottom points, the upper map induces a
bijection of fibers. In fact the value of $p$ on any lift of $x$
is a unit of $B$, since its residue is nonzero. The same argument
applies with the fixed choices of Theorem~\ref{geo:effective} at
every rational point.

\subsection{A unique completion of arbitrary multiplicity}

Fix $k\ge1$ and $d_1,\ldots,d_k\ge2$. Consider the finite algebra
\[
 B=\mathbb Q[t_1,\ldots,t_k]/(t_1^{d_1},\ldots,t_k^{d_k}).
\]
It has one geometric point, and that point is rational. Consequently
Theorem~\ref{geo:effective} already realizes all of $\operatorname{Spec}B$.
The completion is unique even over the algebraic closure, has
local length $\prod_i d_i$, and has tangent dimension $k$.
Indeed the monomials of multidegree strictly below the tuple
$(d_i)$ in every coordinate form a basis. In the maximal ideal
$\mathfrak m$ generated by the $t_i$, their linear classes form
a basis of $\mathfrak m/\mathfrak m^2$.

More information survives than length and tangent dimension. The
Hilbert series of the associated graded local ring is
\[
 \sum_{j\ge0}\dim_{\mathbb Q}(\mathfrak m^j/\mathfrak m^{j+1})\,z^j
          =\prod_{i=1}^k(1+z+\cdots+z^{d_i-1}).
\]
For example, exponent lists $(2,6)$ and $(3,4)$ yield the same
length and tangent dimension, but the degree-two coefficients
are two and three. Hence even the second-order neighborhoods can
distinguish two unique completions that point counts, length and
first-order data cannot distinguish.

A binary-power circuit for the defining monomials has size
$O(k+\sum_i\log d_i)$. With its wires retained the same bound holds
for the number of observations, since the elementary operations
in Theorem~\ref{geo:effective} and the frame construction have
constant cost per gate or incidence. In particular exponential
local length at one geometric completion is compatible with a
linear number of observations in the logarithm of that length.

\subsection{A simultaneous obstruction to lifting}

The algebra $\mathbb Q[t]/(t^d)$ with $d\ge2$ gives a direct
test of the equations over nonreduced rings. Write
$B_j=\mathbb Q[\epsilon]/(\epsilon^j)$. For $j\le d$ the substitution
$t\mapsto\epsilon$ gives a $B_j$-point. For $j=d$ this completion
has no lift to $B_{d+1}$. Any proposed lift of the coordinate would
have to be $\epsilon+c\epsilon^d$ for some rational $c$, and
\[
             (\epsilon+c\epsilon^d)^d=\epsilon^d\ne0
                           \quad\text{in }B_{d+1}.
\]
The scheme isomorphism commutes with the quotient map on these
coefficient rings. Thus it is the completion itself that cannot be
lifted, irrespective of which missing entries one tries to adjust.
This obstructed lift coexists with a constant lift of the underlying
rational point to rings of every order.

\subsection{Passage to almost every prime}

The integral origin of the equations gives a consequence for
finite schemes that keeps track of the nonreduced structure in
each characteristic separately.

\begin{proposition}\label{geo:spread}
Let $B$ be a commutative algebra free of finite rank $d$ over
$\mathbb Z$. There are an anchored binary partial matrix $M$ with
line bound five and a positive integer $N$ such that for every
$\mathbb Z[1/N]$-algebra $R$,
\[
 X_M(R)\simeq \operatorname{Hom}_{\mathbb Z\text{-alg}}(B,R)
\]
naturally. In particular over every prime not dividing $N$ the
completion scheme is finite with coordinate algebra of dimension
$d$ over the prime field.
\end{proposition}
\begin{proof}
Use Corollary~\ref{geo:finite} for $B\otimes\mathbb Q$, writing
$C$ for the integral coordinate ring of the resulting matrix.
Both $B$ and $C$ are finitely presented over $\mathbb Z$.
For $B$ this follows directly from its multiplication table in
a basis, with the identity expressed in that basis. For $C$ use
the finite minors presentation. The images of the finitely many
generators under the two inverse rational isomorphisms can be
represented by polynomials over some $\mathbb Z[1/N_0]$.
The images of the defining relations and the differences between
the two composites and the respective identity maps on generators
vanish after tensoring with $\mathbb Q$. Each of these finitely many
elements is annihilated by a nonzero integer. Invert all those
integers as well, giving a single $N$. The maps are now well-defined
inverse homomorphisms over $\mathbb Z[1/N]$. Reduction at any
remaining prime retains the dimension of the free module $B$.
\end{proof}

For example, if $B$ is the quotient by a monic integer polynomial,
the complete factorization into local algebras modulo $p$ occurs on
one and the same matrix for almost all primes. Choosing $B$ instead
to be a truncated polynomial algebra retains nilpotents even at
primes where there is only one geometric point. The excluded
primes in Proposition~\ref{geo:spread} need not form an empty
set. A pinned equation $1+1=z$ among units already excludes
characteristic two.

\section{Rational points under smoothness and local conditions}\label{geo:rational}

Smoothness of the completion scheme might appear to exclude the
equations most useful in reductions. Indeed, if a rational point
of $X$ is singular, no open neighbourhood of that point will do.
The invariant we retain in this section is the set of rational
points, with explicit inverse maps. This change of invariant allows
us to keep the dimension small, impose geometric integrality, and
simultaneously prescribe points at all completions of $\mathbb Q$.

For comparison, Poonen \cite{GEOPoonen} gives an algorithm reducing
rational solubility to existence of rational points on smooth
projective geometrically integral varieties over number fields.
Here the target is affine, over $\mathbb Q$, and comes with a
specific sparse presentation. The construction will preserve the
number of rational solutions, even when the source is finite and
the target has positive dimension.

\begin{theorem}[Smooth realization with local points]\label{geo:smooth}
Given a finite system of polynomial equations over $\mathbb Q$ in
$m$ variables, defining $X\subseteq\mathbb A^m_{\mathbb Q}$, one
can construct in polynomial time an anchored binary matrix $M$ with
at most five observations on any line such that
\begin{enumerate}
\item $X_{M,\mathbb Q}$ is smooth and geometrically integral of
dimension $m+1$,
\item $X_M(\mathbb R)$ and $X_M(\mathbb Q_p)$ for every prime $p$
are nonempty,
\item $X_M(\mathbb Q)$ is in explicit bijection with $X(\mathbb Q)$.
\end{enumerate}
The construction allows equations given by arithmetic circuits.
Both maps in the bijection have polynomial-size arithmetic circuits
with divisions defined everywhere on the respective rational points.
\end{theorem}

Two classical facts about squares enter the construction. We include
the details because the fields over which they hold will matter
when we pass to an open subscheme.

\begin{lemma}\label{geo:fermat}
The only rational affine point on $Y^2=z^3+z$ is $(0,0)$.
\end{lemma}
\begin{proof}
A negative $z$ gives a negative right hand side. Write a positive
$z$ as $a/b$ in lowest terms with $a,b>0$. We obtain
\[
                 (b^2 Y)^2=ab(a^2+b^2).
\]
A rational square root of an integer is integral. The three factors
on the right are pairwise coprime, so each must be a square. This
would give positive integers $x,y,w$ with
\[
                         x^4+y^4=w^2.
\]
Here is Fermat's descent in the form needed. Choose a solution
with $w$ least. Then $x,y$ are coprime, as a common divisor $d>1$
would allow division of $w$ by $d^2$. They cannot both be odd,
by reduction modulo four. Take $x$ odd and $y$ even.
The primitive right triangle with legs $x^2,y^2$ gives
\[
       x^2=r^2-s^2,\qquad y^2=2rs,\qquad w=r^2+s^2
\]
for coprime integers $r>s>0$ of opposite parity. Indeed
$(w+x^2)/2$ and $(w-x^2)/2$ are coprime positive integers with
product $(y^2/2)^2$, hence are squares.
Reduction of $x^2=r^2-s^2$ modulo four forces $r$ odd.
The square $2rs$ now gives $r=u^2$ and $s=2v^2$.

Apply the same triangle parametrization to the coprime legs
$x,2v^2$ with hypotenuse $u^2$. There are coprime positive integers
$A,B$ with $2v^2=2AB$ and $u^2=A^2+B^2$. Thus $A$ and $B$ are
squares, producing a new solution with last coordinate $u<w$.
This contradicts minimality. The remaining possibility $z=0$
gives $Y=0$.
\end{proof}

\begin{lemma}\label{geo:local}
The classical intersective polynomial \cite[p.~6]{LS}
\[
                  H(U)=(U^2-13)(U^2-17)(U^2-221)
\]
has no rational zero. Each completion $K$ of $\mathbb Q$ admits
an embedding of at least one of the real quadratic fields
$\mathbb Q(\sqrt{13}),\mathbb Q(\sqrt{17}),\mathbb Q(\sqrt{221})$.
In particular it contains a root of $H$.
\end{lemma}
\begin{proof}
The radicands are positive nonsquares in $\mathbb Q$.
For an odd prime $p$ different from $13$ and $17$, if neither
$13$ nor $17$ is a square modulo $p$, their product is a square
because the square subgroup has index two. For $p=13$ use
$17\equiv4$, and for $p=17$ use $13\equiv8^2$. Each selected square
is nonzero modulo $p$ and lifts by the simple root form of Hensel's
lemma \cite{GEOSerre}. At $2$ start with $1^2\equiv17\bmod 8$.
Given an odd root $r_n$ modulo $2^n$ with $n\ge3$, the squares
of $r_n$ and $r_n+2^{n-1}$ differ by $2^n$ modulo $2^{n+1}$.
Choosing the candidate with the required square changes the approximation by a multiple of $2^{n-1}$, giving a Cauchy sequence
converging to a square root of $17$. At the real place every
radicand works. The resulting roots define the claimed embeddings
since each quadratic is irreducible over $\mathbb Q$.
\end{proof}

\subsection{An affine construction with a fixed derivative condition}

Let $f_1,\ldots,f_s$ be the defining polynomials of $X$. Put
\[
  L(x,u)=\left(u^2+\sum_{j=1}^s f_j(x)^2\right)H(u),\qquad
  G(x,u,z)=z^3+z-L(x,u)^2.
\]
In $m+3$ variables define the affine scheme
\begin{equation}\label{geo:surface}
       W=\{(x,u,z,v)\mid G(x,u,z)=0,\quad(3z^2+1)v=1\}.
\end{equation}
The second equation is fixed independently of the degrees and
singularities of the input. Its function is to make the projection
to $(x,u)$ \'etale wherever we retain a point. We will have no
need to choose a generic parameter by testing smoothness. Even
if all $f_j$ vanish identically, the polynomial $L$ is monic of
degree eight in $u$.

\begin{proposition}\label{geo:integral}
The scheme $W$ is smooth and geometrically integral of dimension
$m+1$. The morphism
\[
                   X\longrightarrow W,\qquad x\mapsto(x,0,0,1)
\]
is a closed immersion inducing a bijection on rational points.
For every root $r$ of $H$, the whole affine space given by
$u=r$, $z=0$, $v=1$ lies in $W$ after scalar extension.
\end{proposition}
\begin{proof}
We give a polynomial proof of geometric integrality. Set
$A=\overline{\mathbb Q}[x_1,\ldots,x_m,u]$. If $G$ were reducible
over the fraction field of $A$, the cubic would have a root $q$
there. As $G$ is monic and $A$ is integrally closed, $q$ belongs
to $A$. Factor the equation as
\[
                       q(q-i)(q+i)=L^2,\qquad i^2=-1.
\]
All three factors are nonzero since $L$ is nonzero. They are
pairwise coprime in the unique factorization domain $A$, since
their differences are nonzero constants. Thus each is a square,
all constant units admitting square roots. Writing $q=a^2$ and
$q-i=b^2$ gives $(a-b)(a+b)=i$. Both factors are units, hence
constants. This forces $q$ constant, contradicting the positive
degree of $L$ in $u$. Gauss's lemma gives irreducibility in $A[z]$.

In the domain $A[z]/(G)$ the element $3z^2+1$ is nonzero by its
degree in $z$. Inverting it gives precisely the geometric coordinate
ring of $W$, a nonzero domain. The hypersurface has dimension
$m+1$ and so does its nonempty principal open. For smoothness the
Jacobian minor for $z,v$ in \eqref{geo:surface} equals
$(3z^2+1)^2$, a unit. Equivalently, the monic cubic with derivative
inverted gives the standard \'etale presentation over the polynomial
ring in $x,u$.

The displayed map is induced by a surjection onto the coordinate
ring of $X$. For a rational point of $W$, Lemma~\ref{geo:fermat}
applied with $Y=L(x,u)$ gives $z=L=0$. Since $H(u)$ cannot vanish
at a rational number, $u^2+\sum_j f_j(x)^2=0$. Thus $u=0$ and
every $f_j(x)=0$. The derivative condition fixes $v=1$. Conversely,
when $u=r$ is a root of $H$, the value $L=0$ imposes no condition
on $x$. This proves all assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{geo:smooth}]
Apply Theorem~\ref{geo:effective} to $W$ to obtain a matrix
whose completion scheme over $\mathbb Q$ is an open $W^\circ$
of $W$. Every rational point of $W$ belongs to $W^\circ$.
For a place with completion $K$, take a field $F$ from
Lemma~\ref{geo:local} and the corresponding root $r\in F$.
The point $(0,r,0,1)$ of $W(F)$ survives passage to $W^\circ(F)$,
because $F$ admits an ordering. Its image under the chosen embedding
in $K$ belongs to $W^\circ(K)$. This order of operations is
essential. Applying a statement about formally real fields directly
to a $p$-adic field would give no such conclusion.

In particular $W^\circ$ is nonempty. The smoothness, dimension
and geometric integrality follow from Proposition~\ref{geo:integral}
and passage to a nonempty open. For the bijection use the closed
immersion of that proposition followed on points by the explicit
maps of Theorem~\ref{geo:effective}, with inverse given by reading
the $x$-coordinates. Forming $W$ takes a number of extra gates
linear in one plus the number of input equations. The subsequent
construction has the polynomial bounds of Theorem~\ref{geo:effective}.
\end{proof}

\subsection{Arithmetic consequences and the scope of the bijection}

\begin{corollary}\label{geo:promise}
Rational polynomial solvability reduces in polynomial time to
existence of a rational completion on the promise that the anchored
binary input has at most five observations per line and that its
completion scheme over $\mathbb Q$ is smooth, geometrically integral
and everywhere locally soluble. Conversely a rational polynomial
solvability algorithm decides the promised problem. The reductions
in both directions preserve the sets of solutions up to explicit
bijection.
\end{corollary}
\begin{proof}
Use Theorem~\ref{geo:smooth} in one direction. In the other, take
one variable for each missing entry and all minors of order three.
There are polynomially many and they have bounded degree. The
specified identity submatrix guarantees rank at least two. One may
also use the two coordinates per vector from Lemma~\ref{main:anchor}.
If ordinary lists of polynomials are required, replace circuit
gates by new variables and their defining equations. Their values
are forced in evaluation order.
\end{proof}

The promise is guaranteed by the construction without solving any
local decision problem. This is an equivalence of decision tasks,
leaving the decidability of rational polynomial solvability open.
In particular neither the existence of points in every completion
of the ground field nor smoothness suffices to turn the promise
into a positive answer.

\begin{example}[Empty and finite sets of rational completions]
For $m=0$ take the equation $1=0$. The affine curve
\[
               z^3+z=(1+u^2)^2H(u)^2,\qquad (3z^2+1)v=1
\]
has points over all completions of $\mathbb Q$ and no rational
point. Its constructed open gives a smooth geometrically integral
completion curve with the same property. Taking $m$ unused
variables gives every positive dimension.

For $m=1$ and any positive integer $N$, take the input equation
$\prod_{j=1}^N(x-j)=0$. The resulting completion surface has
exactly $N$ rational points. To increase the dimension to any
$d\ge2$ use $m=d-1$ variables and additionally require all but
the first variable to vanish. The extra variables increase the
dimension on the smooth target while leaving the number of rational
points unchanged.
\end{example}

\begin{corollary}\label{geo:weak}
Every matrix from Theorem~\ref{geo:smooth} constructed as above
admits a regular function on its rational base change that
vanishes at every rational point and takes a nonzero value at
a point over each completion of $\mathbb Q$. In particular the
rational points are never Zariski dense and their image in the
points over any one completion is never dense in the local topology.
\end{corollary}
\begin{proof}
Transport $u$ from $W^\circ$. It is zero on rational points and
at the local points exhibited in the proof takes a root of $H$,
all of which are nonzero. Thus its zero set is a proper closed
subset. Over a local field the function is continuous, so its
zero set is closed also for the local topology.
\end{proof}

One can see the difference between rational and geometric data
even at rational points that do exist. Suppose that the original
scheme is the doubled origin, given by $x^2=0$. The finite scheme
construction of Corollary~\ref{geo:finite} preserves this nilpotent
thickening exactly. In \eqref{geo:surface}, the substitution
$u=z=0$, $v=1$ gives only $x^8 H(0)^2=0$. Recovering the original
closed subscheme requires imposing $x^2=0$ as well.
At the origin of the smooth target, the tangent coordinates
$dx,du$ are free and the linearized equations force $dz=dv=0$.
There is a single rational point, yet there are two independent
tangent directions on the ambient smooth surface. These two modes
of realization answer different questions about the same input.

\section{Integral completion via determinants}\label{int:section}

In this part the unknown entries are required to be \emph{integers}. We measure the rank of the completed matrix over $\mathbb Q$. All observations are signed integers given in binary, with an independent unknown at each remaining position. We distinguish the size of an integer in this encoding from its absolute value. For example a construction listing all residue classes modulo one nonzero observation need not have polynomial size.

\begin{theorem}\label{int:main}
Deciding whether a partially specified integer matrix has an integer completion of rank at most two is $\mathrm{NP}$-complete. The same holds for rank exactly two. For both problems the following statements hold.
\begin{enumerate}
\item Every feasible instance admits integer factors of inner dimension two with polynomially many bits per entry.
\item Hardness holds even for observations from $\{0,1\}$ with a prescribed identity anchor, a planar observation graph, at most four observations in any row, and at most two in any column.
\end{enumerate}
\end{theorem}

The two assertions require different arguments. Planar colorings account for hardness. For membership, treating a bound on the observed entries as a bound on all vector coordinates would leave a gap. The unobserved entries can be arbitrarily large in valid solutions. We control the size of \emph{one} solution by replacing the consistency conditions around cycles by equations in a fixed group. Only powers of a fixed unipotent matrix have unknown exponents. This feature lets us give a direct small-solution argument using free cancellation. We also explain how the result follows from the general theory of compressed exponent equations.

If dimensions are encoded in binary and the input lists only observations, one can discard unobserved rows and columns when testing the upper rank bound. For exact rank two, retain up to two completely blank rows and up to two completely blank columns, in addition to those incident with observations. Indeed from a solution keep the indices of a nonzero minor of order two and the observed indices. Fully blank indices can be relabeled freely, and padding with zero rows and columns preserves this minor. Thus all the arguments can be made on a matrix of dimensions polynomial in the input length, with zero factors understood at discarded indices.

\subsection{The factorization and the determinant constraints}

\begin{lemma}\label{int:factor}
For any integer matrix $X$ and nonnegative integer $r$, the inequality $\operatorname{rank}_{\mathbb Q}X\le r$ holds if and only if $X=UV$ with integer matrices $U,V$ of inner dimension $r$.
\end{lemma}
\begin{proof}
Let $m$ be the row count. The columns generate a subgroup of $\mathbb Z^m$. This subgroup is free, and its rank equals the dimension of its rational span, by the structure theorem over a principal ideal domain. Use a basis as the columns of $U$ and take the corresponding integer coordinates as the columns of $V$. Pad both factors with zeros when needed. The converse follows by scalar extension.
\end{proof}

We use the same symbol $a_{ij}$ for the observed label and identify an observed position with an edge $ij$ of the bipartite observation graph. Represent a row of the left factor by a vector $x_i$ written vertically. If the corresponding column of the right factor is $(u_j,v_j)^{\mathsf T}$, put $y_j=(-v_j,u_j)^{\mathsf T}$. Then
\[
              \det(x_i,y_j)=x_i^{\mathsf T}(u_j,v_j)^{\mathsf T}.
\]
The problem with rank at most two is therefore exactly the existence of integral two-vectors, one per vertex, satisfying the given oriented determinant equations. The orientation is from row to column throughout.

Call a vertex active if it has an incident nonzero observation. All inactive vertices can be assigned zero vectors for this problem. Discard them and their edges, but keep \emph{every} observed edge between active endpoints, including those labeled zero. In a solution each active vector $v$ has a unique expression
\[
             v=c_v\,u_v,\qquad c_v>0,\quad
             u_v\in\mathbb Z^2,\quad \gcd((u_v)_1,(u_v)_2)=1 .
\]
We also use the vertex name as a subscript for the vector at that vertex. A sign belongs to the primitive vector, never to its content $c_v$. On a nonzero edge the product of the two contents divides $|a_{ij}|$. In particular every content is bounded by the absolute value of some nonzero input integer. We can guess positive contents using the input bit bound, check divisibility at each edge, and write
\begin{equation}\label{int:normal}
           d_{ij}=\frac{a_{ij}}{c_i c_j},\qquad
           \det(u_i,u_j)=d_{ij}.
\end{equation}
If no active vertex remains, the zero matrix is a solution. Otherwise one branch of these choices is feasible exactly when the original problem is feasible. A verifier can check the proposed contents by division alone.

\subsection{Relative matrices and the signed double cosets}

Set
\[
 G=\mathrm{SL}_2(\mathbb Z),\qquad
 e=\binom10,\qquad T=\begin{pmatrix}1&1\\0&1\end{pmatrix},
 \qquad S=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
A primitive vector is $g e$ for some $g\in G$, by B\'ezout's identity. Its lifts differ by right multiplication by the stabilizer $\langle T\rangle$ of $e$. The equality
\[
       \det(g_i e,g_j e)=\det(e,g_i^{-1}g_j e)
                       =(g_i^{-1}g_j)_{21}
\]
explains which double cosets we need.

\begin{lemma}\label{int:coset}
For $d\ne0$, matrices $X\in G$ with $X_{21}=d$ form one double coset of $\langle T\rangle$ for each invertible residue $a$ modulo $|d|$, specified by $X_{11}\equiv a\bmod |d|$. For $|d|=1$ there is a single class. Representatives can be constructed with bit length $O(\log(2+|d|))$ per entry from the residue and $d$. For $d=0$ the two representatives are $I$ and $-I$.
\end{lemma}
\begin{proof}
Left multiplication by $T^k$ adds $kd$ to the upper entry of the first column. Right multiplication by $T^l$ keeps the first column fixed and adds $l$ times that column to the second. Conversely, first columns with the indicated residue can be made equal by such a left multiplication. Two matrices of determinant one with the same first column differ by such a right multiplication.

Choose $0\le a<|d|$ in the indicated class and choose $0\le b<|d|$ with $ab\equiv1\bmod |d|$. For $|d|=1$ use $a=b=0$. A representative is
\[
 A(d,a)=
 \begin{pmatrix}
    a&(ab-1)/d\\ d&b
 \end{pmatrix}.
\]
The congruence follows from the determinant-one identity and is sufficient. In particular the residue of the lower right entry is already fixed by $a$. For $d=0$ both diagonal entries must equal the same sign, giving the two stated classes.
\end{proof}

For each edge $e'$ choose one representative $A_{e'}$ from the lemma at the normalized determinant. In the rest of the argument the letter $e'$ as an edge index is independent of the first coordinate vector $e$. Write
\begin{equation}\label{int:transfer}
 X_{e'}=T^{p_{e'}}A_{e'}T^{q_{e'}},
 \qquad p_{e'},q_{e'}\in\mathbb Z.
\end{equation}
The representatives can be guessed with polynomially many bits in total, even when there are exponentially many possible residues for a single observation. At this point there is still no bound on the unknown exponents. For $d=0$ the two powers could be combined, but keeping the same expression on all edges simplifies the argument.

\begin{example}
For $d=-5$ and residue $2$, one can use
\[
 A=\begin{pmatrix}2&-1\\-5&3\end{pmatrix}.
\]
The first column of $T^pAT^q$ is $(2-5p,-5)^{\mathsf T}$ and the lower right entry is $3-5q$. Both signs of $p$ and $q$ are needed to cover the class. Prescribing independent residues for the two diagonal entries would overcount the choices. In contrast, a zero edge allows two possible relative signs even though its determinant imposes no size on an exponent.
\end{example}

\subsection{Eliminating the vertex lifts}

Fix a rooted spanning forest of the active graph. For each vertex $v$ let $P_v$ be the product of the transfers on the unique path from its root to $v$. Use the inverse transfer when traversing an edge backwards and take the empty product to be $I$. For every edge $e':i\to j$ outside the forest put
\begin{equation}\label{int:cycle}
               W_{e'}=P_i X_{e'}P_j^{-1}.
\end{equation}

\begin{proposition}\label{int:loops}
The normalized system \eqref{int:normal} is solvable if and only if there is a choice of the edge representatives for which all equations $W_{e'}=I$ in \eqref{int:cycle} have a common integer solution in the exponents. Given such a solution, take $u_v=P_v e$.
\end{proposition}
\begin{proof}
Choose lifts $g_v$ of the primitive vectors in any solution. Lemma~\ref{int:coset} gives expressions \eqref{int:transfer} for $g_i^{-1}g_j$. Along each tree the products telescope to $g_{\mathrm{root}}^{-1}g_v$, so every displayed word is the identity. Conversely put $g_v=P_v$. On each forest edge, cancellation of the common part of the two root paths gives $g_i^{-1}g_j=X_{e'}$ regardless of orientation. The very same identity holds on each remaining edge by \eqref{int:cycle}. The first columns are primitive and have the required determinants.
\end{proof}

For instance, on a four-cycle with rows $1,2$ and columns $a,b$, a loop equation may be written
\[
 X_{1a}X_{2a}^{-1}X_{2b}X_{1b}^{-1}=I.
\]
With several cycles the expressions on a common tree edge must use precisely the same exponents. Solving a separate existential problem on each cycle could give incompatible vectors. The system from the forest has at most as many equations as observed edges. If there are $n$ active vertices, each equation contains at most $2n+1$ transfers. Thus the number of occurrences including repetitions is polynomial.

A forest has no loop equations. In this case each choice passing the local divisibility tests admits primitive vectors, and contents one always pass. Thus the reduction already explains why any forest of integer observations has an integral completion at rank at most two, without a bound on the absolute values of the observations.

\section{Polynomial-bit witnesses from cycles}\label{int:cert}

The key feature of \eqref{int:cycle} is the distinction between its two kinds of factors. A constant matrix may have a very long word in the generators $S,T$, even if its entries have few bits. But the bases of powers with variable exponents are just $T$ and $T^{-1}$. We exploit this to obtain a small common solution to all loop equations. The argument proves an existence bound. Its proof may inspect segments of a very long word, while the eventual certificate consists simply of integral vectors and requires no such inspection.

\subsection{A bound for nonnegative solutions of linear equations}

We supply the elementary estimate we use in the proof. For general bounds on small solutions see \cite{INTsmall}.

\begin{lemma}\label{int:linear}
Suppose $A x=b$ with integral data, $m$ equations and $n$ variables, admits a solution in $\mathbb N_0^n$. If the absolute values of its entries, including the right hand side, are at most $H\ge 2$, there is such a solution with polynomially many bits per coordinate in $m+n+\log H$.
\end{lemma}
\begin{proof}
For $m=0$ take the zero solution. Otherwise take the lexicographically least solution, which exists by minimizing the coordinates successively. Put $D=m!H^m$, and let $J$ consist of the coordinates with $x_j\ge D$.

The columns indexed by $J$ are independent over $\mathbb Q$. Indeed a minimal dependent subset of $k+1$ such columns would have rank $k\le m$. Restricting to $k$ independent rows on these columns and taking signed maximal minors gives a nonzero integral relation with coefficients bounded in absolute value by $k!H^k\le D$. For a zero column use the coefficient one. The relation holds on all rows since the chosen rows span the row space on these columns. Either adding or subtracting it decreases the solution lexicographically, and both changes preserve nonnegativity. This is impossible.

Move the contributions of indices outside $J$ to the right hand side. Its entries then have absolute value at most $H+nHD$. For $j=|J|>0$ use $j$ independent rows and Cramer's rule to bound the remaining coordinates by $j!H^{j-1}(H+nHD)$, since the nonzero denominator has absolute value at least one. All these bounds have polynomial bit length.
\end{proof}

\subsection{A free cancellation lemma}

Fix a finitely generated free group with a chosen basis. A word is reduced if consecutive letters are never mutual inverses. A nonempty word is cyclically reduced if all its positive powers in the written form are reduced. An occurrence of a power below means one block in the expression even when other blocks have the same exponent.

\begin{lemma}\label{int:free}
Consider finitely many equations given by concatenations of the following blocks, each whole concatenation required to equal the identity in the free group.
\begin{enumerate}
\item A fixed reduced word of length at most $L$.
\item A power $u^{x_i}$, where $u$ belongs to a fixed finite collection of nonempty cyclically reduced words and $x_i$ ranges over nonnegative integers.
\end{enumerate}
Variables can recur in any positions and in any equations. If there is a common solution and the total number of blocks is $B$, there is a common solution with polynomial bit length per used variable in $B+\log(2+L)$. The polynomial can depend on the fixed collection.
\end{lemma}
\begin{proof}
Fix a solution and expand its words. Require each variable of value zero to remain zero and remove its empty occurrences. Remove constant empty words too. All remaining blocks are reduced. A word representing the identity can be deleted by successive removal of adjacent inverse letters. Pair each letter with the one deleted with it. Draw pairs as arcs above the line of letters. They do not cross, since at the time a pair is deleted every letter between its two ends has already been deleted with another letter between those ends. Conversely a noncrossing perfect matching by inverse letters gives a reduction, by deleting innermost pairs first.

No pair lies in one block. Such a pair and all the letters between its ends would form a nonempty contiguous word reducing to the identity inside a reduced block. Furthermore, for each pair of different blocks, the letters matched between them constitute one interval in each block, possibly empty. To prove this take any two matched pairs between the blocks. In the order of letters their positions are
\[
               a<a'<b'<b
\]
with $a,a'$ in the first block and $b',b$ in the second. A letter strictly between $a,a'$ cannot have its partner outside the outer arc or inside the inner arc. Nor can it have a partner in the first block. Thus it is matched strictly between $b',b$. The same argument in the other direction proves consecutiveness. Noncrossing also forces the order of the matching between these intervals to be reversed.

We keep the ordered list of nonempty intervals in each block and their partners. Across all equations there are at most $B(B-1)/2$ matched interval pairs. Assign a single length to each pair. Let $P$ be a positive common multiple of the lengths of the fixed cyclically reduced words, taking $P=1$ if there are none. The following rules change lengths while retaining a matching.
\begin{enumerate}
\item If either block is constant, keep the matched length exactly as it was. Such a length is at most $L$.
\item Between two power blocks, keep lengths less than $P$ fixed. For every length at least $P$ retain its residue $r$ modulo $P$ and use a new length $P+r+Pz$, with an independent nonnegative variable $z$.
\item For each occurrence of $u^{x_i}$ require the sum of the lengths of its intervals to equal $|u|x_i$, using one variable for all occurrences of $x_i$.
\end{enumerate}

We justify sufficiency of these rules. In a power block the starting location of each interval is unchanged modulo the length of the repeated word, because every earlier length has changed by a multiple of $P$. The same holds for the last letter of the interval. Hence a fixed interval in such a block reads the same letters. Constant blocks keep all their positions unchanged. For a variable interval compare the first block read forwards with the partner interval read backwards with letters inverted. Each reading extends periodically with period $P$, and its phase is unchanged. The original match included at least $P$ letters, so the two infinite periodic readings agree through a whole period and therefore everywhere. The changed intervals still match. Keeping the ordering and reversing the pairing inside each matched pair of intervals preserves the noncrossing property. The resulting words again represent the identity.

The length rules form a system of nonnegative integral linear equations with $O(B^2+B)$ variables and equations, ignoring variables absent from all words. The coefficients are bounded in terms of the fixed collection. The right hand sides have absolute values at most $B(L+2P)$, from summing the frozen lengths and the fixed parts of the variable lengths. The original solution supplies a solution of this system. Lemma~\ref{int:linear} supplies another with the required bit bound. By the preceding argument its exponent values solve all original equations.
\end{proof}

The finiteness of the collection is used to keep the period independent of the instance. More importantly, none of the lengths of matched subwords of the long constants has to be used as the number of separate variables. A single constant block, even when it encodes many Euclidean shears, has at most one matched interval with any other block.

\subsection{Passing through finite index}

A group is virtually free if it contains a free subgroup of finite index. The next step is closely related to the finite-extension argument of Lohrey and Zetzsche \cite[Theorem~17 and Lemma~19]{INTLZ}. We give the details to keep track of the common exponent variables and their bit bounds.

\begin{lemma}\label{int:virt}
Let $G_0$ be a fixed finitely generated virtually free group with a fixed finite set of power bases $\mathcal B$. Consider a system of identity equations as in Lemma~\ref{int:free}, now with constants of word length at most $L$ in fixed generators of $G_0$ and powers of elements of $\mathcal B$. A solvable system with $B$ blocks and nonnegative exponent variables admits a solution of polynomial bit length per used variable in $B+\log(2+L)$.
\end{lemma}
\begin{proof}
Take a free subgroup of finite index and intersect its finitely many conjugates to obtain a normal finite-index subgroup $N$ which is free by the subgroup theorem for free groups. It has finite rank by finite index. Fix a free basis. Put $M=|G_0/N|$, choose representatives $c$ for the cosets $Nc$, and use $1$ at the identity. For a given solution write each variable as
\[
                x_i=r_i+M y_i,\qquad 0\le r_i<M .
\]
Keep these residues in every occurrence. A block with base $g$ becomes $g^{r_i}(g^M)^{y_i}$. The factor $g^{r_i}$ is a short constant and $g^M\in N$. In each equation the successive cosets are now independent of all $y_i$.

To rewrite the equation, maintain its product so far in the form $nc$ with $n\in N$. At a constant word $v$ of length at most $L$ replace the current representative by $c'$ for $Ncv$ and append $c v(c')^{-1}$ to the product in $N$. This contributes a word of length at most a fixed multiple of $L$ in the free basis. Indeed for each successive generator $a$ of $v$ the possible factors $c a(c')^{-1}$ are a fixed finite set and the intermediate representatives cancel. At a power in $N$ the representative stays $c$ and the appended factor is
\[
                  (c g^M c^{-1})^{y_i}.
\]
There are only finitely many possible bases here. Discard powers with trivial base and express each remaining base as $d u d^{-1}$ with $u$ cyclically reduced, by reducing and removing inverse letters from opposite ends. Its power becomes the three blocks $d,u^{y_i},d^{-1}$. The constant blocks have representatives of length at most a fixed multiple of $1+L$ and may each be freely reduced in advance.

Every final coset is the identity coset since we started with a solution. For these fixed residues the simultaneous equations now hold exactly when the rewritten products in $N$ are trivial. Apply Lemma~\ref{int:free} with a fixed finite collection of cyclically reduced words. Variables which disappear can be given quotient $y_i=0$. Restoring $x_i=r_i+My_i$ preserves the polynomial bit bound.
\end{proof}

\subsection{The modular group and its constants}

The presentation
\[
              \mathrm{SL}_2(\mathbb Z)\cong C_4*_{C_2} C_6
\]
and its tree action are classical \cite{INTSerre}. Here $S$ and $ST$ have orders four and six, with $S^2=(ST)^3=-I$. To see the finite-index condition explicitly, map the two cyclic generators to $3$ and $2$ in $\mathbb Z/12\mathbb Z$. These assignments agree on the common involution and are injective on each factor. The kernel meets all vertex stabilizers of the amalgam tree trivially. It acts freely and hence is free, giving a normal subgroup of index twelve.

\begin{lemma}\label{int:length}
A matrix $A\in G$ with entries of at most $b$ bits has word length at most $2^{O((b+1)^2)}$ in $S,T$ and their inverses. It also has a straight-line word description of polynomial size in $b$, constructible in polynomial time.
\end{lemma}
\begin{proof}
For first column $(a,c)^{\mathsf T}$ with $c\ne0$, choose an integer $h$ nearest to $a/c$. Left multiplication by $ST^{-h}$ gives first column $(-c,a-hc)^{\mathsf T}$. The absolute value of the lower coordinate decreases by a factor of at least two and neither coordinate exceeds the original maximum. Thus there are $O(b+1)$ steps with $|h|\le 2^b+1$. The second column grows in maximum absolute value by a factor at most $1+|h|$ per step. Finally the first column is $(\pm1,0)^{\mathsf T}$ by primitivity. The matrix is then $\pm T^a$ for some $a$ of $O((b+1)^2)$ bits, using a fresh exponent name. Reverse the operations and use $-I=S^2$. Writing the powers out yields the stated length bound. Storing each power by repeated doubling and multiplication according to the binary digits of its exponent yields a straight-line program. Each step creates a word by concatenating previously available words, starting with generator letters and their inverses.
\end{proof}

\begin{theorem}[Small integral factors]\label{int:small}
If an integer completion of rank at most two exists, then one exists with integer factors of inner dimension two and polynomial bit length per coordinate, even for binary-encoded observations of unbounded magnitude.
\end{theorem}
\begin{proof}
Use the content and residue choices from an arbitrary solution. They have polynomial bit size. In the resulting cycle equations change every signed exponent into a difference of two nonnegative variables. For example, replace $T^p$ by $T^{p^+}(T^{-1})^{p^-}$, and at inverse occurrences invert the expression with the same variables. The number of blocks is polynomial. By Lemma~\ref{int:length} the logarithm of the maximum constant length is polynomial as well. All variable powers have bases in the fixed set $\{T,T^{-1}\}$. Lemma~\ref{int:virt} therefore gives a common solution with polynomial-bit exponents.

It remains to bound the factors themselves. The special form
\[
          T^p=\begin{pmatrix}1&p\\0&1\end{pmatrix}
\]
guarantees polynomial-bit entries, even when $|p|$ is exponentially large. Each transfer and its inverse then have polynomial-bit entries. If two matrices of order two have maximum entry magnitudes $U,V$, their product has maximum at most $2UV$. Along a tree path the bit lengths thus add up to at most the sum of polynomially many polynomial bounds. Take first columns of the resulting labels by Proposition~\ref{int:loops}, restore the contents and undo the column rotation. Zero vectors suffice at inactive vertices. These are the claimed integral factors.
\end{proof}

A verifier needs only the factors. It multiplies a row of length two by a column of length two at each observation and checks equality with its label. The solution bound concerns coordinates in the original lattice. A short description in a group with rapidly growing powers would not by itself have implied this conclusion.

\subsection{Comparison with compressed exponent equations}

There is a second proof of membership in $\mathrm{NP}$ for the rank upper bound. It explains the scope of the group-theoretic input. The rational-constraint method for virtually free groups in Diekert and Elder \cite[Theorem~14.2 and Section~15]{INTDE} applies to the vertex equations because the subgroup of allowed powers of $T$ has a regular set of representatives. For a sharper complexity bound the tree reduction allows us to use only exponent equations.

More precisely, combine the cycle words $W_1,\ldots,W_k$ into one equation over $G*\langle z\rangle$, where $z$ generates an infinite cyclic factor. The required equation is
\[
                   zW_1zW_2\cdots zW_kz^{-k}=1 .
\]
The case $k=0$ requires no test. If every cycle word vanishes in the group the equation holds. Otherwise, deleting the identity cycle words leaves a positive power of $z$ between every two surviving $G$-syllables. The last power of $z$ can vanish, but none of the surviving $G$-syllables cancels by free product normal form. This is a conjunction of all the equations with variables shared exactly as before.

The free product is virtually free, being the fundamental group of a finite graph of finite groups \cite{INTSerre}. A finite-index free subgroup is a graph group on an edgeless graph. Theorem~18 of \cite{INTLZ} therefore puts solvability of the single compressed exponent equation in $\mathrm{NP}$. Its exponent variables may repeat, as is also explicit in the proof of Theorem~15 there. The polynomial-size descriptions of Lemma~\ref{int:length} give precisely the compressed constant input required. Together with the guesses of contents and representatives this yields membership again. The direct interval argument above works because of the fixed power bases and avoids deciding a compressed word problem in the verifier.

\section{Sharp bounds for signed unit observations}\label{int:unit}

For observations in $\{-1,0,1\}$, there is a shorter certificate with a precise numerical bound. The key parameter is the number of distinct projective directions used by the two parts \emph{together}, after rotating column vectors as in Section~\ref{int:section}. Even if the observed labels have absolute value at most one, some blank entries may be forced to be exponentially large.

Write $F_1=F_2=1$ and $F_{k+2}=F_{k+1}+F_k$. A direction means a point of $\mathbb{RP}^1$. For two nonzero primitive integral representatives of the same direction the only freedom is the choice of sign. Call two such directions adjacent if the absolute determinant of their representatives is one. This is the adjacency relation of the Farey graph. We need only its elementary planar property and the additive rule for a triangle, both proved below.

The numerical extremum has a precedent in the theory of friezes.
Cheah and de Saint Germain \cite[Theorem~1(1)]{Cheah} give the maximum
$F_{D-1}$ in type $A_{D-3}$ for $D\ge4$. In the polygon below, consecutive
determinants have absolute value one, and the Pl\"ucker identity on
two consecutive pairs gives the frieze diamond rule with the cyclic
choice of signs. Our task is to pass from partial signed observations
to such a polygon while retaining the rank and the given order, and
to force an extremal blank in every completion. We give the bound
directly in determinant coordinates.

\begin{theorem}\label{int:fib}
Suppose a partial matrix with observations in $\{-1,0,1\}$ has integral factors of inner dimension two. Let $D\ge 2$ be the number of distinct directions used by the nonzero determinant vectors in those factors. There is another such factorization with the same zero vectors, the same equalities of directions and the same cyclic order of distinct directions, in which
\begin{enumerate}
\item every factor coordinate has absolute value at most $F_{D-1}$,
\item every completed entry has absolute value at most $F_{D-1}$.
\end{enumerate}
The rank of the product is preserved. For every $D\ge 3$ there is a feasible $D$-by-$D$ example with exactly $D$ directions in which one blank has absolute value $F_{D-1}$ in \emph{every} integral completion of rank at most two.
\end{theorem}

For $D=0$ or $D=1$ the product is zero, and representatives can be taken from the zero vector and a single coordinate vector. The theorem allows inactive vertices to carry nonzero vectors. This matters for rank exactly two, since even a matrix with all observations zero may admit rank two.

\subsection{Realizing an ordered set of directions}

First divide each nonzero vector by its positive content. This preserves all observations, since a nonzero determinant of absolute value one forces both contents to be one. It also preserves the rank of the matrix product, since it only rescales its rows and columns by nonzero rational numbers.

Plot the distinct occupied directions in cyclic order on a circle. Join each pair that is required by some observation to have determinant of absolute value one. Parallel copies of the same requirement need just one chord. A zero observation between nonzero vectors only requires the two directions to agree.

\begin{lemma}\label{int:cross}
Two chords with four distinct endpoints cannot cross.
\end{lemma}
\begin{proof}
Choose signs for the primitive representatives of the first chord so that their determinant is one. A unimodular change of basis sends them to the coordinate axes. Its induced action on the projective line is a homeomorphism, so if the chords cross, the two remaining directions are in different components of the complement of the axes. After sign choices and possibly exchanging the two remaining endpoints, they are represented by
\[
                       (a,b),\qquad (c,-d)
\]
with all four entries $a,b,c,d$ positive integers. The absolute determinant is $ad+bc\ge 2$. This contradicts the requirement on the second chord.
\end{proof}

For $D\ge 3$, add the boundary edges and triangulate the convex polygon compatibly with all the chords. Indeed every face of size greater than three can be split by a diagonal. The graph dual to the triangles, using only common interior sides as adjacencies, is a tree. It is connected and has $D-2$ vertices and $D-3$ edges, as follows by splitting the polygon successively along the diagonals. Root this tree at any triangle. By removing leaf triangles different from the root we remove one ear at a time until the root remains.

Assign the root triangle, in cyclic order, the directions of
\[
                     (1,0),\quad (1,1),\quad (0,1).
\]
Reverse the ear removals. To insert a vertex between two directions that are consecutive in the current polygon, choose signed representatives $u,v$ of those neighbors whose rays bound the desired arc in a half-turn. In angular coordinates one may lift the first endpoint to angle $\alpha$ and the second to the unique angle in $(\alpha,\alpha+\pi)$ representing its direction in the specified positive order. Use the direction of $u+v$ for the new vertex. The vector lies strictly inside the arc and is primitive, since $u,v$ are a unimodular pair by induction. Its determinant with each neighbor has absolute value one. All sides in the triangulation are realized in this way. For two directions just take the axes.

To recover the signs of the original observations, choose a cut of the cyclic order in a gap and, in both realizations, choose one representative per direction with angle in the half-open interval of length $\pi$ beginning at that cut. Two representatives in increasing order have positive determinant. Give each new vector the sign of its original primitive vector relative to the original representative of its direction. This respects every signed determinant constraint, including those sharing a direction and those with the column direction earlier in the order. Put back the zero vectors. The dimensions spanned by each of the two parts separately are preserved, since each has dimension zero, one or two according to its nonzero directions. When both span dimension two, the product has rank two. Otherwise it has rank at most one and is zero exactly when every cross determinant is zero. This last condition too is unchanged.

\subsection{Bounding all determinants at once}

During the insertion construction, start with three vectors of infinity norm one. Each inserted vector has norm bounded by the sum of the largest and second largest norms so far, counted with multiplicity. The new second largest norm is bounded by the previous largest. Thus at $k\ge 3$ vertices the two largest norms are at most $F_{k-1}$ and $F_{k-2}$, respectively. Inverse rotation changes no infinity norm. This proves the coordinate estimate.

An entrywise estimate obtained by multiplying coordinate bounds would lose a Fibonacci factor. To avoid this loss, fix a vertex $p$ in the \emph{completed} triangulation, with representative $u_p$. Root the same triangulation afresh at a triangle incident with $p$. This gives an ordering in which to examine the already chosen vectors, without changing any of them. The three initial numbers
\[
                          |\det(u_p,u_q)|
\]
at the root are $0,1,1$. At each subsequent ear, its representative $w$ has determinant of absolute value one with each neighbor $u,v$. Since $u,v$ are unimodular, this forces $w=\pm u\pm v$, by taking the two determinants in that basis. Consequently
\[
          |\det(u_p,w)|\le |\det(u_p,u)|+|\det(u_p,v)|.
\]
The same two-largest-values induction gives $|\det(u_p,u_q)|\le F_{D-1}$ for every $q$. The vertex $p$ was arbitrary. For $D=2$ the two axes already give this bound. This proves both upper bounds of Theorem~\ref{int:fib}.

\subsection{A family forcing the bound}

Let $D\ge 3$. Define $u_1=(1,0)^{\mathsf T}$, $u_2=(0,1)^{\mathsf T}$ and $u_{i+2}=u_i+u_{i+1}$. Specify
\[
            a_{ij}=\det(u_i,u_j)\qquad (|i-j|\le 2)
\]
in a square matrix of order $D$. For $D=3$ leave position $(1,3)$ blank instead. The consecutive determinants alternate between $1$ and $-1$, and $\det(u_i,u_{i+2})=\det(u_i,u_{i+1})$. Hence these are signed unit and zero observations. The displayed vectors used on both sides realize the instance.

In any integral realization write $x_i$ for the row determinant vectors and $y_i$ for the rotated column vectors. All are primitive by the consecutive observations. The diagonal zeros force $y_i=\epsilon_i x_i$ for signs $\epsilon_i$. The two opposite observations on each consecutive pair are nonzero and negatives of one another. Thus $\epsilon_i=\epsilon_{i+1}$, giving a common sign $\epsilon$. In particular the entire matrix is skew-symmetric, so even the omitted observation when $D=3$ follows by transposition. The consecutive and distance-two determinants of the $x_i$ agree with those of the $u_i$ up to the same sign $\epsilon$. Taking determinants with $x_i$ and $x_{i+1}$ now shows
\[
                         x_{i+2}=x_i+x_{i+1}.
\]
Indeed the difference has zero determinant with both members of a basis. The recurrence with the first two initial vectors determines every $x_i$ by an invertible linear transformation from $u_i$. All $D$ directions are distinct, since for $j>i$ the coefficient of $u_{i+1}$ in $u_j$ relative to $u_i,u_{i+1}$ is $F_{j-i}>0$. In particular the blank $(1,D)$ equals $F_{D-1}$ in every solution. Lemma~\ref{int:factor} transfers this assertion to every integral completion of rank at most two, finishing the proof of Theorem~\ref{int:fib}.

The examples have at most five observations per row and column. The bound on \emph{completed entries} is therefore sharp even for bounded observation degrees. This assertion does not claim optimality for the individual factor coordinates. A change of common unimodular basis can alter their sizes substantially.

\section{Binary data with at most two observations per column}\label{int:sparse}

We now assume that each observation is either zero or one. No sign or magnitude constraint is imposed on the unobserved entries. Under a degree restriction, reduction modulo two gives a complete feasibility test. In fact, for any solution over the field of two elements, its active row colors can be used directly to make an integral solution.

Form a simple graph $H$ on the active rows, those with a prescribed one somewhere in the row. Join two such rows when a column specifies a one in one row and a zero in the other. Ignore multiplicities of edges. A column with two ones creates no edge. A zero in an inactive row creates no edge either.

\begin{theorem}\label{int:color}
Suppose each column has at most two observations. Then the following are equivalent.
\begin{enumerate}
\item The matrix has an integral completion of rank at most two.
\item It has a completion of rank at most two over $\mathbb F_2$.
\item The graph $H$ is 3-colorable.
\item There are integral factors of width two fitting the observations. All entries of the row factors lie in $\{0,1\}$ and all entries of the column factors lie in $\{-1,0,1\}$.
\end{enumerate}
In particular, every feasible instance has an integral completion whose entries all lie between $-2$ and $2$.
\end{theorem}
\begin{proof}
Reduce the integral factors from Lemma~\ref{int:factor} modulo two to obtain the second assertion. Conversely start with any width-two factorization over $\mathbb F_2$ of a completion from the second assertion. Each active row has a nonzero vector. Two rows on an edge must give different vectors, because the linear functional furnished by the witnessing column takes different values on them. The three nonzero binary vectors give a proper coloring.

Use the following integral representatives of the colors in a proper coloring. Set every inactive row to zero and take the three colors to be
\[
                   e_1,\quad e_2,\quad e_1+e_2 .
\]
Here we have returned to dot products with column factors. Set any column with no prescribed one to zero. If there is a single observed active row in the column and it prescribes a one, use an axis with dot product one against that color. Any additional inactive row automatically receives zero.

Two observed active rows of the same color in a column containing a one must both prescribe ones. Again one axis suffices. If the colors are different, their two rows form a unimodular matrix. Solving the two linear equations gives a column with ternary coordinates. In detail, for the colors $e_1,e_2$ with targets $a,b$ take $(a,b)^{\mathsf T}$. For $e_1,e_1+e_2$ take $(a,b-a)^{\mathsf T}$, and for $e_2,e_1+e_2$ take $(b-a,a)^{\mathsf T}$. These exhaust the columns and give the fourth assertion. The last implication to the first and the entry bound follow by multiplication.
\end{proof}

This proof uses two special properties of the three integral representatives. Any two different ones form a unimodular pair, and every one admits a coordinate functional taking value one. A column with three observed active rows could impose a relation among three prescribed values that pairwise interpolation cannot detect. Only two evaluations need to be interpolated here. The graph $H$ is also the graph of inequality constraints on the three points of the binary projective line. The lifting argument requires more than identifying those projective points, since it supplies the integral column factors as well.

\begin{example}
Take three rows $1,2,3$ and a column for each arrow of the directed cycle $1\to 2\to 3\to 1$. Each arrow prescribes one at its tail and zero at its head. The graph $H$ is a triangle, so the instance is feasible. Negative entries of the factors cannot in general be forbidden, even if arbitrarily large nonnegative integer coordinates would be allowed. Indeed the active row vectors must reduce to the three distinct nonzero colors modulo two. The row reducing to $(1,1)$ then has two positive coordinates in any nonnegative realization. Its incoming arrow forces a nonnegative column of dot product zero with this row to be the zero vector, contradicting the one at the tail.
\end{example}

\begin{example}\label{int:kfour}
A minimal obstruction at maximum row degree three is
\[
\begin{pmatrix}
1&*&*&0&1&*\\
0&1&*&*&*&1\\
*&0&1&*&0&*\\
*&*&0&1&*&0
\end{pmatrix}.
\]
The first four columns give a cyclic orientation of a square and the last two add its diagonals. All rows are active, so $H=K_4$. There is no integral solution. There is a rational completion of rank at most two, as there is for \emph{every} rational instance with at most two entries observed per column. Take rows $(1,i)$ with distinct rational $i$ and interpolate each column independently. When the observations are values $a,b$ at two rows $i,j$, the required functional has second coordinate $(b-a)/(j-i)$ and first coordinate $a-i(b-a)/(j-i)$. For a single observation the constant functional suffices. This matrix also has observations that prevent rank one, for instance a prescribed zero between two active endpoints.
\end{example}

\subsection{The planar degree threshold}

\begin{corollary}\label{int:brooks}
In Theorem~\ref{int:color}, when every row has at most three observations, feasibility is equivalent to the absence of a component of $H$ isomorphic to $K_4$. Both decision and construction of factors take polynomial time.
\end{corollary}
\begin{proof}
Each incident edge of $H$ uses an observation in that row in a distinct column, so $H$ has maximum degree at most three. Components of maximum degree at most two are paths, cycles or isolated vertices and need at most three colors. For connected graphs of maximum degree three, Brooks's theorem \cite{INTBrooks} gives a 3-coloring except for $K_4$. A constructive algorithm is given in \cite{INTBW}. Apply Theorem~\ref{int:color}.
\end{proof}

\begin{theorem}\label{int:hard}
For binary observations with at most four observations per row and two per column, integral completion of rank at most two is $\mathrm{NP}$-complete even with a planar observation graph and a prescribed identity submatrix of order two. On this subclass the same holds for rank exactly two.
\end{theorem}
\begin{proof}
Use planar graph 3-colorability with maximum degree four \cite[Theorem~2.3]{GJS}. Remove vertices of degree at most two successively. This preserves the decision problem, since reinserting the removed vertices in reverse order always leaves a free color at the vertex being restored. The remaining graph $G$ is planar, has maximum degree at most four, and may be empty.

Orient $G$ so every vertex has positive outdegree. Each nonempty component contains a cycle by the minimum-degree condition. Choose a simple cycle and orient it cyclically. At every other vertex choose an edge to a vertex one step closer to this cycle and orient it toward the cycle. No edge receives two conflicting orientations, since distance decreases along each such choice. Orient any remaining edges arbitrarily.

Use one row per vertex and one column per directed edge. An arrow $u\to v$ prescribes one at $u$ and zero at $v$. All rows are active by the positive-outdegree construction. Thus the graph in Theorem~\ref{int:color} is $G$. Add two fresh rows and two fresh columns, observing the identity matrix of order two on them. All cross positions with earlier rows or columns remain blank. This changes the color graph only by adding a disjoint single edge, witnessed by both new columns. In particular it also handles the case of an empty $G$. The identity forces rank at least two in any completion.

The observation graph is obtained by subdividing each edge of $G$ once, then taking the disjoint union with the four-cycle of the identity observations. Importantly, an observed zero counts as an edge here. The graph is planar with the asserted bounds. The construction is polynomial and preserves the answer by Theorem~\ref{int:color}. A proper coloring is a polynomial certificate for the rank bound, and the identity ensures equality of ranks on these instances.
\end{proof}

The row bound changes from three to four with the column bound fixed. This threshold also holds for the binary field rank budget by the same equivalence. In the integral case the hardness comes from simultaneous consistency of many local choices, even though whenever the choices are consistent they give factors of constant height. The examples in Section~\ref{int:unit} exhibit large forced entries in a different regime.

\section{Exact rank and integer least squares}\label{int:exact}

Polynomial certificates for rank at most two do not automatically retain a nonzero minor. In particular, a pruning rule that replaces all inactive vectors by zero may destroy every witness for exact rank. We handle this issue by first deciding and constructing a completion at the next lower rank, if one exists. The resulting test also explains why rank one has a different complexity over the integers.

\subsection{The rank-one test}

\begin{proposition}\label{int:one}
There is a deterministic polynomial-time algorithm to decide integral completion of rank at most one for arbitrary binary-encoded integer observations and to construct polynomial-bit factors in the affirmative case.
\end{proposition}
\begin{proof}
The form to seek is $ab^{\mathsf T}$ by Lemma~\ref{int:factor}. Set factors of inactive vertices to zero. All active factors must be nonzero, so a zero observation between active endpoints forces rejection. In the absence of such an observation all remaining constraints lie on the graph of nonzero observations.

In each component of this graph choose a row vertex as root and write its factor as $t\ne 0$. A spanning tree uniquely propagates expressions
\[
                   a_i=t\alpha_i,\qquad b_j=\beta_j/t,
\]
where $\alpha_i,\beta_j$ are nonzero rationals, with $\alpha_i=1$ at the root. Along a tree edge divide the edge label by the known rational coefficient at its known endpoint to obtain the coefficient at its other endpoint. Check $\alpha_i\beta_j=a_{ij}$ on every other edge. Failure implies impossibility even over the rationals, since propagation was mandatory in any solution.

For integrality, write the row coefficients in lowest terms with positive denominators and let $L$ be their least common multiple. The root factor $t$ is integral. All row factors are integral exactly when $L$ divides $t$. All column factors being integral then implies $\beta_j\in L\mathbb Z$ for every column. Conversely, if these inclusions hold, $t=L$ satisfies both parts. These tests and choices are independent across components because zero observations between active vertices have already been excluded.

Each rational coefficient is a product of observed integers and their inverses along a simple path, with each edge used at most once. Its numerator and denominator therefore have polynomial bit length. A product of the row denominators bounds $L$ and has polynomial bit length as well. Exact arithmetic, including gcd and lcm operations, takes polynomial time on these quantities. The same estimates apply to the resulting factors.
\end{proof}

For example, the first component may be the three observed entries of
\[
                         \begin{pmatrix} 2&1\\ 1&*\end{pmatrix}.
\]
The missing entry for rank one is $1/2$. With the top row as root the coefficients are $\alpha_1=1,\alpha_2=1/2$ and $\beta_1=2,\beta_2=1$. The test $L=2$ fails on the last column despite the absence of any cycle. This is the divisibility issue that a consistency test over the rationals alone would miss.

\subsection{When a lower-rank completion is already known}

\begin{lemma}\label{int:raise}
Given polynomial-bit factors of an integral completion $X$ of rank at most one, one can decide in polynomial time whether the same observations admit a completion of rank exactly two. In the affirmative case the procedure produces polynomial-bit integral factors of inner dimension two.
\end{lemma}
\begin{proof}
Suppose first that $X=0$. Every observation is zero. Look for two blank positions in different rows and different columns. Placing ones there and zeros elsewhere realizes rank two with two elementary rank-one factors. Conversely any matrix of rank two has a nonzero minor of order two, so some diagonal of that minor has nonzero product. Both positions of this diagonal must be blank, proving necessity.

Now write $X=ab^{\mathsf T}\ne 0$. Let $A$ and $B$ denote the supports of $a$ and $b$. For a blank $(i,j)$ such that $a,e_i$ and $b,e_j$ are each independent pairs, use
\[
                X+e_i e_j^{\mathsf T}
                 = [\,a\ \ e_i\,][\,b\ \ e_j\,]^{\mathsf T}.
\]
The first factor is injective and the second surjective over $\mathbb Q$, so this gives rank two.

Suppose there is no such blank. Every blank $(i,j)$ then satisfies $A=\{i\}$ or $B=\{j\}$. If both supports have size at least two, there are no blanks. If only $A$ is a singleton, all blanks are in that row and every other row is prescribed zero. Every completion has rank at most one. The analogous statement holds if only $B$ is a singleton.

It remains to consider $A=\{i_0\}$ and $B=\{j_0\}$. All blanks lie in the union of this row and this column. If there is a blank $(i_0,j)$ with $j\ne j_0$ and another $(i,j_0)$ with $i\ne i_0$, set both to one, leaving all other entries as in $X$. The resulting order-two minor on the indicated indices has determinant $-1$ in the ordering $i_0,i$ and $j_0,j$. Moreover the result is
\[
            e_{i_0}\bigl(X_{i_0 j_0}e_{j_0}+e_j\bigr)^{\mathsf T}
                +e_i e_{j_0}^{\mathsf T},
\]
which has the required factor size. If either of the two blanks cannot be found, all entries outside one row or outside one column are fixed zeros and rank two is impossible. This covers every case, including matrices with only one row or column.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{int:main}]
For rank at most two, use Theorem~\ref{int:small} for certificates and Theorem~\ref{int:hard} for hardness. For rank exactly two first apply Proposition~\ref{int:one}. In case of success use Lemma~\ref{int:raise}. Otherwise every completion of rank at most two has rank two, so the certificates of Theorem~\ref{int:small} apply unchanged. The verifier checks the observations and exact rank by ordinary integer arithmetic, for example by checking a nonzero minor of order two in the product of the two factors. The hardness construction already forces rank two.
\end{proof}

In particular Corollary~\ref{int:brooks} extends as a polynomial-time decision and search result to rank exactly two by this same argument. Its graph criterion alone tests the upper bound. A completely observed matrix of ones illustrates why an additional test for equality is needed.

The upper rank budgets zero, one and two now admit respectively an entry test, the divisibility algorithm, and the polynomial certificates above. At rank three the integral decision problem is undecidable by the negative solution of Hilbert's tenth problem and \cite[Theorem~7]{Shitov}. The reduction there imposes an identity block of order three, so that the upper rank bound also forces equality. To see persistence for any fixed upper rank budget $r>3$, append an identity matrix of order $r-3$ in a disjoint diagonal block, with all cross entries prescribed zero. Every completion has rank equal to the old rank plus $r-3$. This comparison concerns integer unknowns with unbounded magnitude.

\subsection{Squared loss with integral factors}

Let $\Omega$ be a set of observed positions with integer targets $a_{ij}$. At inner dimension two define
\[
       \mathcal L(U,V)=
       \sum_{(i,j)\in\Omega}\bigl((UV)_{ij}-a_{ij}\bigr)^2,
       \qquad U\in\mathbb Z^{m\times 2},\quad V\in\mathbb Z^{2\times n}.
\]
There is no bound on the factor entries. A minimum exists since the set of attainable losses is a nonempty subset of the nonnegative integers.

\begin{theorem}\label{int:loss}
Given the observations and a binary-encoded integer $B\ge 0$, deciding whether $\mathcal L(U,V)\le B$ for some integral factors is $\mathrm{NP}$-complete. The minimum value and a pair of polynomial-bit minimizing factors can be found in $\mathrm{FP}^{\mathrm{NP}}$, with omitted all-zero rows and columns of factors represented implicitly for sparse inputs.
\end{theorem}
\begin{proof}
A feasible pair predicts an integer $s_{ij}$ at each observed position, with
\[
                  |s_{ij}-a_{ij}|\le\lfloor\sqrt B\rfloor.
\]
Thus the predicted partial matrix has polynomial encoding length. Guess these predictions and check their squared loss. Theorem~\ref{int:small} gives polynomial-bit certificates for their simultaneous realization by integral factors of inner dimension two. These factors still have the same loss, since the loss involves only the guessed entries. In the reverse direction any such verified predictions and factors witness the required inequality. Hardness follows already at $B=0$ from Theorem~\ref{int:hard}.

Zero factors have loss $B_0=\sum_{\Omega}a_{ij}^2$, whose bit length is polynomial in the input. Binary search on $[0,B_0]$ with the threshold oracle finds the minimum $B_*$ in polynomially many queries. To obtain factors, fix the polynomial certificate length bound for the threshold verifier, allowing padding to this length. The question whether a prescribed prefix extends to an accepting certificate for $B_*$ is in $\mathrm{NP}$ by guessing the remainder. Extend the empty prefix one bit at a time using this oracle, always keeping an extendible prefix. The complete certificate contains factors attaining the threshold and hence the minimum.
\end{proof}

The argument bounds the predictions first. It places no a priori bound on a particular minimizing pair. For instance the two factors can undergo opposite unimodular changes of basis without affecting a single prediction. The small-factor theorem makes it possible to replace them while preserving all predictions simultaneously. At inner dimension three even the test for zero loss includes the undecidable integral rank-budget problem, by Lemma~\ref{int:factor}.

\section{Combining the arithmetic and geometric restrictions}\label{main:combine}

The constructions preserve different information. In this section
we specify three combinations for which their conclusions do hold
simultaneously. We use the convention that the bandwidth of the
observation graph is measured on the rows and columns together. Local
solubility over $\mathbb Q$ includes the real place.

\subsection{Smooth, locally soluble instances of bounded bandwidth}

\begin{theorem}\label{main:smoothwidth}
Use the Diophantine definition of the integers in the rationals
of Bhargava and Burungale \cite{BB,FLBB}. There is an absolute constant
$b$ with the following property. Every recursively enumerable set
reduces by a computable many-one map to existence of rational rank-two
completions on a family satisfying all of the following promises.
\begin{enumerate}
\item The entries prescribed are binary. The matrix is anchored,
with at most four observations per row and column.
\item The zeros form paths. The ones form single edges and six-cycles,
ignoring isolated vertices. The observation graph has bandwidth at most
$b$, and the reduction supplies an ordering.
\item The completion scheme over $\mathbb Q$ is smooth, geometrically
integral and has points over $\mathbb R$ and over $\mathbb Q_p$ for
every prime $p$.
\end{enumerate}
Rational feasibility on this family is semidecidable. In particular
there is no decision procedure correct on all promised inputs.
\end{theorem}
\begin{proof}
Fix a single recursively enumerable complete set $E$ of nonnegative
integers. As in Theorem~\ref{fld:arithhard}, use the Diophantine
definition and the Davis--Putnam--Robinson--Matiyasevich theorem to
obtain a fixed list of integral polynomials $f_j(n,x)$ such that
\[
           n\in E\quad\Longleftrightarrow\quad
         \exists x\in\mathbb Q^m\quad \bigwedge_j f_j(n,x)=0 .
\]
Only $n$ varies. In Proposition~\ref{geo:integral} replace the list
of input equations by this list, with $n$ still viewed as a parameter.
The resulting equations for $W_n$ have integral coefficients and a
fixed circuit description once a wire for $n$ is supplied. Denote
their integral scheme by $S_n$. We only use smoothness and geometric
integrality of the generic fiber $W_n=(S_n)_{\mathbb Q}$. In particular
there is no assertion about good reduction at every prime. The fixed
factor $H$ in that construction gives local points independently of
$n$, and $W_n(\mathbb Q)$ is nonempty exactly for $n\in E$.

Apply Corollary~\ref{fld:open} to this presentation of $S_n$, supplying
$n$ by the doubling chain in Theorem~\ref{fld:arithhard}. The chain
adds coordinates uniquely determined as integral polynomials in
constants, so it changes no scheme. The resulting generic fiber is
a nonempty open subscheme of
\[
                      W_n\times\mathbb A^{N_n}_{\mathbb Q}.
\]
Indeed it projects smoothly and surjectively onto $W_n$. Hence it is
smooth and geometrically integral. Each of the fields $\mathbb Q$,
$\mathbb R$, $\mathbb Q_p$ is infinite, and every point of $W_n$ over
each such field lifts over that field by the explicit parameter choices.
Thus all the local points survive and rational solubility is equivalent
in both directions. The use of the field size here concerns
$\mathbb Q_p$, not its residue field.

The fixed equations defining $S_n$ occupy a single final layer. The
additional distinction tests in the scheme construction belong to
the layer introducing the corresponding letter. A test on a global
constant may be repeated in every layer, since it holds identically
on the permitted open. Each extra isolated test has a new free root
scale, and the path vertices for its connections have exactly the
free parameters counted in Theorem~\ref{fld:cyclebundle}. Thus these
tests preserve the principal open description. The ordering in
Theorem~\ref{fld:arithhard} now gives one bound $b$ for this fixed
set $E$. A reduction to $E$ first gives the same bound for every
recursively enumerable set. Enumeration of rational factors gives the
last assertion without having to decide the geometric promises.
\end{proof}

A distinction between the two smooth results is worth making explicit.
Theorem~\ref{geo:smooth} gives a bijection on rational points and a
dimension fixed by the number of input variables. Theorem~\ref{main:smoothwidth}
has additional affine parameters. They are needed in its proof for the
degree and bandwidth constraints, and its dimension can grow with the
length of the input. A positive-dimensional family of rational lifts of
a rational point is allowed here. Neither theorem relies on detecting
a failure of smoothness to encode a negative instance.

\subsection{Stable realization with only four observations}

There is a different way to lower the incidence bound when one cares
about the fibers themselves.

\begin{corollary}\label{main:stable}
For any finite $\mathbb Q$-scheme $Y$ there is a binary anchored
pattern $D$ of maximum observation degree four and an integer $g\ge0$
such that
\[
         X_{D,\mathbb Q}\simeq
             Y\times\mathbb A^{2g}_{\mathbb Q}\times\mathbb G_{m,\mathbb Q}^g .
\]
For an arbitrary affine finite type $\mathbb Q$-scheme $Y$ the same
holds with $Y$ replaced by a schematically dense principal open
containing every associated point, every point in a given finite list,
and the images of all points over formally real fields.
\end{corollary}
\begin{proof}
Use the construction of Theorem~\ref{geo:open}, or
Corollary~\ref{geo:finite} in the finite case. Every vector in its
final alternating frames participates in an observed identity block
with a neighboring frame. In particular every vertex is active. This
includes the initial companions and the last frame on each chain.
If a constant or empty input needs no arithmetic, one may still use
the standard anchor and a unit pinned to one. For the empty scheme
one may impose $1+1=1$. Thus pruning in Theorem~\ref{fld:bundle} loses
no coordinate. Apply that theorem and extend scalars to $\mathbb Q$.
\end{proof}

In particular the projection has a global section obtained by taking
zero affine parameters and unit multiplicative parameters. At every
point of the section the completed local ring is a power series ring
in $3g$ variables over the original completed local ring. This is
stronger control of the fiber than a principal open with a varying
excluded locus. The construction sacrifices the specified cycle shapes
of the six-cycle theorem. Conversely, an independent anchor with only
active original vertices and nonempty graph of ones leaves a free
root scale in Proposition~\ref{main:torus}. Such a family cannot have
a nonempty zero-dimensional geometric fiber over the base field. The
distinction between an anchor connected to the observations and an
independent anchor is therefore essential to exact finite realization.

\subsection{Rational versus integral certificates}

\begin{corollary}\label{main:heights}
Under the same number-theoretic input as Theorem~\ref{main:smoothwidth},
there is no total computable function of the binary input length
bounding the numerator and denominator bit lengths of one rational
completion for each feasible instance of that theorem. The same holds
for the factors. For integral completion there is a polynomial bound
on the bit lengths of both, without the sparsity or geometric promises.
\end{corollary}
\begin{proof}
With a computable rational bound, enumerate the finite list of all
arrays with entries of bounded height in the indicated encoding.
Testing agreement with the observations and vanishing of minors is
effective. This terminates also on negative instances, contradicting
Theorem~\ref{main:smoothwidth}. The same proof applies to factors.
The positive assertion is Theorem~\ref{int:small} followed by
multiplication of two-coordinate factors.
\end{proof}

There is no inconsistency with the fact that clearing denominators
turns rational vectors into integral vectors. The operation multiplies
the brackets on edges by products of endpoint denominators. An observed
one must remain exactly one. Even a pattern with a forest of ones illustrates the
importance of this normalization when the graph of ones is a matching.
Apply Lemma~\ref{main:encode} to $K_4$. Four distinct rational
directions give rational feasibility. An integral completion would
reduce modulo two to a solution with only three available directions,
which is impossible. Here the obstruction is visible modulo a prime.
In Theorem~\ref{main:smoothwidth} the local points are over the fields
$\mathbb Q_p$, and need not be integral at $p$.

\section{Questions at the remaining incidence bounds}

There are two gaps between the constructions that lead to concrete
questions. First, three observations suffice for finite-field hardness,
and the examples $M_2$ show that three already allow nilpotents. Our
field arithmetic uses four observations. A terminal internal to a
path of occurrences can meet two zeros and two ones. Can existential
arithmetic over the reals be enforced with only three observations per
vertex? The forest argument answers this only for a restriction on
the graph of ones. Lengthening that graph preserves the need to
synchronize the repeated labels.

Second, for finite rational schemes the difference between four and
five observations in the present proofs is a product of smooth
parameters. Can that product be removed while retaining the bound of
four? The inverse-frame construction spends four observations per
interior vector on copying and a fifth on a prescribed pairing. The
private-basis construction uses fewer observations but leaves freely
variable coordinates. Any argument using only disjoint cycles of ones
and an independent anchor would have to address the free root scales.

A third question concerns the square class itself. Its reduced geometry
is determined by an arrangement of diagonals. Which arrangements
arising here have a radical defining ideal over every field? The mixed
monomials of Lemma~\ref{main:mixed} give one explicit source of failure.
Even complete knowledge of the point sets over truncated discrete
valuation rings misses that failure in the displayed chart. A useful
criterion would have to distinguish the relations among products of
differences before passing to field points.

\begingroup\raggedright

\endgroup
\end{document}